\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[letterpaper,hcentering,textwidth=6.50in,textheight=9.10in,top=1in,
 headsep=13pt,headheight=14pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[pdfdisplaydoctitle=true,colorlinks,linkcolor=black,citecolor=black,urlcolor=black,pdftitle={Optimal stability of Gel'fand's inverse problem}]{hyperref}
\usepackage{xcolor}

\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\MC}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\HH}{\mathcal H}
\newcommand{\GH}{d_{\rm GH}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Sec}{\operatorname{Sec}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\eps}{\varepsilon}
\newcommand{\pv}{\varphi}
\newcommand{\dd}{\,d}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\iu}{\mathrm i}
\definecolor{ink}{gray}{0.13}
\definecolor{accent}{RGB}{20,79,106}
\definecolor{band}{RGB}{139,67,30}
\allowdisplaybreaks[1]
\newcommand{\spectralthm}{Theorem~\ref{main}}
\newcommand{\smallerr}{O(K^{-\infty})}

\newcommand{\divg}{\operatorname{div}}

\newcommand{\cL}{\mathcal L}
\newcommand{\wt}{\widetilde}
\newcommand{\inj}{\operatorname{inj}}
\DeclareMathOperator{\Ric}{Ric}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\one}{\mathbf 1}

\title{Optimal stability of Gel'fand's inverse problem}
\date{}

\author{Matti Lassas}
\address{Matti Lassas: Department of Mathematics and Statistics, University of Helsinki, Helsinki, Finland.}
\email{matti.lassas@helsinki.fi}

\author{Jinpeng Lu}
\address{Jinpeng Lu: School of Mathematical Sciences, University of Science and Technology of China,
Hefei, China, and, Department of Mathematics and Statistics, University of Helsinki, Finland.} 
\email{jinpeng.lu@ustc.edu.cn}

\author{Lauri Oksanen}
\address{Lauri Oksanen: Department of Mathematics and Statistics, University of Helsinki, Helsinki, Finland.} 
\email{lauri.oksanen@helsinki.fi}

\begin{document}
\begin{abstract}

We prove that logarithmic stability is optimal for Gel'fand's inverse interior 
problem on closed Riemannian manifolds in the general setting.
We obtain logarithmic stability estimates for the determination of the
manifold from spectral, heat kernel or wave data on an open subset.
The key to the stability estimates is a quantitative unique continuation
estimate for waves with only polynomial loss near the characteristic
surface.
On the other hand, we construct examples of exponential
instability for the determination of metric in every dimension $n\geq 2$.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Gel'fand's inverse problem, formulated by I.~M.~Gel'fand in the
1950s~\cite{Ge}, is the problem of determining the coefficients of a
second-order elliptic differential operator in a domain $\Omega\subset\R^n$
from the boundary spectral data. In the geometric Gel'fand's inverse problem,
a Riemannian manifold with boundary and a metric tensor on it are to be
reconstructed up to isometry from similar data. For the Neumann boundary
value problem for the Laplace-Beltrami operator $-\Delta_g$ on $(M,g)$, the boundary spectral data consist
of the boundary $\partial M$ with its induced metric, the eigenvalues
$\lambda_j$ and the boundary values $\varphi_j|_{\partial M}$ of an
$L^2(M)$-orthonormal basis of eigenfunctions, for all $j\in \mathbb{N}$.
One of the main reconstruction methods for Gel'fand's inverse boundary spectral problem is the Boundary Control method
pioneered by 
Belishev \cite{Be} in domains of $\mathbb R^n$ and generalized later for Riemannian manifolds $(M,g)$ with boundary in \cite{BeKu},
see also
\cite{BeKu2,KaKuLa}. The paper \cite{KKLM}
established the equivalence of the boundary spectral problem and several
time-dependent inverse problems. For related uniqueness results for
Schr\"odinger operators on Euclidean domains, see~\cite{NSU,Nv1}.

To discuss stability, let us first consider Gel'fand's inverse problem
on a bounded domain $\Omega\subset\R^2$ with smooth boundary and a
conformally Euclidean metric $g_{jk}(x)=\rho(x)^{-2}\delta_{jk}$.
Here $\rho(x)>0$ is a smooth real-valued function. Then the Neumann
eigenvalue problem takes the form
\begin{equation}\label{Eq 2}
  -\rho(x)^2\sum_{k=1}^2\left(\frac{\partial}{\partial x^k}\right)^{\!2}\varphi_j
    =\lambda_j\varphi_j \quad\text{in }\Omega,
  \qquad
  \partial_\nu\varphi_j=0 \quad\text{on }\partial\Omega .
\end{equation}
The problem of determining $\rho(x)$ from the boundary spectral data
is ill-posed in the sense of Hadamard: small changes in the data can lead
to large errors in the reconstructed function $\rho(x)$. One way to overcome
this difficulty is to impose a priori bounds on higher derivatives of the
coefficients, as is common in inverse problems for isotropic equations
such as~\eqref{Eq 2}. The resulting estimates are called \emph{conditional
stability estimates} (see e.g.~\cite{Al,AlS}).

For general metrics the usual $C^k$ bounds on the coefficients depend on
the choice of coordinates. Moreover, the differentiable structure of $M$
may be unknown. One can impose invariant a priori bounds on the curvature,
the second fundamental form and the injectivity radius. For geometric compactness under Ricci curvature
bounds, see~\cite{And}. 
For stability of metric recovery from the hyperbolic
Dirichlet-to-Neumann map in anisotropic media, see~\cite{StU,SU}.
Uhlmann \cite[Section~2]{U} raised the open question of sharp stability for the recovery of a Riemannian metric
from the hyperbolic Dirichlet-to-Neumann map.

Under invariant geometric bounds, Anderson et al.~\cite{AKKLT} proved
that convergence of boundary spectral data implies Gromov--Hausdorff
convergence, even for manifolds of nontrivial topology. For the definition
of this distance see~\cite[Chapter~7]{BBI}. The compactness argument
in~\cite{AKKLT} gives no explicit modulus of continuity. The work \cite{KKL04} studied approximate reconstruction from finitely
many boundary spectral data. 
For related geometric inverse problems with local
diffraction travel times, see~\cite{dH2,dH1}.

Let us next consider inverse problems for the interior spectral data.
The results in \cite{BKL2022} consider closed, connected
$n$-dimensional Riemannian manifolds ($n\geq 2$) satisfying
\[
  \diam(M)\leq D,\qquad
  \sum_{k=0}^{3}\|\nabla^k\Ric_g\|_{L^\infty(M)}\leq R, \qquad \inj(M)\geq i_0>0.
\]
Fix a ball $B=B_g(p,r)$ with radius $r>0$ sufficiently small. The data include an
approximation to $g|_B$. The comparison of data covers eigenvalues below
$N(\delta)$ in clusters of width less than $\delta$. Corresponding clusters
have equal multiplicities. The lists of eigenfunctions restricted to $B$
are compared in $L^2(B)$ up to a unitary matrix, allowing for the
splitting of multiple eigenvalues~\cite{BKL2022,Ka}.

Next, let us consider recent progress on the inverse problems with the Neumann boundary spectral data.
The work \cite{BILL2025} obtained an estimate for the original boundary problem. They
consider compact, connected, orientable $n$-manifolds ($n\geq2$) with
smooth boundary, an upper diameter bound and positive lower bounds on
the injectivity radius and the radius of radial uniqueness. The latter is
the scale below which any two points have a unique minimizing geodesic.
They required sufficient regularity of the curvature tensor through five covariant derivatives and
the second fundamental form through four.

Studies on the inverse interior spectral problem  use heavily the quantitative unique continuation for waves
\cite{BKL16,BKL18,LaLe}, building on~\cite{Ta,Ta99}, to estimate
volumes of domains of influence. If the estimated volume
of an intersection of domains $a_i<d_g(x,U_i)<b_i$ exceeds the error
bound, some $x\in M$ satisfies all the inequalities. Varying the sets
and bounds gives approximations to $z\mapsto d_g(x,z)$. For $z\in\partial M$
this gives Kurylev's boundary distance representation~\cite{Ku1}, whose stability is proved in~\cite{KatsudaKuLa}.
For partial distances with $z$ in an open set and for heat kernel data,
see~\cite{FILLN}. For the link between approximate controllability and
stability in an inverse problem for the wave equation, see~\cite{FO}.

Let us consider other related stability results.
Choulli and Yamamoto~\cite{CY} study metric recovery from Dirichlet
boundary spectral data on a fixed manifold.
The work \cite{Lu} reconstructs a closed Riemannian manifold and potential $q$ from finite
interior spectral data for $-\Delta_g+q$ with quantitative estimates. Under a diameter bound, local heat kernel data
give qualitative stability with bounded sectional curvature even under
collapse~\cite{KLLY}, or with two-sided Ricci curvature bounds and a positive
volume lower bound~\cite{HL}. For collapse by one dimension, quantitative stability holds
for orbifold limits under the hypotheses of~\cite{LLY}.
Exponential instability occurs in the recovery of potential from elliptic boundary
data~\cite{Mandache} and wave measurements with an obstacle~\cite{BLOS}, see~\cite{KRS} for general instability mechanisms.


\smallskip
In this paper, we prove that the optimal stability of Gel'fand's inverse interior problem on
closed Riemannian manifolds is logarithmic in general. 
This holds for each of three types of measurements on an open subset, namely spectral
data, heat kernel data and wave data specified below. 
In every dimension $n\ge2$, in the geometric class \eqref{class} and for $U$ containing a ball of
fixed radius, each type of data determines the metric with an error
bounded by a negative power of $|\log\delta|$, where $\delta$ is the
error in the data. A logarithmic lower bound holds even for the three
types of data taken together, for any fixed observation time.

In dimensions $n\ge4$, the logarithmic lower bound holds even if the
entire spectrum is known exactly. For any sufficiently large integer
$J$, we construct two isospectral metrics $g_1,g_2$ on the torus $\T^n$ which agree on a fixed open
set $U$. One can choose orthonormal bases of eigenfunctions, ordered
by increasing eigenvalues with multiplicities, such that
\[
 \max_{1\le j\le J}\|\pv_{1,j}-\pv_{2,j}\|_{C^{0,1}(U)}\le J^{-1},
 \qquad
 \GH\big((\T^n,g_1),(\T^n,g_2)\big)\ge \frac{c}{(\log J)^{30}} .
\]
Here $\GH$ denotes the Gromov--Hausdorff distance. Both metrics converge to the same smooth metric as $J\to\infty$.

\subsection{Optimal logarithmic stability}
For $n\ge2$, let $\MC(n,D,K,v_0)$ denote the class of connected closed smooth
$n$-dimensional Riemannian manifolds $(M,g)$ satisfying
\begin{equation}\label{class}
 \diam(M)\le D,\qquad
 |\Sec(M)|\le K^2,\qquad \vol(M)\ge v_0>0 .
\end{equation}
Suppose that an open subset $U\subset M$ and the Riemannian metric
$g|_U$ are given. In comparing data on two manifolds $M_i$, $i=1,2$,
we identify $(U_i,g_i|_{U_i})$ with the same Riemannian manifold $U$
by a given isometry. We use this identification for all indices and
all times in each comparison.

\smallskip
\noindent\textit{(1) Interior spectral data.}
Let $0=\lambda_1<\lambda_2\le\cdots$ be the eigenvalues of $-\Delta_g$,
counted with multiplicities, and let $\{\pv_j\}_{j=1}^\infty$ be a
corresponding orthonormal basis of $L^2(M)$. The interior spectral
data are $\D_{\rm sp}=\{\lambda_j,\pv_j|_U\}_{j=1}^\infty$.
We say that the data are
$\delta$-close if there is a choice of the eigenfunctions such that
\begin{equation}\label{data-sp}
 |\lambda_{1,j}-\lambda_{2,j}|<\delta,\qquad
 \|\pv_{1,j}-\pv_{2,j}\|_{C^{0,1}(U)}<\delta,\quad
 1\le j\le\delta^{-1}.
\end{equation}

\smallskip
\noindent\textit{(2) Interior heat kernel data.}
Let $p(t,x,y)$ be the heat kernel of $M$ with respect to the Riemannian
volume. The data $\D_{\rm h}$ are the values of $p$ on
$ (0,\infty) \times U\times U$. We say that the data are $\delta$-close if
\begin{equation}\label{data-h}
 \sup_{t>0}\sup_{x,y\in U}|p_1(t,x,y)-p_2(t,x,y)|<\delta .
\end{equation}

\smallskip
\noindent\textit{(3) Interior wave data.}
For $f\in\HH_T=L^2((0,T)\times U)$, let
$u$ solve $(\partial_t^2-\Delta_g)u=f$ on $(0,T)\times M$ with zero
initial data. The interior wave data $\D_{\rm w}$ are given by the
source-to-solution map $\Lambda_T f=u|_{(0,T)\times U}$. We say that the
data are $\delta$-close if
\begin{equation}\label{data-w}
 \|\Lambda_{1,T}-\Lambda_{2,T}\|_{\HH_T\to\HH_T}<\delta .
\end{equation}

Fix $r_0>0$. For $\D\in\{\D_{\rm sp},\D_{\rm h},\D_{\rm w}\}$ let
\begin{equation}\label{modulus}
 \omega_{\D}(\delta) :=\sup\GH(M_1,M_2),
\end{equation}
where the supremum is taken over $M_i\in\MC(n,D,K,v_0)$, open sets
$U_i\subset M_i$ containing balls of radius $r_0$, and isometries
$U_1\to U_2$ under which the data $\D$ are $\delta$-close.

\begin{mainthm}\label{optimal}
In every dimension $n\ge2$, the optimal stability of Gel'fand's inverse interior 
problem is logarithmic in the class $\MC(n,D,K,v_0)$ for each of the three types of data above.
More precisely, for any fixed $T\ge2D$, there exists $c_1,C_1,\alpha,\delta_0>0$ such that
\begin{equation}\label{two-sided}
 \frac{c_1}{|\log\delta|^{30}}\le \omega_{\D}(\delta)
 \le \frac{C_1}{|\log\delta|^\alpha},\qquad \textrm{for any }\,0<\delta<\delta_0,
\end{equation}
where the constants $c_1,C_1,\alpha,\delta_0$ depends on $n,D,K,v_0,r_0,T$.
The upper bound holds for arbitrary a priori bounds.
The lower bound holds for some fixed a priori bounds in each dimension,
even if the spectral, heat kernel and wave data are simultaneously
$\delta$-close.
\end{mainthm}

\begin{remark}
If the data of any one of the three types above are $\delta$-close for
sufficiently small $\delta>0$, then $M_1$ and $M_2$ are diffeomorphic
and the upper bound in \eqref{two-sided} holds also for the Lipschitz distance due to \cite{FIKLN},
\[
 d_L(M_1,M_2)\le C|\log\delta|^{-\alpha},
\]
where the Lipschitz distance $d_L$ is the infimum of
$\log\max\{\Lip(F),\Lip(F^{-1})\}$ over bi-Lipschitz homeomorphisms
$F:M_1\to M_2$.
\end{remark}

\begin{remark}
Under an additional a priori bound on $\|q\|_{C^{0,1}(M)}$ for a potential $q$, we obtain
a logarithmic stability estimate for the simultaneous determination of
the Riemannian manifold and the potential function $q$ from the interior
spectral data of the Schr\"odinger operator $-\Delta_g+q$, see \spectralthm.
\end{remark}




\subsection{Exponential instability in all dimensions}\label{intro-inst}
By Theorem~\ref{optimal}, an observation time $T=2D$ suffices for
logarithmic stability. Theorem~\ref{instability} shows that no choice
of a larger fixed $T$ yields H\"older stability in general, even if
the wave measurements \eqref{data-w} are supplemented by the spectral
and heat kernel measurements \eqref{data-sp} and \eqref{data-h}.

\begin{mainthm}\label{instability}
For every dimension $n\ge2$, there exist a smooth Riemannian metric $g_0$
on $\T^n$, a nonempty open subset $U\subset\T^n$ and two smooth Riemannian metrics $g_N^+,g_N^-$ on
$\T^n$, for all sufficiently
large integers $N$, satisfying the following properties.
\begin{enumerate}
\item $g_N^\pm\to g_0$ in $C^5(\T^n)$, $g_N^\pm=g_0$ on a fixed
neighborhood of $\overline U$, and
$\vol(\T^n,g_N^\pm)=\vol(\T^n,g_0)$.
\item The Gromov--Hausdorff distance satisfies
\begin{equation}\label{lower-dist}
 c_2N^{-6}\le \GH\big((\T^n,g_N^+),(\T^n,g_N^-)\big)\le C_2N^{-6}.
\end{equation}
\item For any fixed $T>0$, the interior spectral data, heat kernel data
and wave data on $U$ are simultaneously $\delta_N$-close under the
identity map of $U$, where
\begin{equation}\label{upper-data}
 \delta_N=C_T\exp(-cN^{1/5}).
\end{equation}
\item For $n\ge4$, the two manifolds can in addition be chosen to be
isospectral. 
\end{enumerate}
\end{mainthm}



\subsection{Quantitative unique continuation for the wave equation}

Stability estimates for Gel'fand's inverse problem in the general
geometric setting rely on quantitative unique continuation for waves
\cite{BKL16,BKL18,LaLe}, building on the work of Tataru
\cite{Ta,Ta99}. To recover distances with increasing accuracy, one
needs to continue a wave arbitrarily close to the characteristic
boundary of the maximal domain of unique continuation.
Previous estimates \cite{BKL2022,DHLL,FOblowup} exhibit an
exponential loss as one approaches the characteristic surface.
This exponential loss is responsible for the second logarithm in
the double-logarithmic stability estimates for Gel'fand's inverse
problem \cite{BKL2022,BILL2025,Lu}.
It was not known whether the exponential loss near the characteristic
surface could be avoided. In the following theorem we show that
a polynomial loss suffices on general Riemannian manifolds.
This is the key to the logarithmic stability estimate
in Theorem~\ref{optimal}.

Let $B(p,a)$ denote the open geodesic ball of radius $a$ centered at
$p\in M$. Consider the wave equation
\begin{equation}\label{wave}
 (\partial_t^2-\Delta_g+q)u=f\quad\text{in } M\times[-T,T],
\end{equation}
where $q$ is a real-valued smooth function on $M$. We define
\begin{equation}\label{omega}
 \Omega(h):=\big\{(x,t)\in(M\setminus B(p,a))\times[-T,T]\, : \,
 T-|t|-d(x,B(p,a))>\sqrt h\big\}.
\end{equation}

\begin{mainthm}\label{uc}
Let $(M,g)\in\MC(n,D,K,v_0)$ and $a,T>0$. 
Suppose that $u\in H^1(M\times[-T,T])$ is a solution of \eqref{wave}
with $f\in L^2(M\times[-T,T])$ satisfying
\[
 \|u\|_{H^1(M\times[-T,T])}\le\Lambda,\qquad
 \|u\|_{H^1(B(p,a)\times[-T,T])}\le\eps_0 .
\]
Then for $0<h<h_0$, we have
\begin{equation}\label{ucest}
 \|u\|_{L^2(\Omega(h))}
 \le \frac{C_3h^{-C_4}\Lambda}
 {\displaystyle\left(\log\left(1+
 \frac{\Lambda}{\|f\|_{L^2(M\times[-T,T])}+\eps_0}\right)\right)^{2/3}} .
\end{equation}
The constants $C_3,C_4,h_0>0$ depend only on $n,D,K,v_0,T,a,\|q\|_{C^0}$.
\end{mainthm}

The point of \eqref{ucest} is the polynomial dependence on $h^{-1}$.
This gives a single logarithm in the upper bound of
Theorem~\ref{optimal}, in place of the double logarithm in the earlier results.

\subsection{Recovery of a potential from wave measurements}
\label{hs:intro}
As an application of our methods, we consider the inverse problem
studied by \cite{FO}, where the metric is
Euclidean and only potential $q$ is unknown.

Suppose that the sources and the observations are in the half-space
$H=\{x_1>0\}\subset\R^n$. For $f\in\HH=L^2((0,T)\times H)$, and let $u$ solve
\[
 (\partial_t^2-\Delta+q)u=f\quad\text{in }(0,T)\times\R^n,\qquad
 u|_{t=0}=\partial_tu|_{t=0}=0.
\]
Define the source-to-solution map by
\[
 \Lambda_{q,T}f=u|_{(0,T)\times H}.
\]
For $E>0$, let
\[
 \mathcal Q_E=\{q\in C^\infty(\R^n):\|q\|_{C^3(\R^n)}\le E\}.
\]
For a compact set $W\Subset\{x_1<0\}$, define the modulus of continuity
\[
 \omega_{T}(\delta):=\sup\|q_1-q_2\|_{L^2(W)},
\]
where the supremum is taken over all $q_1,q_2\in\mathcal Q_E$ satisfying
\[
 \|\Lambda_{q_1,T}-\Lambda_{q_2,T}\|_{\HH\to\HH}\le\delta.
\]

\begin{samepage}
\begin{mainthm}\label{hs:thm}
Let $n\ge2$, $E>0$, and let $W\Subset\{x_1<0\}$ be a compact set
with nonempty interior. Suppose that $T>2d_W$, where
$d_W=\max_{x\in W}(-x_1)$. Then the modulus of continuity
$\omega_{T}(\delta)$ defined above for the recovery of the potential
$q\in\mathcal Q_E$ from wave measurements in the half-space $H$ satisfies
\begin{equation}\label{hs:mod}
 \frac{c}{|\log\delta|^6}\le\omega_{T}(\delta)
 \le\frac{C}{|\log\delta|^\beta},\qquad \textrm{for any }\,0<\delta<\delta_0,
\end{equation}
where the constants $c,C,\beta,\delta_0>0$ depend only on $n,E,W,T$.
\end{mainthm}
\end{samepage}


The planar case of Theorem \ref{hs:thm} has been formalized in Lean \cite{WaveLean}, see Section~\ref{hs:lean}.

\subsection*{AI statement}
The proofs of the main results are produced by ChatGPT 6.3 Astra and Claude Fable 5.2, based on the authors' previous works on the topic.

\section{Ideas of the proofs}\label{ideas}

The proof of the upper bound in Theorem~\ref{optimal} has two parts.
We first prove the quantitative unique continuation estimate of
Theorem~\ref{uc}. We then use it to reconstruct the manifold from
each of the three types of data. The lower bound follows from the
examples in Theorem~\ref{instability}. Finally, we adapt both
arguments to recover a potential in a half-space
(Theorem~\ref{hs:thm}).

\subsection{Quantitative unique continuation}\label{intro-proof}
To recover distances with increasing accuracy, one has to continue
a wave arbitrarily close to a characteristic surface. In the
double-logarithmic stability estimates for the inverse spectral
problem \cite{BKL2022,BILL2025,Lu}, the second logarithm arises in
this step.

To see how Theorem~\ref{uc} removes this logarithm, suppose that $f=0$ and
$\Lambda=1$. In the reconstruction one takes both $h$ and the desired
upper bound for $\|u\|_{L^2(\Omega(h))}$ to be powers of a small
parameter $\eps$. With the factor $\exp(h^{-C})$ in front of a
negative power of the logarithm, as in \cite{Lu}, the
resulting sufficient condition on the observation error is
$\eps_0\le\exp(-\exp(C\eps^{-C'}))$. With \eqref{ucest} it suffices
to take $\eps_0\le\exp(-C\eps^{-C'})$.

In our proof the number of successive continuation steps along a
minimizing geodesic stays bounded as $h\to0$. We first explain the
difficulty in doing this. Consider, for simplicity, the level surfaces
of $\psi(x,t)=(b-r(x))^2-t^2$, where $r(x)=d(x,p)$ is smooth in the
annulus under consideration. Since
$|\nabla_x\psi|^2-|\partial_t\psi|^2=4\psi$, the lower bound in the
noncharacteristic condition degenerates as $\psi$ tends to zero.
In the local estimates of \cite{BKL16,BKL18,BILL2025,LLY} the radii of the
space-time balls decrease accordingly. This increases the number of
successive applications of the local estimate, as in the continuation
from a cylinder in \cite[Section~3]{BKL16}. The loss in the frequency
up to which one has an estimate accumulates at each step.

It is instructive to consider the global Carleman estimate of Filippas
and Oksanen \cite{FOblowup} for the Euclidean wave operator. As pointed out in
\cite[Remarks~2.7 and 2.11]{FOblowup}, even in this case the amount by which
one can decrease the level of the weight in one application tends to
zero. Indeed, writing $\rho$ for a lower bound on the weight $\pv$, the
estimate contains a remainder of the form
\[
 e^{-c\rho^2\tau}\|e^{\tau\pv}v\|_{H^1}^2 .
\]
If $\pv\le\gamma$ on $\supp v$, then on removing the weight at the
level $\gamma-\Delta$ this gives, up to a polynomial in $\tau$, the
factor
\begin{equation}\label{oldloss}
 \exp\big((2\Delta-c\rho^2)\tau\big).
\end{equation}
Thus decay of \eqref{oldloss} as $\tau\to\infty$ requires
$2\Delta<c\rho^2$. The corresponding continuation step in
\cite[Proposition~4.3]{FOblowup} is of order $\rho^2$. The number of steps
from a fixed level to the level $\rho$ is of order $\rho^{-2}$. A loss
of a fixed power of $\rho^{-1}$ in each step already gives a factor
of the form $\rho^{-C/\rho^2}$.

The estimate in \cite[Theorem~1.1]{FOblowup} has logarithmic power $1$ with
an a priori bound on the Euclidean diamond. In Theorem~\ref{uc} we use
an a priori bound on the whole cylinder $M\times[-T,T]$. In particular,
for the homogeneous equation we can extend the solution to all times
with a uniform energy bound.

\smallskip
\noindent\emph{The integral transform and the Carleman weight.}
Following earlier work of Rauch and Taylor and of Lerner,
Robbiano \cite{R91} used an integral transform in time to reduce unique
continuation for waves on a finite time interval to an elliptic
problem. See also Vessella \cite{V}.
Let $[-\ell,\ell]$ be the observation interval and $a_*$ the radius
of the observation ball, after a fixed rescaling of the metric and
time so that $0<\ell\le1$. A single elliptic Carleman estimate
gives a bound for a time average of the wave at $t=0$ on the ball
of radius $a_*+\ell-\beta$, where $\beta>0$ can be arbitrarily small.
Let
\[
 r=d_{g_*}(x,p),\qquad s=a_*+\ell-r .
\]
At $t=0$ the characteristic surface $r+|t|=a_*+\ell$ meets each
radial geodesic at $s=0$. The annulus in which we wish to estimate
$u$ is $a_*\le r\le a_*+\ell-\beta$, or equivalently
$\beta\le s\le\ell$.

For a homogeneous wave $u$ we introduce the integral transform
\begin{equation}\label{transform}
 W(x,z)=\int_{\R}K_\mu(t,z)u(x,t)\dd t .
\end{equation}
Even on the observation ball we have no measurements for $|t|>\ell$.
The kernel must therefore serve two purposes. It should transform
the wave equation into an elliptic equation, and its decay for
$|t|>\ell$ should compensate for the growth of the Carleman weight
on the observation ball. We construct the kernel and the weight
together.

More precisely, we construct $K_\mu$ satisfying
$(\partial_t^2+\partial_z^2+\mu^2 V(z))K_\mu=0$ up to an exponentially
small error. Thus the corresponding operator acting on $W$ is
$\Delta_{g_*}+\partial_z^2+\mu^2 V(z)-q_*(x)$, where $q_*$ is the
rescaled potential. For a function $w$ obtained in the construction of
the kernel we have
\begin{equation}\label{decay}
 \int_{|t|\ge s}|K_\mu(t,z)|\dd t\le C e^{-\mu w(s,z)},
 \qquad w(s,0)\ge cs^{3/2},
\end{equation}
for $0\le s\le2$ and $|z|\le Z$, where $Z>0$ is fixed.
We use the same function in the Carleman weight
$\Phi=w(s,z)+d\,w(s,z)^2$, where $d=\beta^3$.

The inner radial cutoff varies where $2d\le a_*-r\le4d$, inside
the observation ball. There we use \eqref{decay} with $s=\ell$ to
estimate the unknown part of \eqref{transform}. The outer radial
cutoff varies where $2d\le s\le4d$, between the annulus and the
characteristic surface at $t=0$. There we use \eqref{decay} with
$s=0$ to estimate the whole integral. In the two regions we have,
respectively,
\begin{align*}
 |s-\ell|\le 4d &\quad\Longrightarrow\quad
     \Phi-w(\ell,z)\le Cd,\\
 |s|\le 4d &\quad\Longrightarrow\quad
     \Phi-w(0,z)\le Cd.
\end{align*}
Here it is essential to subtract the two exponents at the same $z$
before taking the supremum. On the other hand, on the annulus to be
estimated we have $\Phi(s,0)\ge c\beta^{3/2}$. Hence, on removing the
weight, the factor corresponding to \eqref{oldloss} is
\begin{equation}\label{newloss}
 \exp\big(\mu(Cd-c\beta^{3/2})\big),\qquad d=\beta^3 .
\end{equation}
The positive term in the exponent depends only on the thickness of the
cutoff regions. In particular it stays of order $\mu\beta^3$ when
$\ell$ is fixed and $\beta$ tends to zero.

Why does the function $w$ in \eqref{decay} give a Carleman weight?
The kernel is constructed by integrating an exponential with a complex
phase $F(\tau;t,z)$ satisfying
$F_\tau=F_t^2+F_z^2+V$. Where the phase is evaluated at a critical
point $\tau_c=\tau_c(s,z)$ in the variable $\tau$, we write
$-F(\tau_c;s,z)=w+\iu\psi$. Taking real and imaginary parts gives
\[
 |\nabla w|^2+V=|\nabla\psi|^2,\qquad
 \langle\nabla w,\nabla\psi\rangle=0
\]
in the $(s,z)$-plane. Put $H_0=|\nabla w|^2+V$ and let $e$ be a
unit vector tangent to a level curve of $w$. Differentiating the
second identity in the direction $\nabla\psi$ gives
\[
 \tfrac12\langle\nabla w,\nabla H_0\rangle+\Hess w(e,e)H_0=0 .
\]
This is precisely the limiting equality in the Carleman estimate.
By real analyticity it extends from the region where the critical
point is used to the whole region $w>0$. The term $d\,w^2$ in
$\Phi$ makes the corresponding inequality strict.

There is an additional difficulty even for geodesic balls in Euclidean
space. For the phase $w_0=\frac23(s-z)_+^{3/2}$ the second derivative
tangent to a level curve in the $(s,z)$-plane is zero, whereas the
angular second derivatives are negative. We need the former to be a
lower bound for the latter. We take $V(z)=4(z-\kappa z^2)$ with a
small fixed $\kappa>0$. This gives $w=\frac23\Theta_+^{3/2}$, where
$\Theta=s-z+O(\kappa)$, and
\[
 \Hess w(e,e)=\big(-\kappa/3+O(\kappa^2)\big)\sqrt{\Theta}
 \quad\text{on }\{\Theta>0\}.
\]
In the angular directions the Hessian is $-w_s\Hess r$. The desired
comparison now follows by Hessian comparison after a fixed rescaling.
The perturbation by $\kappa$ has to be made already in the kernel.
Changing the weight alone by an amount of order $\kappa$ would introduce
an error in \eqref{newloss} which the term $c\beta^{3/2}$ could no
longer absorb.

\smallskip
\noindent\emph{Propagation along a geodesic.}
Laurent and L\'eautaud \cite[Sections~1.3 and~4]{LaLe} attribute to
Tataru the idea of propagating low-frequency estimates. They bound
the high frequencies only at the end. Here we propagate
estimates for a time average of the wave.
Denote by $\B_\mu u$ the time convolution with $K_\mu(\cdot,0)$
normalized to have integral one. For $\mu\ge C\beta^{-60}$, the
resulting estimate is
\begin{equation}\label{one-step}
 \|\B_\mu u(0)\|_{L^2(B(p,a_*+\ell-\beta))}
 \le e^{C\mu}\sup_{|t|\le\ell}\|u(t)\|_{L^2(B(p,a_*))}
     +e^{-c\mu\beta^{3/2}}\sup_{t\in\R}\|u(t)\|_2 .
\end{equation}
Since $\B_\mu u$ solves the same wave equation, we can apply
\eqref{one-step} to this solution at the next step. Subdivide a
minimizing geodesic into a fixed number $J$ of segments and take
$\beta$ proportional to $\sqrt h/J$. With $\mu_{j+1}=\beta^3\mu_j$,
the exponent of the error at step $j$ after all subsequent applications
satisfies
\[
 -c\mu_j\beta^{3/2}+C\sum_{k>j}\mu_k
 \le -c\mu_j\beta^{3/2}+2C\mu_j\beta^3
 \le -\tfrac c2\mu_j\beta^{3/2}.
\]
The ratio $\mu_1/\mu_J=\beta^{-3(J-1)}$ is a fixed power of $\beta^{-1}$.
Although the number of geodesics used to cover the domain increases
as $h\to0$, the iterated time convolution is the same for all of them.
We first sum the estimates over this covering and only then recover
$u$ from the regularized solution. Thus we use the bound $C\mu^{-2/3}$
for the first absolute moment of the normalized kernel only at the
end of the argument.

More precisely, returning to the original scale and writing $\eta=\sqrt h$
and $\lambda=\mu_J$, we obtain
\[
 \|u(0)\|_{L^2(B(p,a+T-\eta))}
 \le e^{C\lambda\eta^{-3(J-1)}}\sup_{|t|\le T}\|u(t)\|_{L^2(B(p,a))}
       +C\lambda^{-2/3}E,\qquad \lambda\ge C\eta^{-60},
\]
where $E^2=\|\partial_tu(0)\|_2^2+\|\nabla u(0)\|_2^2+
\|\sqrt q\,u(0)\|_2^2$. Optimizing in $\lambda$ and applying the estimate
on the intervals centered at $t$ of half-length $T-|t|$ gives
\eqref{ucest} for $f=0$. The general case follows by Duhamel's formula.

\subsection{Reconstruction from interior measurements}\label{intro-rec}
Let $S\subset M$ be an open set. In the Boundary Control method one
recovers $d(x,S)$ as the infimum of the times $t$ for which $x$
belongs to the domain of influence $\{y\in M:d(y,S)<t\}$. To distinguish
two such domains with times differing by $\eta$, one needs a quantitative
unique continuation estimate in which the dependence on $\eta$ is
explicit, see \cite{BILL2025,FO,FOblowup,Lu}.

The geometric part of the reconstruction is common to the three
problems. Let $U_k\subset U$ be sets of small diameter and let
$M_\alpha$ be a union of domains of influence
\[
 M_\alpha=\bigcup_{k:\,\alpha_k>0}M(U_k,\alpha_k),\qquad
 M(S,t)=\{x\in M:d(x,S)<t\}.
\]
From the volumes of such unions one can determine which intersections
of thin distance annuli are nonempty, up to a small error in the radii.
This gives an approximation to the set of distance functions
$x\mapsto d(p,x)$ on a ball in $U$, for $p\in M$. For the
construction of boundary distance functions from such intersections,
see \cite[(8) and Lemma~1]{KKL04} and \cite[Lemma~5.4]{BILL2025}.
We describe how to obtain the required volumes from each type of data.

\smallskip
\noindent\emph{Spectral data.}
For a Schr\"odinger operator $-\Delta_g+q$ the volume is replaced by
$\int_{M_\alpha}\pv_1^2\dd V_g$, where $\pv_1$ is the positive normalized
first eigenfunction. Adding the same constant to $q$ and the eigenvalues,
we may assume $q\ge1$. The idea of approximating the restriction of
the first eigenfunction to a domain of influence was used in
\cite[Theorem~6]{KKL04} for boundary data. For interior data we follow
\cite[Sections~4--6]{Lu}. Among finite
sums $v$ of eigenfunctions satisfying an energy bound, one minimizes
$\|\pv_1-v\|_2^2$ subject to the condition that the wave with initial
displacement $v$ and zero initial velocity is small on
$U_k\times[-\alpha_k,\alpha_k]$ for each $k$ with $\alpha_k>0$.
By finite propagation speed and quantitative unique continuation,
$\pv_1-v$ then approximates $\one_{M_\alpha}\pv_1$.

The dependence on the observation radius $a$ in Theorem~\ref{uc}
cannot be omitted, as one sees by taking $q=1$, $u(x,t)=\cos t$
and letting $a\to0$. The diameters of the sets $U_k$ tend to zero in the reconstruction.
However, the nonzero radii $\alpha_k$ needed outside the known part
of the manifold in \cite[Section~4.2]{Lu} have a fixed positive lower
bound. Using
\[
 M(U_k,\alpha_k)=M\big(M(U_k,a),\alpha_k-a\big),\qquad \alpha_k>a,
\]
we can enlarge $U_k$ by a fixed $a>0$ within $U$ and shorten the
corresponding time by $a$. Thus the radius of the observation ball
in Theorem~\ref{uc} can be kept fixed. By the estimate at time zero
in Proposition~\ref{timeprop}, to approximate the integrals with error
$C\eta$ it suffices to take $\delta\le\exp(-C\eta^{-P})$ for some
fixed $P>0$.

For the reconstruction of the metric and the potential we explain
the changes needed in \cite{Lu} under the assumptions \eqref{class}.
We give an estimate for distance coordinates. To estimate the error
of the graph Laplacian we compare the average of $\pv_1$ over a small
ball with its value at the center. Integrating
$\Delta_g\pv_1=(q-\lambda_1)\pv_1$ over concentric balls and using
Hessian comparison gives the required estimate without differentiating
the curvature.

\smallskip
\noindent\emph{Wave data.}
We use the minimization method of Oksanen \cite{Oks}. Put $G=M_\alpha$
and let $Wf$ be the wave at time $D$ due to an interior source $f$
supported in the set $\Sigma_\alpha$ defined in Section~\ref{wave-upper}.
Then $Wf$ is supported in $\overline G$. By the Blagovestchenskii
identity the data $\Lambda_{2D}$ determine $\|Wf\|_2^2$. Moreover,
$\langle Wf,\one_G\rangle=\int_M Wf\dd V_g$ is known from the source.
Thus, on expanding the square, we see that the data determine
\[
 V_\gamma(G)=\vol(G)-
 \min_f\big(\|Wf-\one_G\|_2^2+\gamma\|f\|_2^2\big).
\]
To estimate the minimum we smooth the adjoint wave in time,
differentiate the resulting average and apply the estimate at time
zero to the corresponding cosine wave. Taking $\gamma=e^{-A}$ with
$A=C\eta^{-P}$ gives an error at most $C\eta$.

\smallskip
\noindent\emph{Heat kernel data.}
The recovery of the spectral data from the heat kernel in
\cite[Lemma~5.1]{HL} involves separating the distinct eigenvalues.
Since the gaps can be arbitrarily small, we use the heat kernel
directly in the above minimization. The difficulty is that the
squared norm of the minimizing source can be of order $e^A$. Thus a
small error in the quadratic form may give a large error in the minimum.

We average the waves $k$ times over intervals of length $2\eta/k$.
The resulting operator $F_k$ is a contraction and preserves the
integral. In the expression for $V_\gamma(G)$, after expanding the
square, we replace only $\|Wf\|_2^2$ by $\|F_kWf\|_2^2$ and denote
the resulting value by $V_{\gamma,k}(G)$. By finite propagation
speed $F_kWf$ is supported in the closed $\eta$-neighborhood of $G$.
Completing the square with $\one_{M(G,\eta)}$ in place of $\one_G$
gives
\[
 V_\gamma(G)\le V_{\gamma,k}(G)\le\vol(M(G,\eta))
 \le\vol(G)+C\eta .
\]
The important point is that this estimate is uniform in $k$. We can
therefore choose the order of averaging after fixing $\gamma$.

The multiplier of $F_k$ at an eigenvalue $\lambda$ of $-\Delta_g$ is
$\sinc(\eta\sqrt\lambda/k)^k$, where $\sinc s=\sin(s)/s$ for $s\ne0$
and $\sinc 0=1$. For $k=\lceil4A\rceil$ we approximate
\[
 \sinc(\eta\sqrt\lambda/k)^{2k}\cos(t\sqrt\lambda),\qquad |t|\le2D,
\]
uniformly for $\lambda\ge0$ by a polynomial in $e^{-\lambda/L_\eta}$,
where $L_\eta$ is of order $k^2/\eta^2$. The approximation error is
at most $Ce^{-2A}$ and the sum of the absolute values of the
coefficients is at most $e^{CA/\eta}$. Each monomial gives a heat
operator at a known time. The resulting error in comparing the minima
is bounded by $Ce^A(e^{-2A}+\delta e^{CA/\eta})$. Thus it suffices to
take $\delta\le\exp(-C\eta^{-P-1})$. In fact, measurements at no more than
$C|\log\delta|$ times in $[c/|\log\delta|,C/|\log\delta|]$ suffice,
see Remark~\ref{few-times}.

\subsection{Exponential instability}\label{ideas-inst}
The main difficulty in Theorem~\ref{instability} is to make the
interior spectral data exponentially close. The metrics in our
examples differ by a change of phase of an oscillation of frequency
$N$ away from $U$. By \eqref{data-sp}, to obtain an error
$\exp(-N^{1/5})$ we have to compare the restrictions of the first
$\lfloor\exp(N^{1/5})\rfloor$ eigenfunctions individually, even when
the corresponding eigenvalues are arbitrarily close. Most of these
eigenfunctions have wavelengths much shorter than the period of the
oscillation. We explain first in dimension two how a change of phase
can have an exponentially small effect on the restrictions of all
these eigenfunctions.

On a rectangular torus with coordinates $(x,y)$ of periods $24$ and
$2\pi$, consider the metrics
\begin{equation}\label{surface}
 \begin{split}
 g_{N,s}&=\rho_s(dx^2+dy^2),\qquad \theta=N(y+x/\sqrt3),\\
 \rho_s&=R(x)^2+N^{-6}\big(\chi_1(x)\cos\theta+
             \chi_2(x)\cos(\theta+s)\big)+p_N(x,y),
 \qquad 0\le s\le\pi .
 \end{split}
\end{equation}
The functions $\chi_1,\chi_2$ are nonnegative, of Gevrey class of order two and
supported in disjoint intervals on which $R=1$. We fix the lift of $x$
on each interval. The observation set $U$ is a strip on which $R$ is a
small fixed constant $r=10^{-3}$. The common perturbation $p_N$,
supported away from $U$ and the two oscillations, will be chosen later.
We take $g_N^+=g_{N,0}$ and $g_N^-=g_{N,\pi}$, with common limit
$g_0=R^2(dx^2+dy^2)$. A translation in $y$ changes the phase of both
oscillations by the same amount. The two metrics differ in the
\emph{relative} phase, see Figure~\ref{fig:bands}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.542cm,y=1cm,>=Stealth,font=\small]
 \draw[thin,gray,->] (-12,2.52)--(12.55,2.52) node[right] {$x$};
 \draw[ink,semithick] (-12,3.04)
  .. controls (-10.9,3.04) and (-10.8,3.45) .. (-9.45,3.45)
  --(-5.75,3.45) .. controls (-4.65,3.45) and (-4.65,2.66) .. (-3,2.66)
  --(3,2.66) .. controls (4.25,2.66) and (3.9,3.45) .. (4.85,3.45)
  --(7.08,3.45) .. controls (7.55,3.45) and (7.41,2.66) .. (8,2.66)
  --(10,2.66) .. controls (11.25,2.66) and (10.7,3.04) .. (12,3.04);
 \node[anchor=east] at (-12.15,3.14) {$R(x)$};
 \node[above] at (-7,3.47) {$\supp\chi_1$};
 \node[above] at (6,3.47) {$\supp\chi_2$};
 \node[above,accent] at (0,2.87) {$U$};
 \draw[accent,thin] (0,2.9)--(0,2.65);
 \foreach \x in {-8,-6,5,7} {
  \draw[gray,densely dotted] (\x,3.4)--(\x,2.18);
 }
 \foreach \y/\txt/\shift in {1.24/0/0,0/\pi/.185} {
   \begin{scope}[yshift=\y cm]
    \node[anchor=east] at (-12.2,.46) {$s=\txt$};
    \fill[accent!6] (-3,0) rectangle (3,.92);
    \fill[accent!6] (8,0) rectangle (10,.92);
    \fill[accent!60] (-.25,0) rectangle (.25,.92);
    \foreach \x/\dx in {-8/0,5/\shift} {
      \begin{scope}
        \clip (\x,0) rectangle (\x+2,.92);
        \fill[band!8] (\x,0) rectangle (\x+2,.92);
        \foreach \j in {-1,0,...,12} {
         \draw[band,line width=.95pt] ({\x+.37*\j+\dx},0)
           --({\x+.37*\j+\dx-1.6},.92);
        }
      \end{scope}
    }
    \draw[thin,ink] (-12,0) rectangle (12,.92);
    \foreach \x in {-11.97,11.97} {
      \draw[ink,thin,->] (\x,.26)--(\x,.67);
    }
   \end{scope}
 }
\end{tikzpicture}
\caption{The two metrics in \eqref{surface}, shown on a fundamental
rectangle. The position of the first oscillation is fixed. The second
is translated by half a period. The small value of $R$ on the two
intervals on either side of the second oscillation is independent of
$N$.}\label{fig:bands}
\end{figure}

Write $P_s(\lambda)=-\partial_x^2-\partial_y^2-\lambda\rho_s$.
On the strip $2<x<10$, containing only the second oscillation,
$\partial_s\rho_s=N^{-1}\partial_y\rho_s$. Thus for any solution
of $P_s(\lambda)u=0$ on this strip we have
\begin{equation}\label{generator}
 P_s(\lambda)\big(N^{-1}\partial_yu\big)=\lambda(\partial_s\rho_s)u .
\end{equation}
If we could solve this equation with a function supported in the strip,
the variation of each eigenvalue would vanish by testing against the
eigenfunction. The same argument applied to the derivative of the
resolvent with a source in $U$ would give zero variation of the
resolvent on $U$. The problem is therefore to cut off the infinitesimal
translation in \eqref{generator} with an exponentially small error.

Let $k=\sqrt\lambda\le\exp(N^{1/5})$ and normalize $u$ in $H^1$ on the
strip. Take $\zeta=1$ on the second band, with both cutoff regions
where $R=r$ and $p_N=0$. There the Fourier coefficients in $y$ satisfy
\[
 u_j''=(j^2-r^2k^2)u_j .
\]
For $k\ge N$ the coefficients with $|j|>k/20$ are exponentially small
in the interior of these intervals. For $k<N$, it suffices to retain one
index nearest to zero in each residue class modulo $N$, since all the
other coefficients are exponentially small. The equation on the strip
preserves the residue classes. Thus in the latter case one can subtract
$\iu j$ times the solution in the corresponding residue class from
$\partial_yu$ before multiplying by $\zeta$. This cancels the retained
coefficient at both transitions.

For $k\gg N$, many indices $|j|\le k/20$ can belong to the same residue
class. We isolate each such $j$ in Section~\ref{sec:local} by an approximate solution
$v_j$ across the oscillatory band which agrees at \emph{both} ends with
the projection of $u$ onto the $j$-th harmonic and at most two other
harmonics of indices of absolute value at least $k/2$. Consequently
\[
 w=\frac{\zeta}{N}\left(\partial_yu-\sum_j\iu jv_j\right)
\]
solves \eqref{generator} in place of $N^{-1}\partial_yu$ up to an error
smaller than any fixed negative power of $\exp(N^{1/5})$.

\smallskip
\noindent\emph{Separation of angular frequencies.}
We indicate the reason for the choice of the slope $1/\sqrt3$.
For $N\le k<N^3$, on writing $u_j(x)=e^{\iu jx/\sqrt3}f_j(x)$,
the characteristic roots for $f_j$ are
\[
 \tau_j^\pm=\pm\sqrt{k^2-j^2}-j/\sqrt3 .
\]
On the circle $\xi^2+\nu^2=k^2$, exchanging the two points with the
same value of $\xi-\nu/\sqrt3$ and changing the sign of $\xi$ give
two reflections. The orbit of $(\sqrt{k^2-j^2},j)$ under these
reflections has only three possible second coordinates,
\[
 j,\qquad -\tfrac12j\pm\tfrac{\sqrt3}{2}\sqrt{k^2-j^2}.
\]
Only the first is small compared with $k$. Since the indices in the
residue class are spaced by $N$, the same separation persists when
one groups roots within $N^{19/20}$ of one another. This allows us to
isolate the group by a Fourier cutoff in $x$ and estimate its error
using the Gevrey bounds on the oscillation.

For $N^3\le k\le\exp(N^{1/5})$ the coefficient $k^2N^{-6}$ of the
oscillation can be very large. In this range we construct two
approximate traveling waves in the opposite axial directions which
have only the $j$-th harmonic at both ends of the band. In fact, for
$|j|\le k/20$ the derivative of $y+x/\sqrt3$ along either of the
corresponding unit directions is bounded away from zero. This permits
successive integrations by parts in solving the transport equations.
Green's formula with the two traveling waves determines the two
transmitted amplitudes of the $j$-th coefficient up to an exponentially
small error, independently of the size of the other coefficients.

\smallskip
\noindent\emph{Nearly equal eigenvalues.}
For an isolated simple eigenvalue the residue of the restricted
resolvent determines the restriction of the normalized eigenfunction
up to sign. Two eigenvalues may, however, be so close that we cannot
separate their contributions to the resolvent with sufficient accuracy.
We choose a small common perturbation
$p_N$ on the two sides of $U$ so that, whenever this happens, \emph{both}
eigenfunctions are small on $U$. To do this we average second differences
of the sums of the first $i$ eigenvalues with respect to the perturbation
parameters. At a common choice of the parameters for $s=0,\pi$, the
min--max principle applied to two nearly equal eigenvalues implies that
the first variations on their span are close to scalar matrices. Localizing
the variations shows that $(u_i+\iu u_j)^2$ is nearly constant on the
two strips supporting the variations. The eigenfunction equations force
these constants to be small, and the equation on the intervening strip
gives the smallness on $U$.

\smallskip
\noindent\emph{The Gromov--Hausdorff lower bound.}
To prove the lower bound in \eqref{lower-dist}, one has to consider
arbitrary correspondences between the two tori. We choose $R$
so that every isometry of $g_0$ has the form $(x,y)\mapsto(x,\pm y+b)$.
If the Gromov--Hausdorff distance were $o(N^{-6})$, then,
after composing with an isometry of the background metric, a comparison
map would differ from the identity by a displacement of order $N^{-6}$.
The first variation of squared distances along short segments contains
a term linear in the difference of the displacements at the endpoints.
Take three segments starting at the same point with vectors
\[
 \big(l,-l/\sqrt3+2\pi j/N\big),\qquad j=-1,0,1 .
\]
In the $N$-th Fourier coefficient in $y$, translation of the endpoint
gives the same phase for all three vectors. Hence the second difference
with coefficients $1,-2,1$ cancels the displacement term exactly.
The same second difference applied to the integral of the perturbation
along the segments gives, up to a nonzero factor,
\[
 \int_0^1\chi_i(x+tl)\big(\cos(2\pi t)-1\big)\dd t ,
\]
which is strictly negative for suitable $x$ and $l$. A translation by
$b$ in $y$ would therefore require both $e^{\iu Nb}$ and $-e^{\iu Nb}$
to tend to $1$, one on each band. A reflection in $y$ reverses the
slope and its contribution tends to zero by integration along the
segments. This proves the lower bound. For dimension three we take
a product with a fixed circle, choosing its length so as to preserve
the ordering of the measured eigenvalues.

\smallskip
\noindent\emph{The isospectral examples.}
In dimension four we add two angular variables and prescribe the
oscillatory part of the inverse metric so that in the Fourier mode
$m=(m_1,m_2)\in\Z^2$ in these variables it contributes a multiple of
\[
 \operatorname{Re}\big((m_1\pm\iu m_2)^2 e^{\iu N(y+x/\sqrt3)}\big).
\]
For each $m\ne0$ the two operators are conjugate by a translation
$y\mapsto y+s_m$, where $Ns_m=-4\arg(m_1+\iu m_2)$ modulo $2\pi$.
For $m=0$ they coincide. This proves isospectrality by the method
of torus actions, see \cite{Go,Sch} and the survey \cite{GPS}.

To compare the eigenfunctions we must use the \emph{same} identification
of $U$ for all $m$. On the harmonic $e^{\iu\ell y}$ the translation
acts by multiplication by $e^{\iu\ell s_m}$. For a single harmonic
this factor can be absorbed in the choice of the eigenfunction, but
two harmonics in general acquire different factors. We use the
separation of angular frequencies in Section~\ref{sec:local} and four
common variations of the metric to prove the following fact. For a
normalized eigenfunction of frequency at most $\exp(N^{1/5})$ in a
fixed sector $m\ne0$, $\ell\equiv b\pmod N$, all but at most one
$y$-harmonic are exponentially small on $U$ in the sense of
\eqref{nc:observed}. We adjust the phase of each complex eigenfunction
using this harmonic and then take real and imaginary parts in
conjugate pairs of sectors.
This gives real orthonormal bases whose restrictions are exponentially
close under the identity map of $U$. Products with flat tori give the
examples in all higher dimensions.

Finally, the factor $\lambda^{-1/2}$ in the sine propagator controls
the contribution of the unmeasured eigenfunctions to the wave data.
For the heat kernel a separate argument is needed as $t\to0$, even on
the diagonal. Since the metrics agree on a fixed neighborhood of
$\overline U$, finite propagation speed and the Gaussian integral
representation of the heat operator give a bound $Ce^{-c/t}$ for the
difference of the two kernels on $U\times U$. For the remaining times
we use the matched spectral data.

\smallskip
\noindent\emph{The lower bound in Theorem~\ref{optimal}.}
By part~(1) of Theorem~\ref{instability} we may fix the parameters
in \eqref{class} and $r_0$ independently of $N$. For sufficiently small $\delta>0$, taking
\[
 N=\left\lceil\big(c^{-1}\log(2C_T/\delta)\big)^5\right\rceil
\]
in \eqref{upper-data} gives $\delta_N<\delta$ and $N\le C|\log\delta|^5$.
Thus \eqref{lower-dist} gives $cN^{-6}\ge c'|\log\delta|^{-30}$ as a
lower bound even for all three data sets together. For $n\ge4$, taking $\delta=J^{-1}$
gives the example in the introduction. For spectral and heat kernel
data alone one may fix $T=1$.

\subsection{Recovery of a potential in a half-space}\label{ideas-hs}
For the upper bound in Theorem~\ref{hs:thm} we follow the method
of Filippas and Oksanen \cite{FO} to recover inner products of waves
on domains of influence. The time-zero estimate underlying
Theorem~\ref{uc} gives the required approximation by waves at a cost
bounded by a single exponential. In the half-space the domains of
influence of $H$ are the half-spaces $H_s=\{x_1>-s\}$. Subtracting
the inner products at two nearby depths gives the inner product
on a thin slab. The first arrival of a wave from the slab determines
its initial velocity averaged across the slab, up to an error that
tends to zero with the thickness of the slab. We use this estimate
to compare the waves in a neighborhood of $K$. Sending a thin pulse
from $H$ towards $K$ and testing the equation for the difference
of the waves near the first arrival gives the estimate for the
potential.

For the lower bound we use a simpler version of the change of phase
in Theorem~\ref{instability}. A single tangential oscillation suffices
since the potentials are compared in fixed coordinates. Changing the
phase by $\pi$ reverses the sign of the potential. When we subtract
the two wave responses, all even orders of scattering cancel.
We estimate the remaining terms directly and sum the estimates
to obtain the exponential bound in \eqref{hs:pair}.

\smallskip
\noindent\emph{Organization of the paper.}
We prove Theorem~\ref{uc} in Sections~\ref{kernel}--\ref{steps}
and the stability estimates of Theorem~\ref{optimal} and \spectralthm\
in Section~\ref{application}. Section~\ref{sec:geometry} gives two
lemmas for estimating the Gromov--Hausdorff distance from below.
We construct the examples in dimensions two and three in
Section~\ref{sec:low} and in higher dimensions in Section~\ref{sec:high}.
The local estimate used in both constructions is proved in
Section~\ref{sec:local}. We complete the proof of
Theorem~\ref{instability} in Section~\ref{sec:transfer} and prove
Theorem~\ref{hs:thm} in Section~\ref{hs:section}.

\section{An integral transform in the time variable}\label{kernel}

In Sections~\ref{kernel}--\ref{steps} we prove Theorem~\ref{uc}.
We denote the potential in \eqref{wave} by $Q$, where $1\le Q\le Q_0$,
to distinguish it from the potential $q$ in the inverse spectral problem.
Throughout the paper, $c,C$ denote positive constants which may change
from line to line. We write $A\asymp B$ if $cB\le A\le CB$.
The norm $\|\cdot\|_2$ is the $L^2$ norm with respect to the Riemannian
volume or the corresponding product measure, unless otherwise indicated.

\subsection{Construction of the kernel}
Let us first explain the choice of the kernel in \eqref{transform}.
In the proof of strong unique continuation in \cite[(1.4)--(1.5)]{V},
Vessella uses polynomial kernels which approximate a point mass and
make the endpoint terms small. Here we need to relate the decay of
the kernel outside the observation interval to the Carleman weight.
In order that $W$ satisfy an elliptic equation, we would like to have
\[
  (\partial_t^2+\partial_z^2+\mu^2V(z))K_\mu(t,z)=0.
\]
Indeed, transferring the two time derivatives to a homogeneous wave
replaces $\partial_t^2$ by $\Delta_g-Q$. An exponentially small
right hand side in this equation suffices, provided that the
exponential decay is faster than the growth of the Carleman weight.
This allows us to integrate a solution of an auxiliary heat equation
along a finite contour. Its two endpoint values give the error.
We choose $V$ quadratic so that the solution can be written explicitly.
The sign of the quadratic term will be important in
Lemma~\ref{plane}.

Let $Z=20$. We fix positive constants $L,R_0,B$ such that
\[
 L>100(Z+2)^2,\quad R_0>10(L+Z+1),\quad B^2>100(R_0+Z+1)^2 .
\]
We take $\kappa>0$ sufficiently small depending on these choices. In particular
we assume $4\sqrt\kappa B<\pi/4$. For $|z|\le Z$, set
\[
 V(z)=4(z-\kappa z^2)=\kappa^{-1}-4\kappa(z-1/(2\kappa))^2,\quad
 b(z)=1-2\kappa z .
\]
Consider the auxiliary equation
\[
 \mu\partial_\tau I=(\partial_t^2+\partial_z^2+\mu^2 V)I.
\]
We take the product of a heat kernel in $t$ and a Gaussian in
$z-1/(2\kappa)$. The Gaussian factor is obtained, after translation
and scaling, by applying the harmonic oscillator heat semigroup to
the constant function, see Mehler's formula \cite[Lemma~1.1.1]{Th}.
More precisely, let
\begin{equation}\label{phase}
 \begin{split}
 F(\tau;t,z)&=-\frac{t^2}{4\tau}+\frac{\tau}{\kappa}
   -\frac{b(z)^2\tanh(4\sqrt\kappa\,\tau)}{4\kappa^{3/2}},\\
 a_\kappa(\tau)&=\big(\tau\cosh(4\sqrt\kappa\,\tau)\big)^{-1/2},\qquad
 I(\tau;t,z)=a_\kappa(\tau)e^{\mu F(\tau;t,z)} .
 \end{split}
\end{equation}
The branch of the square root is positive on the positive real axis and is
continued to $\re\tau>0$, $|\im\tau|\le B$. For $\mu\ge 1$ let
\begin{equation}\label{kerneldef}
 K_\mu(t,z)=\frac{1}{2\pi i}\int_{1-iB}^{1+iB} I(\tau;t,z)\dd\tau.
\end{equation}
Observe that $K_\mu$ is real-valued and even in $t$. Direct differentiation gives
\[
 F_z=\frac{b(z)}{\sqrt\kappa}\tanh(4\sqrt\kappa\,\tau),\qquad
 F_\tau=F_t^2+F_z^2+V,
\]
\[
 F_{tt}+F_{zz}=-\frac{1}{2\tau}-2\sqrt\kappa\tanh(4\sqrt\kappa\,\tau)
 =(\log a_\kappa)' .
\]
It follows that $I$ satisfies the auxiliary equation. Consequently,
\begin{equation}\label{mehler}
 (\partial_t^2+\partial_z^2+\mu^2V)K_\mu
 =\frac{\mu}{2\pi i}\big[I\big]_{1-iB}^{1+iB}=:E_\mu(t,z).
\end{equation}

\subsection{Decay of the kernel}
We next prove \eqref{decay}. For $z$ close to $-Z$ we will need
a stronger estimate for the integral over the whole time axis.
This estimate is used only for the cutoff in the $z$-variable
in the proof of Proposition~\ref{onestep}.

\begin{lemma}\label{env}
There exists a real analytic function $\Theta$ on a neighborhood of
$[0,L]\times[-Z,Z]$ such that $\Theta(0,0)=0$ and
\begin{equation}\label{Uexp}
 \Theta(t,z)=t-z+\frac{\kappa}{15}(-2t^2-6tz+3z^2)+O_{C^k}(\kappa^2)
\end{equation}
for any fixed $k$. Let $w(t,z)=\frac23(\Theta(t,z)_+)^{3/2}$, where
$a_+=\max\{a,0\}$. Then for $0\le s\le 2$, $|z|\le Z$ and $\mu\ge1$,
\begin{align}
 \int_{|t|\ge s}|K_\mu(t,z)|\dd t&\le C e^{-\mu w(s,z)},\label{tail}\\
 \int_{\R}|K_\mu(t,z)|\dd t&\le C e^{-(6/5)\mu(-z)_+^{3/2}},\label{free}\\
 \int_{\R}|E_\mu(t,z)|\dd t&\le C\mu e^{-B^2\mu}.\label{endp}
\end{align}
\end{lemma}

\begin{proof}
We will estimate the integral by changing the real part of $\tau$,
keeping the endpoints fixed. Write $\tau=\rho+i\xi$, $R=\rho^2$
and $Y=R+\xi^2$. For $\rho>0$ we have
\begin{equation}\label{BY}
 \frac{\re F}{\rho}=-\frac{t^2}{4Y}+G(R,Y,z).
\end{equation}
In the following we regard $R,Y$ as independent variables. In fact, $G$ is real
analytic for $|R|\le R_0$, $|Y|\le 2B^2$, $|z|\le Z$ and $|\kappa|$ small. To
see this, expand $F+t^2/(4\tau)$ into an odd power series in $\tau$ and use
\[
 \frac{\re(\tau^{2j+1})}{\rho}
 =\sum_{m=0}^j(-1)^m\binom{2j+1}{2m} R^{j-m}(Y-R)^m.
\]
These polynomials are bounded by $C^{j+1}$ on a complex neighborhood of the
indicated set. Thus the series obtained from the expansion of $\tanh$ converges
there together with its derivatives for sufficiently small $|\kappa|$. The terms
of order $\kappa^{-1}$ cancel, and we obtain
\begin{equation}\label{Gseries}
 \begin{split}
 G&=4z+\frac{64}{3}R-16Y+\kappa G_1+O_{C^k}(\kappa^2),\\
 G_1&=-4z^2-\frac{64}{3}z(4R-3Y)
       -\frac{512}{15}(16R^2-20RY+5Y^2).
 \end{split}
\end{equation}

On the segments $\xi=\pm B$ and $0<\rho\le\sqrt{R_0}$, it follows from \eqref{Gseries} that
\begin{equation}\label{joins}
 \re F\le-\rho\left(B^2+\frac{t^2}{4Y}\right).
\end{equation}
Taking $\rho=1$ and integrating the Gaussian in $t$ proves \eqref{endp}. On the
original line $\rho=1$, the inequality $-16Y-t^2/(4Y)\le-4|t|$ implies
$|K_\mu(t,z)|\le Ce^{-2\mu |t|}$ for $|t|>L$. Hence it suffices to estimate
$K_\mu$ for $0\le t\le L$.

To see how to choose the vertical line, consider first $\kappa=0$
in the expansion \eqref{Gseries}. Extending the range of $Y$ from
$Y\ge R$ to $Y>0$ gives
\[
 \re F\le \rho\left(4z+\tfrac{64}3\rho^2-4t\right).
\]
For $t>z$ the minimum of the right hand side is
$-\tfrac23(t-z)^{3/2}$ at $\rho^2=(t-z)/16$. For $t\le z$ the
infimum is zero. We carry out the two optimizations in the same order
for $\kappa>0$. It is useful to retain the enlarged range of $Y$,
since the resulting function of $t,z$ can be continued analytically
even across the set where the maximizing $Y$ becomes smaller than $R$.

For fixed $R,t,z$, we first maximize the right hand side of \eqref{BY} over
$0<Y\le 2B^2$. The maximum for $t>0$ is attained at $Y_*$ satisfying
\[
 t=2Y_*\sqrt{-G_Y(R,Y_*,z)},\qquad Y_*=t(1/8+O_{C^k}(\kappa)).
\]
Indeed, the derivative of $2Y\sqrt{-G_Y}$ with respect to $Y$ is $8+O(\kappa)$,
and the sign of the derivative in \eqref{BY} changes from positive to negative
at $Y_*$. For $t=0$ we take the limiting value $Y_*=0$. The implicit function
theorem gives the real analyticity of $Y_*$. Substituting at the maximum we
obtain the real analytic function
\[
 D_*(R,t,z)=G(R,Y_*,z)+Y_*G_Y(R,Y_*,z)
       =4z+\tfrac{64}3R-4t+O_{C^k}(\kappa).
\]
Since we have omitted the restriction $Y\ge R$, $\re F\le \rho D_*(\rho^2,t,z)$
also when $Y_*<R$.

The derivative of the bound $\rho D_*(\rho^2,t,z)$ with respect
to $\rho$ vanishes precisely when
\begin{equation}\label{station}
 D_*+2R\,\partial_R D_*=0.
\end{equation}
The derivative of the left hand side in $R$ is $64+O(\kappa)$.
At $\kappa=0$ the solution $(t-z)/16$ lies in $(-R_0,R_0)$
uniformly on the rectangle. Hence \eqref{station} has a real analytic solution
$R_*(t,z)=(t-z)/16+O_{C^k}(\kappa)$ on a neighborhood of the whole rectangle.
Define
\begin{equation}\label{ufn}
 \Theta(t,z)=\big(3\partial_R D_*(R_*,t,z)\big)^{2/3}R_* .
\end{equation}
In this definition $R_*$ may be negative. By the defining equations,
$R_*(0,0)=0$ and $\Theta(0,0)=0$.

We verify \eqref{Uexp}. Denote by a dot the derivative in $\kappa$ at zero and
put $R^0=(t-z)/16$. Differentiation at the maximum in $Y$ gives $\dot
D_*(R,t,z)=G_1(R,t/8,z)$ for $t>0$ and the same formula holds for $t=0$ by
continuity. Differentiating \eqref{station} and \eqref{ufn} we have, at $R=R^0$,
\[
 64\dot R_*=-\dot D_*-2R^0\partial_R\dot D_*,
 \qquad
 \dot \Theta=16\dot R_*+\tfrac12 R^0\partial_R\dot D_* .
\]
Thus $\dot \Theta=-G_1(R^0,t/8,z)/4$. Substitution of \eqref{Gseries} proves
\eqref{Uexp}. In particular $\Theta_t\ge 1/2$ and $\Theta_z\le-1/2$.

We now return to the contour integral. On all the segments considered
below, $|a_\kappa(\tau)|\le C|\tau|^{-1/2}$ by the choice of $\kappa$.
If $R_*>0$, we move the line of integration in \eqref{kerneldef} to
$\rho=\sqrt{R_*}$. By \eqref{station},
\[
 \re F\le \sqrt{R_*}D_*(R_*,t,z)
       =-2R_*^{3/2}\partial_R D_*(R_*,t,z)=-w(t,z).
\]
Since $\partial_R D_*\le22$, we have $w\le44R_*^{3/2}\le
B^2\min\{1,\sqrt{R_*}\}$. Hence the bound $\re F\le-w$ holds on the two
horizontal segments as well by \eqref{joins}. If $R_*\le0$, we move the line to
an arbitrary $0<\rho<1$. The real part of the phase is nonpositive on the
horizontal segments. On the vertical segment $\rho D_*(\rho^2,t,z)$ tends to
zero as $\rho\to0$. Observe that
\[
 \int_{-B}^B |a_\kappa(\rho+i\xi)|\dd\xi\le C\int_{-B}^B|\xi|^{-1/2}\dd\xi\le C .
\]
Letting $\rho\to0$ in the upper bound for fixed $\mu$, we obtain in both cases
\[
 |K_\mu(t,z)|\le Ce^{-\mu w(t,z)},\quad 0\le t\le L.
\]
Since $w$ is nondecreasing in $t$ and $w(s,z)<2L$ for $0\le s\le2$
and $|z|\le Z$, integration and the estimate for $|t|>L$ give \eqref{tail}.

Finally, for $z<0$ we move the line to $\rho=\sqrt{-z}/2$. On this line the
largest value of $\re F$ for all $t,\xi$ occurs at $t=\xi=0$ since $G_Y<0$.
Substituting $\rho$ in \eqref{phase} and expanding in $\kappa(-z)$ gives
\[
 \rho G(\rho^2,\rho^2,z)=\big(-4/3+O(\kappa |z|)\big)(-z)^{3/2}.
\]
On the horizontal segments we use \eqref{joins} and
$B^2\min\{1,\rho\}\ge(6/5)(-z)^{3/2}$. Integrating over $|t|\le L$
therefore gives a bound of $Ce^{-(6/5)\mu(-z)^{3/2}}$. For $|t|>L$ we use
$Ce^{-2\mu|t|}$ on the original contour. Since $2L>(6/5)Z^{3/2}$, this proves
\eqref{free} for $z<0$. For $z\ge0$ we use \eqref{tail} with $s=0$.
\end{proof}

\subsection{Normalization at \texorpdfstring{$z=0$}{z=0}}
The kernel at $z=0$ will be used to approximate the identity in
the time variable. Since we have no positivity assumption on $K_\mu$,
we estimate its integral with and without the absolute value
separately.
\begin{lemma}\label{mass}
For all sufficiently large $\mu$, $M_\mu=\int_\R K_\mu(t,0)\dd t$ is positive and
\begin{equation}\label{normk}
 M_\mu\asymp\mu^{-5/6},\qquad
 \int_\R(1+\mu^{2/3}|t|)|K_\mu(t,0)|\dd t\le C\mu^{-5/6}.
\end{equation}
\end{lemma}
\begin{proof}
At the origin the linear term in the phase vanishes. In fact,
$F(\tau;0,0)=16\tau^3/3+O(\kappa\tau^5)$. This suggests moving
the contour to $\rho=\mu^{-1/3}$. Since $G(0,0,0)=0$, \eqref{BY} implies at $z=0$
\[
 \re F/\rho\le C\rho^2-c\xi^2-\frac{t^2}{4Y}
               \le C'\rho^2-c'(\xi^2+|t|).
\]
The second inequality uses $Y=\rho^2+\xi^2$ and the arithmetic-geometric mean
inequality. The vertical integral is bounded by
$C\mu^{-1/6}\exp(-c\mu^{2/3}|t|)$, using $|\tau|^{-1/2}\le\mu^{1/6}$. The
horizontal segments give $O(e^{-c\mu^{2/3}(1+t^2)})$ with constants allowed to
depend on $B$. This gives the moment estimates.

To compute the integral of $K_\mu(t,0)$ without the absolute value, we first
integrate the Gaussian in $t$. On the vertical segment, the formula $\int_\R
e^{-\mu t^2/(4\tau)}\dd t=(4\pi\tau/\mu)^{1/2}$ with the branch in \eqref{phase}
replaces $a_\kappa$ by $(4\pi/\mu)^{1/2}\cosh(4\sqrt\kappa\,\tau)^{-1/2}$ and
sets $t=0$ in $F$. With $\sigma=\mu^{1/3}\tau$, we have
$\mu F(\mu^{-1/3}\sigma;0,0)\to16\sigma^3/3$ for fixed $\sigma$.
On $\re\sigma=1$, the absolute value of the rescaled integrand,
extended by zero off the segment, is bounded by $C e^{-c(\im\sigma)^2}$
by the preceding estimate. The integrals over the horizontal segments tend to
zero after multiplication by $\mu^{5/6}$. Thus by dominated convergence,
\[
 \lim_{\mu\to\infty}\mu^{5/6}M_\mu
 =\frac{\sqrt{4\pi}}{2\pi i}\int_{1-i\infty}^{1+i\infty}
       e^{16\sigma^3/3}\dd\sigma
 =\frac{\sqrt{4\pi}\sqrt3}{2\pi}\int_0^\infty e^{-16r^3/3}\dd r>0 .
\]
For the last equality we integrate towards zero on the ray $\arg\sigma=-\pi/3$
and away from zero on $\arg\sigma=\pi/3$. The horizontal segments at heights
$\pm Y$ tend to zero since $x^3-3xY^2\le-8xY^2/3$ for $1\le x\le Y/\sqrt3$.
\end{proof}

\section{A Carleman estimate}\label{carleman}

\subsection{Construction of the weight}
We show that the decay function $w$ in Lemma~\ref{env} gives a
Carleman weight for $\Delta_{g_*}+\partial_z^2+\mu^2 V-Q_*$ after a
small modification. Here $g_*,Q_*$ are obtained by a fixed rescaling
of $g,Q$ as in \eqref{rescale} below. To explain the conditions on
the weight, let $X=\nabla\Phi$ and $H=|X|^2+V$ in the product metric.
The real and imaginary parts of the semiclassical principal symbol of
\[
 -\mu^{-2} e^{\mu\Phi}(\Delta_{g_*}+\partial_z^2+\mu^2V-Q_*)e^{-\mu\Phi}
\]
with parameter $\mu^{-1}$ are $|\xi|^2-H$ and $2\xi(X)$.
Their Poisson bracket, computed in normal coordinates at a point, is
\[
 4\Hess\Phi(\xi^\sharp,\xi^\sharp)+2X(H),
\]
where $\xi^\sharp$ is the vector dual to $\xi$. At a common zero of
the two symbols we have $\xi^\sharp\perp X$ and $|\xi|^2=H$.
Thus if $m$ is a lower bound for the Hessian on unit vectors
perpendicular to $X$, it suffices for positivity that
$\tfrac12X(H)+mH>0$. We will prove a quantitative version of
this inequality and use it directly in an integration by parts.
For the function $w$ itself the corresponding expression in two
variables is identically zero.

We first consider $w$ in the $(s,z)$-plane for $0\le s\le 2$, $|z|\le Z$ and
$\Theta(s,z)>0$. Let
\[
 X_0=\nabla w,\qquad E=|X_0|^2,\qquad H_0=E+V,\qquad
 m_0=\Hess w(e,e),
\]
where $e$ is a unit vector in the plane perpendicular to $X_0$. Here and below
$\Hess$ denotes the covariant Hessian.

\begin{lemma}\label{plane}
For sufficiently small $\kappa>0$, in the above region we have
\begin{equation}\label{identity}
 \tfrac12 X_0(H_0)+m_0H_0=0,\qquad
 m_0=\sqrt \Theta\,(-\kappa/3+O(\kappa^2)),
\end{equation}
and $E\asymp \Theta$, $\Delta_{s,z}w>0$.
\end{lemma}

\begin{proof}
First suppose that $R_*>0$ and $Y_*(R_*,s,z)>R_*$. This holds in a neighborhood
of $(s,z)=(1,0)$, since at this point
$R_*=1/16+O(\kappa)$ and $Y_*=1/8+O(\kappa)$. At
\[
 \tau_*=\sqrt{R_*}+i\sqrt{Y_*(R_*,s,z)-R_*}
\]
we have $F_\tau(\tau_*;s,z)=0$. Indeed, stationarity in $Y$ gives
$\partial_\xi\re F=0$, and the
derivative in $\rho$ is the derivative of
$\rho D_*(\rho^2,s,z)$, which vanishes by \eqref{station}.
Hence the assertion follows from the Cauchy--Riemann equations.
Here $\re F(\tau_*;s,z)=-w(s,z)$ by \eqref{station} and \eqref{ufn}. Thus we can write
$-F(\tau_*;s,z)=w+i\psi$. When differentiating this equality in $s,z$, the terms involving
derivatives of $\tau_*$ vanish. The identity for $F_\tau$
following \eqref{kerneldef} now gives
\[
 \big(\partial_s(w+i\psi)\big)^2+\big(\partial_z(w+i\psi)\big)^2+V=0.
\]
It follows that $\langle X_0,\nabla\psi\rangle=0$ and $H_0=|\nabla\psi|^2$.
Differentiating the first equality in the direction $\nabla\psi$ we obtain
\[
 0=\Hess w(\nabla\psi,\nabla\psi)+\Hess\psi(X_0,\nabla\psi)
   =m_0H_0+\tfrac12 X_0(H_0).
\]

To extend this identity, set
\[
 A_0=|\nabla \Theta|^2,\qquad \wt H=\Theta A_0+V,\qquad
 \wt m=\Delta_{s,z} \Theta-\frac{\Hess \Theta(\nabla \Theta,\nabla \Theta)}{A_0}.
\]
These functions are real analytic in a connected neighborhood of the rectangle
since $\Theta_s\ge1/2$. When $\Theta>0$ we have $X_0=\sqrt \Theta\nabla \Theta$,
$H_0=\wt H$, $m_0=\sqrt \Theta\,\wt m$. After division by $\sqrt \Theta$ the
identity just proved reads
\[
 \tfrac12\langle \nabla \Theta,\nabla\wt H\rangle+\wt m\wt H=0.
\]
This identity holds throughout the rectangle by real analyticity. Multiplying by
$\sqrt \Theta$ gives the first equality in \eqref{identity} wherever $\Theta>0$,
including the points where $H_0$ vanishes or is negative.

Next, we have
\[
 \Hess w=\sqrt \Theta\,\Hess \Theta+\frac{d\Theta\otimes d\Theta}{2\sqrt \Theta}.
\]
By \eqref{Uexp}, we can choose $e=(1,1)/\sqrt2+O(\kappa)$. The second derivative
of $(-2s^2-6sz+3z^2)/15$ in the direction $(1,1)/\sqrt2$ equals $-1/3$. This
proves the second equality in \eqref{identity}. Finally $E=\Theta A_0$ and
$2\sqrt \Theta\,\Delta_{s,z}w=A_0+2\Theta\Delta_{s,z}\Theta>0$ for small $\kappa$.
\end{proof}

\subsection{The weight on a geodesic annulus}
We now fix $\kappa$ sufficiently small. Let $i_0=i_0(n,D,K,v_0)>0$ be a uniform
lower bound for the injectivity radius given by Cheeger's estimate
\cite{Cheeger} in the form stated in \cite[Section~4, (4.20)]{CGT}. Fix
\[
 0<a\le a_0=\tfrac1{10}\min\{i_0,(1+K)^{-1}\}.
\]
We rescale the metric and the time variable by
\begin{equation}\label{rescale}
 g_*=c_*^2g,\qquad t_*=c_*t,\qquad a_*=c_*a,\qquad Q_*=c_*^{-2}Q .
\end{equation}
Here $c_*\ge1$ is fixed sufficiently large that $a_*>4$ and, for every $p\in M$,
the function $r(x)=d_{g_*}(x,p)$ satisfies
\begin{equation}\label{hessr}
 |\Hess r|\le\kappa/12\quad\text{on }\ \{a_*-2<r<a_*+2\}.
\end{equation}
Indeed, by Hessian comparison the corresponding operator norm before rescaling
is bounded by $C/a$ and the rescaling divides this bound by $c_*$. In particular
$c_*$ is independent of $h$.

Consider the product of this annulus with $(-Z,Z)$, with metric $\bar
g=g_*+dz^2$. For $0\le\ell\le1$ let
\[
 s=a_*+\ell-r,\qquad w=w(s,z),\qquad \Theta=\Theta(s,z).
\]
We restrict to $0<s<2$, $\Theta>0$. The vectors $\nabla s$ and $\partial_z$ are
orthonormal. The restriction
of $\Hess w$ to their span is the ordinary Hessian in $(s,z)$.
On the orthogonal complement, i.e., in the directions tangent to a
geodesic sphere, the Hessian of $w$ equals $-w_s\Hess r$.
The mixed terms vanish since $\Hess r(\nabla r,\cdot)=0$. Since
$w_s=(1+O(\kappa))\sqrt \Theta$, \eqref{hessr} and Lemma~\ref{plane} imply that
\[
 \Hess w(v,v)\ge m_0 |v|^2,\qquad v\perp\nabla w.
\]
Indeed, the lower bound in the angular directions divided by $\sqrt\Theta$ is
$-(1+O(\kappa))\kappa/12$, which is greater than $-\kappa/3+O(\kappa^2)$. For
the unperturbed function $\tfrac23(s-z)_+^{3/2}$ the planar tangential second
derivative is zero, while the angular second derivatives on a Euclidean sphere
are negative.

For a small number $d>0$, put
\[
 \Phi=w+dw^2,\qquad b_1=1+2dw,\qquad
 X=\nabla\Phi,\quad H=|X|^2+V,\quad m=b_1m_0 .
\]
Then
\begin{align}
 \Hess\Phi|_{X^\perp}&\ge m\,\bar g|_{X^\perp},\nonumber\\
 \tfrac12 X(H)+mH
 &= b_1(b_1^2-1)E\,\Delta_{s,z}w+2d\,b_1^2 E^2
 \ \ge\ c d\,\Theta^2 .\label{strict}
\end{align}
In fact, $\Hess\Phi=b_1\Hess w+2d\,\mathrm{d}w\otimes\mathrm{d}w$, where
$\mathrm{d}w$ denotes the differential of $w$. Also $X=b_1X_0$ and $H=b_1^2E+V$.
Subtracting $b_1(\frac12 X_0(H_0)+m_0 H_0)=0$, we obtain
\[
 \tfrac12 X(H)+mH
 =b_1(b_1^2-1)\big(\tfrac12X_0(E)+m_0E\big)
       +b_1^2 X_0(b_1)E .
\]
In the plane spanned by $\nabla s,\partial_z$ we have
$\tfrac12X_0(E)+m_0E=E\Delta_{s,z}w$. Since $X_0(b_1)=2dE$,
Lemma~\ref{plane} gives \eqref{strict}.

\begin{remark}
It is important that the same $\kappa$ occurs in the integral kernel and in the
weight. To see the required precision, let $w_\kappa=w$ and
$w_0(s,z)=\tfrac23(s-z)_+^{3/2}$. Fix $0<\ell\le1$. By \eqref{Uexp},
\[
 w_\kappa(\ell,-\ell/2)-w_0(\ell,-\ell/2)
 =\tfrac7{60}\sqrt{3/2}\,\kappa\ell^{5/2}+O_\ell(\kappa^2).
\]
For this $\ell$ fix $\kappa>0$ sufficiently small. If we used the decay bound
with $w_0$ and the weight with $w_\kappa$, the difference of the phases at the
inner sphere would be positive at $z=-\ell/2$, independently of $\beta$. For
small $\beta$ the gain $c\beta^{3/2}$ in \eqref{newloss} could no longer absorb
this error. The fixed perturbation of $V$ needed for the angular directions is
therefore made already in \eqref{phase}. Only the term $dw^2$ is added afterwards.
\end{remark}

\subsection{Proof of the Carleman estimate}
We use the product gradient and Laplacian in the rest of this section. Put
\[
 \cL=\Delta+\mu^2 V-Q_*,\qquad \Delta=\Delta_{g_*}+\partial_z^2 .
\]
It is important that the constants in the following lemma are uniform under
\eqref{class}. In particular, we will avoid differentiating $\Delta r$.

\begin{lemma}\label{carlemma}
Suppose that $v$ is smooth with compact support in the product region above.
Assume that in a neighborhood of width $c_0d$ of its support we have $0<s<2$,
$|z|<Z$, $\Theta\ge d$ and \eqref{hessr}, where $c_0>0$ is fixed. Then for
$0<d<d_0$ and $\mu\ge Cd^{-20}$, we have
\begin{equation}\label{car}
 \mu\|\nabla(e^{\mu\Phi}v)\|_2^2+\mu^3\|e^{\mu\Phi}v\|_2^2
 \le C d^{-3}\|e^{\mu\Phi}\cL v\|_2^2 .
\end{equation}
The constants are independent of $p,\ell,d,\mu$.
\end{lemma}

\begin{proof}
It follows from \eqref{strict} that $\frac12 X(H)+mH\ge c_1d^3$ in the indicated
neighborhood. We also have
\begin{equation}\label{sizes}
 \begin{split}
 |X|&\ge c\sqrt d,\qquad
 |\nabla X|+|\nabla m|\le C d^{-1/2},\\
 |X|+|m|+|H|+|\nabla H|&\le C .
 \end{split}
\end{equation}
Indeed, $H=b_1^2 \Theta|\nabla_{s,z}\Theta|^2+V$ depends only on $s,z$, and
$m_0=\sqrt \Theta\,\wt m$ where $\wt m$ has bounded derivatives. The estimate
for $\nabla X$ follows from the formula for $\Hess w$ and \eqref{hessr}.

By \eqref{class} and the harmonic radius estimate of Anderson
\cite[Main Lemma~2.2]{And} (see also \cite[Theorem~6]{HH}), there are
harmonic coordinate charts of uniform size in which the metric is uniformly
elliptic with bounded $C^{1,1/2}$ norm. We use these charts after the fixed
rescaling and take their products with the $z$-interval. We first prove
\eqref{car} for $v$ supported in a smaller concentric chart. We may assume that
$v$ is real-valued. Let $u=e^{\mu\Phi}v$. Then
\[
 e^{\mu\Phi}\cL v=(P+S_X-Q_*)u,\quad
 P=\Delta+\mu^2H,\quad
 S_X=-\mu(2X\cdot\nabla+\divg X).
\]
Here $P$ is symmetric and $S_X$ is skew-symmetric.

In the cross term $2(Pu,S_Xu)$, integration by parts would give a
term involving $\nabla\divg X$. Since $\divg X$ contains
$-\Phi_s\Delta_{g_*}r$, a direct estimate of this term would use more
than the Hessian comparison \eqref{hessr}. We regularize the vector
field in the skew-symmetric part only. In doing so we need to preserve
the lower bound for its derivative in the directions perpendicular to
the vector field, with an error small compared with $d^3$.

\smallskip
\noindent\textit{Regularization of the vector field.} Let $\omega=\sqrt{\det\bar
g}$ in the above coordinates and put
$\rho_\sigma(y)=\sigma^{-(n+1)}\rho(y/\sigma)$ for a fixed nonnegative smooth
function $\rho$ of integral one supported in the Euclidean unit ball. For
$\sigma=\mu^{-3/4}$, define in a neighborhood of $\supp v$
\[
 Y^j=\omega^{-1}\big(\rho_\sigma*(\omega X^j)\big).
\]
Since $\sigma\le Cd^{15}$, the convolution uses only points in the neighborhood
specified in the lemma. Observe that
\[
 \divg Y=\omega^{-1}\big(\rho_\sigma*(\omega\divg X)\big).
\]
In particular, to estimate the gradient of the divergence we can
differentiate the convolution kernel and use
$\|\partial_i\rho_\sigma\|_{L^1}\le C/\sigma$. Thus
\begin{equation}\label{smoothbounds}
 \begin{split}
 |Y-X|&\le C d^{-1/2}\sigma,\quad
 |\nabla Y|+|\divg Y|\le C d^{-1/2},\\
 |\nabla\divg Y|&\le C d^{-1/2}\sigma^{-1},\qquad |Y|\ge c\sqrt d .
 \end{split}
\end{equation}
We claim that for any unit vector $\zeta\perp Y$,
\begin{equation}\label{smoothsign}
 \langle\nabla_\zeta Y,\zeta\rangle\ge
 m-C(d^{-1/2}\sigma^{1/2}+d^{-3/2}\sigma).
\end{equation}
Fix the center $x$ of the convolution and extend $\zeta$ to the
coordinate ball by keeping its components constant. Differentiating $Y^j$ gives
\[
 \partial_i Y^j
 =\omega^{-1}\rho_\sigma*(\omega\partial_i X^j)
  +\omega^{-1}\{\rho_\sigma*((\partial_i\omega)X^j)
                 -(\partial_i\omega)Y^j\}.
\]
In this formula $\omega^{-1}$ outside the convolution is evaluated at the
center. The expression in braces is bounded by $C(\sigma^{1/2}+d^{-1/2}\sigma)$
by \eqref{sizes} and the $C^{1,1/2}$ bound for $\omega$. Replacing the metric
coefficients, the density and the Christoffel symbols at the center by their
values at the points of integration gives a total error bounded by
$Cd^{-1/2}\sigma^{1/2}$. More precisely, in the coordinates of the product chart
we have
\[
 \left|\langle\nabla_\zeta Y,\zeta\rangle(x)
 -\frac{1}{\omega(x)}\int \rho_\sigma(x-y)\omega(y)
       (\Hess\Phi)_y(\zeta,\zeta)\dd y\right|
 \le C d^{-1/2}\sigma^{1/2}.
\]
Indeed, the coefficients multiplying the first derivatives of $X$
vary by at most $C\sigma$, while the Christoffel symbols multiplying
$X$ vary by at most $C\sigma^{1/2}$. The integral of the averaging
density is $1+O(\sigma)$. At each point of integration $|\zeta|=1+O(\sigma)$, and
\[
 |\langle\zeta,X/|X|\rangle|\le C\sigma/d
\]
by \eqref{sizes}, \eqref{smoothbounds} and the orthogonality at the center. If
$\zeta^\perp$ denotes the projection onto $X^\perp$ at $y$, then
\[
 (\Hess\Phi)_y(\zeta,\zeta)\ge
 (\Hess\Phi)_y(\zeta^\perp,\zeta^\perp)-Cd^{-3/2}\sigma
 \ge m(y)|\zeta^\perp|^2-Cd^{-3/2}\sigma
\]
by \eqref{sizes} and \eqref{strict}. Using
$|m(y)-m(x)|\le Cd^{-1/2}\sigma$ and integrating proves
\eqref{smoothsign}.

\smallskip
\noindent\textit{Integration by parts.}
Let $S=S_Y$ and denote by $(\,\cdot\,,\,\cdot\,)$ the real $L^2$ inner product.
Integration by parts gives
\begin{align*}
 2(Pu,Su)
 ={}&4\mu\int\langle\nabla_{\nabla u}Y,\nabla u\rangle
     +2\mu\int u\langle\nabla\divg Y,\nabla u\rangle
     +2\mu^3\int Y(H)u^2 .
\end{align*}
Here we use $2\langle\nabla_Y\nabla u,\nabla u\rangle=Y(|\nabla u|^2)$, so that
the term containing $(\divg Y)|\nabla u|^2$ cancels.
For the last term we use
$\int H Y(u^2)=-\int (Y(H)+H\divg Y)u^2$. Set
\[
 \gamma=\frac{c_1d^3}{4(1+\|H\|_\infty)},\qquad \lambda=-m+\gamma.
\]
The term $-m$ in $\lambda$ compensates for the lower bound in
\eqref{smoothsign}. The remaining term $\gamma$ is small enough that
the lower bound in \eqref{strict} still holds with a smaller constant.
We subtract $4\mu(Pu,\lambda u)$ from the above equality. Then
\begin{equation}\label{cross}
 \begin{split}
 &2(Pu,Su)-4\mu(Pu,\lambda u)\\
 &\quad=4\mu\int\big(\langle\nabla_{\nabla u}Y,\nabla u\rangle
                         +\lambda|\nabla u|^2\big)
        +4\mu^3\int\big(\tfrac12Y(H)-\lambda H\big)u^2\\
 &\qquad\quad+2\mu\int u\langle\nabla(\divg Y+2\lambda),\nabla u\rangle .
 \end{split}
\end{equation}
By \eqref{sizes} and \eqref{smoothbounds}, the replacement of $X(H)$ by $Y(H)$
costs at most $Cd^{-1/2}\sigma$. Thus $\frac12 Y(H)-\lambda H\ge c_1d^3/2$. The
error in \eqref{smoothsign} is bounded by $C(d^7+d^{27/2})$. Hence for small $d$
the quadratic form in the first integral is bounded below by $\gamma/2$ on the
unit sphere perpendicular to $Y$. For an arbitrary vector $\zeta$, we have
\[
 \langle\nabla_\zeta Y,\zeta\rangle+\lambda|\zeta|^2
 \ge \tfrac{\gamma}{4}|\zeta|^2-Cd^{-5}|\langle Y,\zeta\rangle|^2 .
\]
Indeed, splitting $\zeta$ into its perpendicular and parallel components, the
mixed term costs at most $Cd^{-1}\gamma^{-1}$ times the squared length of the
parallel component after absorbing $\gamma/4$ of the perpendicular term. We also
used $|Y|^{-2}\le C/d$.

\smallskip
\noindent\textit{Estimation of the remaining terms.}
Put $\mathcal N(u)=\mu\|\nabla u\|_2^2+\mu^3\|u\|_2^2$. The last integral in
\eqref{cross}, including its coefficient, is bounded in absolute value by
\[
 C\mu d^{-1/2}\sigma^{-1}\|u\|_2\|\nabla u\|_2
 \le C d^{-1/2}\mu^{-1/4}\mathcal N(u).
\]
In addition,
\begin{align*}
 \mu d^{-5}\|Y\cdot\nabla u\|_2^2
 &\le C d^{-5}\mu^{-1}\|Su\|_2^2+C d^{-6}\mu\|u\|_2^2,\\
 |4\mu(Pu,\lambda u)|&\le\tfrac12\|Pu\|_2^2+C\mu^2\|u\|_2^2.
\end{align*}
Substituting in $\|(P+S)u\|_2^2=\|Pu\|_2^2+\|Su\|_2^2+2(Pu,Su)$ and using
$\mu\ge Cd^{-20}$ gives
\[
 \|(P+S)u\|_2^2\ge c d^3\mathcal N(u).
\]
In fact $d^{-5}\mu^{-1}\le Cd^{15}$, and the errors relative to $\mathcal N(u)$
are bounded by $C(d^{9/2}+d^{34}+d^{20})$.

Finally \eqref{smoothbounds} implies
\[
 \|(S_X-S)u\|_2^2
 \le C d^{-1}\mu^2(\sigma^2\|\nabla u\|_2^2+\|u\|_2^2)
 \le C d^{-1}\mu^{-1/2}\mathcal N(u).
\]
Since $d^{-1}\mu^{-1/2}\le Cd^9$, this term and $\|Q_*u\|_2^2$ can be absorbed
as well. This proves \eqref{car} in a chart.

Take a partition with $\sum_i\chi_i^2=1$ subordinate to the smaller charts, with
uniformly bounded overlap, gradients and Laplacians. We obtain such functions by
taking a separated net at a fixed
fraction of the harmonic radius and normalizing the corresponding
coordinate cutoffs. The overlap is bounded by volume comparison.
The cutoffs are independent of $z$. Apply the estimate to $\chi_i v$ and sum
over $i$. We have $\sum_i|\nabla(\chi_i u)|^2\ge|\nabla u|^2$. The sum of the
squared norms of $e^{\mu\Phi}[\cL,\chi_i]v$ is at most $C(\|\nabla
u\|_2^2+\mu^2\|u\|_2^2)\le C\mu^{-1}\mathcal N(u)$. This is absorbed by
$cd^3\mathcal N(u)$, completing the proof.
\end{proof}

\section{Proof of Theorem~\texorpdfstring{\ref{uc}}{3}}\label{steps}
\subsection{Continuation from a ball}

We continue to use the rescaling \eqref{rescale} and omit the asterisk in the
time variable. In this subsection $B(p,r)$ denotes a ball with respect to $g_*$.
A solution of the homogeneous wave equation satisfies
$u_{tt}=(\Delta_{g_*}-Q_*)u$. Define
\begin{equation}\label{filter}
 \B_\mu u(t_0)=\frac{1}{M_\mu}\int_\R K_\mu(t,0)u(t_0+t)\dd t ,
 \qquad M_\mu=\int_\R K_\mu(t,0)\dd t .
\end{equation}

Notice that the operator $\B_\mu$ is independent of the center of the
observation ball and of the length of the observation interval. We
estimate $\B_\mu u$ on a larger ball before comparing it with $u$.

\begin{proposition}\label{onestep}
Let $u$ be a solution of the homogeneous wave equation on $M\times\R$ with
finite energy. For $0<\beta\le\ell\le1$ and $t_0\in\R$ let
\[
 b_u=\sup_{|t-t_0|\le\ell}\|u(t)\|_{L^2(B(p,a_*))},\qquad
 E_u=\sup_{t\in\R}\|u(t)\|_2.
\]
There exist uniform constants $\beta_0,c,C>0$ such that for $\beta<\beta_0$ and
$\mu\ge C\beta^{-60}$, we have
\begin{equation}\label{step}
 \|\B_\mu u(t_0)\|_{L^2(B(p,a_*+\ell-\beta))}
      \le e^{C\mu} b_u+e^{-c\mu\beta^{3/2}}E_u .
\end{equation}
\end{proposition}

\begin{proof}
We first assume that $u$ is a finite sum of eigenfunctions with time-dependent
coefficients. Define
\[
 W(x,z)=\int_\R K_\mu(t,z)u(x,t_0+t)\dd t .
\]
Integrating by parts twice in $t$ and using \eqref{mehler}, we obtain
\[
 \cL W(x,z)=\int_\R E_\mu(t,z)u(x,t_0+t)\dd t,
 \qquad \|\cL W(\cdot,z)\|_2\le C\mu e^{-B^2\mu}E_u .
\]
For this integration by parts one can use \eqref{kerneldef} on the original
line, where the kernel and its derivatives have Gaussian decay as
$|t|\to\infty$. Splitting the time integral at $|t|=\ell$, we have by
Lemma~\ref{env}
\begin{align}
 \|W(\cdot,z)\|_{L^2(B(p,a_*))}&\le C b_u+C e^{-\mu w(\ell,z)} E_u,\label{inner}\\
 \|W(\cdot,z)\|_2&\le C e^{-(6/5)\mu(-z)_+^{3/2}} E_u .\label{outer}
\end{align}

\smallskip
\noindent\textit{Choice of cutoffs.}
We wish to estimate $W(\cdot,0)$ in the annulus
$a_*\le r\le a_*+\ell-\beta$. The inner cutoff will be taken just
inside the observation ball and the outer one close to the sphere
$r=a_*+\ell$. In addition we must cut off near the set $\Theta=0$
where the strict inequality in \eqref{strict} degenerates.

Put $s=a_*+\ell-r$, $d=\beta^3$, and take $\Phi=w(s,z)+dw(s,z)^2$. Write
$\Theta=\Theta(s,z)$. Let $\chi_0\in C^\infty(\R)$ be zero on $(-\infty,0]$,
equal to one on $[1,\infty)$ and $0\le\chi_0\le1$. For $0<s<2$ in the product
region, define
\[
 \chi=\chi_0\left(\frac{r-a_*+4d}{2d}\right)
       \chi_0\left(\frac{s-2d}{2d}\right)
       \chi_0\left(\frac{\Theta-2d}{2d}\right)\chi_0(z+19) .
\]
We extend $\chi$ by zero everywhere else. Observe that $s\le\ell+4d<2$ on the
support and $\Theta<0$ near $z=Z$ by \eqref{Uexp}. Since $s,\Theta\ge2d$ on the
support and the first derivatives of $\Theta$ are bounded, the neighborhood
condition in Lemma~\ref{carlemma} holds with some uniform $c_0>0$. Also
$|\nabla\chi|\le Cd^{-1}$ and $|\Delta\chi|\le Cd^{-2}$ by \eqref{hessr}.

\smallskip
\noindent\textit{Estimates on the supports of the derivatives of the cutoffs.}
We first estimate $e^{\mu\Phi}W$ on a neighborhood of these supports.
This allows us to estimate its first derivatives there by the elliptic
equation. We enlarge each of the transition intervals of the first three factors
by $d/4$ at each endpoint in the variables $r,s,\Theta$, respectively, and that
of the last factor by $1/4$ in $z$. In each region we keep the support
restrictions of the other factors enlarged by the same amounts.

\smallskip
\noindent (1) In the transition region of the first factor, $r<a_*$ and
$|s-\ell|\le5d$. Let $U_1(z)$ be the set of points of this enlarged region at
height $z$.
Since $w$ and its first derivatives are bounded, we have
$\Phi(s,z)\le w(\ell,z)+Cd$ on $U_1(z)$. Thus by \eqref{inner},
\begin{align*}
 \| e^{\mu\Phi} W(\cdot,z)\|_{L^2(U_1(z))}
 &\le C e^{\mu(w(\ell,z)+Cd)}
          \big(b_u+e^{-\mu w(\ell,z)} E_u\big)\\
 &\le C e^{C\mu} b_u + C e^{C\mu d} E_u .
\end{align*}
The second term in this estimate is uniform in $z$ because the
two occurrences of $w(\ell,z)$ cancel before integration in $z$.

\smallskip
\noindent (2) In the second region, $s\le5d$ and $\Phi\le w(0,z)+Cd$. Here we
use $\|W(\cdot,z)\|_2\le Ce^{-\mu w(0,z)}E_u$ by \eqref{tail} with $s=0$.

\smallskip
\noindent (3) In the third region, $\Theta\le5d$, and hence $\Phi\le Cd^{3/2}$.
We use \eqref{outer}.

\smallskip
\noindent (4) In the last region, $z\le-17$, $s\le 2$. By \eqref{Uexp} we have
\[
 \frac{\Phi}{(-z)^{3/2}}\le\tfrac23(1+2/17)^{3/2}+C(\kappa+d)<6/5
\]
for sufficiently small $\kappa,d$. Thus \eqref{outer} gives the required decay.

\smallskip
It follows that the $L^2$ norm of $e^{\mu\Phi}W$ in the union of the enlarged
regions is bounded by $C A_*$, where
\[
 A_*=e^{C\mu}b_u+e^{C\mu d}E_u .
\]
Choose a cutoff $\chi_1$ supported in this union, equal to one on the
support of the derivatives of $\chi$, with $0\le\chi_1\le1$ and
$|\nabla\chi_1|\le C/d$. For instance, the union contains a neighborhood
of width $c d$ of the latter support by the uniform gradient bounds
on $r,s,\Theta,z$, so a Lipschitz function of the distance suffices. Testing
$\cL W$ against $\chi_1^2 e^{2\mu\Phi}\overline W$, integrating by parts and
absorbing half the gradient term, we obtain
\begin{align*}
 \|\chi_1e^{\mu\Phi}\nabla W\|_2^2
 &\le C(1+\mu^2+d^{-2})\|e^{\mu\Phi}W\|^2_{L^2(\supp\chi_1)}
      +C\|\chi_1e^{\mu\Phi}\cL W\|_2^2\\
 &\le C(\mu^2+d^{-2}) A_*^2 .
\end{align*}
Here we used $|\nabla\Phi|\le C$ and $\sup\Phi<B^2/2$ on the supports of both
cutoffs, by the choice of $B$ and small $d$. It follows from
$[\cL,\chi]W=2\langle\nabla\chi,\nabla W\rangle+(\Delta\chi)W$ that
\[
 \|e^{\mu\Phi}\cL(\chi W)\|_2\le C(\mu d^{-1}+d^{-2})A_* .
\]
Since $\mu\ge C\beta^{-60}=Cd^{-20}$, Lemma~\ref{carlemma} gives
\[
 \|e^{\mu\Phi}\chi W\|_{H^1}\le C\mu^{1/2}d^{-5/2}A_* .
\]

\smallskip
\noindent\textit{Removal of the weight.}
By the trace inequality in the variable $z$, the last bound holds for the $L^2$
norm of the restriction to $z=0$. On $a_*\le r\le a_*+\ell-\beta$ we have
$s\ge\beta$ and $\Theta(s,0)\ge s/2$ by $\Theta(0,0)=0$ and $\Theta_s\ge1/2$.
Consequently $\chi(x,0)=1$ and $\Phi(x,0)\ge c\beta^{3/2}$. In $B(p,a_*)$ we
directly use \eqref{inner} at $z=0$ and $w(\ell,0)\ge c\beta^{3/2}$. Dividing by
$M_\mu$ and using Lemma~\ref{mass}, we obtain
\[
 \|\B_\mu u(t_0)\|_{L^2(B(p,a_*+\ell-\beta))}
 \le C\mu^{4/3}d^{-5/2}
 \left(e^{C\mu}b_u+e^{-c\mu\beta^{3/2}+C\mu d}E_u\right).
\]
Since $d=\beta^3$, we have $C d\le c\beta^{3/2}/2$ for small $\beta$. Moreover
$\mu\beta^{3/2}\ge c'\mu^{39/40}$ and $d^{-1}\le C\mu^{1/20}$. Absorbing the
powers of $\mu$ and $d^{-1}$ gives \eqref{step}. The general case follows by
finite spectral projections, since the convergence in energy, and hence in
$L^2$, is uniform in time.
\end{proof}

\begin{remark}
The estimate \eqref{car} has no remainder involving the weighted
$H^1$ norm as in \cite[Theorem~2.5]{FOblowup}. Nevertheless, the integral
in \eqref{filter} uses values of the wave at times outside the
observation interval. In the first cutoff region, estimating
$e^{\mu\Phi}$ and the integral over these times separately would
give an exponential factor of the form
\[
 \exp\big(\mu(\sup_z \Phi(s,z)-\inf_z w(\ell,z))\big).
\]
Here the infimum is zero if we take the whole $z$-interval, whereas
the supremum stays bounded away from zero as $\beta\to0$. Comparing
the two functions at the same $z$ gives $e^{C\mu d}$ instead.
Thus the factor after removal of the weight is \eqref{newloss},
which is small for every sufficiently small $\beta$ independently
of $\ell$. Compare this with \eqref{oldloss}.
\end{remark}

\subsection{An estimate at time zero}\label{optimize}

We first prove the estimate at $t=0$ for the homogeneous wave equation. From now
on the metric and time are in the original scale unless otherwise indicated. Let
$A=-\Delta_g+Q$.

\begin{proposition}\label{timeprop}
Let $D_1>0$, $0\le T\le D_1$ and let $u$ be a solution of $u_{tt}+Au=0$ with
finite energy. Denote
\[
 E^2=\|A^{1/2}u(0)\|_2^2+\|\partial_tu(0)\|_2^2,\qquad
 b_0=\sup_{|t|\le T}\|u(t)\|_{L^2(B(p,a))}.
\]
With $c_*$ as in \eqref{rescale}, fix an integer $J>c_*D_1+1$ and put
$m=3(J-1)$. There exist uniform constants $\eta_0,C>0$ depending on
$n,D,K,v_0,Q_0,a,D_1,J$ such that for $0<\eta<\eta_0$ and $\lambda\ge
C\eta^{-60}$,
\begin{equation}\label{preview}
 \|u(0)\|_{L^2(B(p,a+T-\eta))}
 \le e^{C\lambda\eta^{-m}}b_0+C\lambda^{-2/3}E .
\end{equation}
In particular,
\begin{equation}\label{timezero}
 \|u(0)\|_{L^2(B(p,a+T-\eta))}
 \le C\eta^{-2(J+19)} E\big(\log(2+E/b_0)\big)^{-2/3}.
\end{equation}
For any $N>0$, we also have
\begin{equation}\label{UC}
 \|u(0)\|_{L^2(B(p,a+T-\eta))}
 \le e^{C\eta^{-P}}b_0+C\eta^N E,
\end{equation}
where $P=m+\max\{64,\lceil3(N+1)/2\rceil\}$ and the constants in \eqref{UC} may
also depend on $N$.
\end{proposition}

\begin{proof}
We assume $\eta_0<a$. If $T\le\eta$, \eqref{preview} follows from the
observation at time zero. Suppose that $T>\eta$. We extend the solution to all
times by the homogeneous wave equation. By $A\ge1$ and conservation of energy,
$\sup_t\|u(t)\|_2\le E$ and $\sup_t\|u_t(t)\|_2\le E$.

We use \eqref{rescale} and put $T_*=c_* T$, $\eta_*=c_*\eta$.
We choose all the parameters before choosing the centers of the
balls in Proposition~\ref{onestep}. Set
\[
 \ell=T_*/J,\qquad\beta=\eta_*/(2J),\qquad
 \mu_j=\lambda\beta^{-3(J-j)},\quad j=1,\ldots,J .
\]
Then $0<\beta<\ell\le1$ and $\mu_j\ge C\beta^{-60}$ for all $j$ by taking the
constant in the lower bound for $\lambda$ sufficiently large. Write
$u_0(x,t)=u(x,t/c_*)$ in the rescaled units and define
\[
 u_j=\B_{\mu_j}u_{j-1},\qquad 1\le j\le J .
\]
Each $u_j$ solves the same homogeneous equation in the rescaled
variables. Indeed, the time translates of a solution have the same
energy, so that the integral in \eqref{filter} and the corresponding
integral of its time derivative converge in $H^1(M)$ and $L^2(M)$,
respectively. The assertion follows by linearity and continuity of
the solution operator. By \eqref{normk} and \eqref{filter}, $\B_\mu$ is bounded
uniformly in $\mu$ in the norm $\sup_t\|\cdot\|_2$, and the same holds for the
time derivative. Moreover, using
$\|v(t+\tau)-v(t)\|_2\le |\tau|\sup_t\|v_t(t)\|_2$
for a finite energy solution $v$, we have
\begin{equation}\label{filtererr}
 \sup_t\|\B_\mu v(t)-v(t)\|_2
 \le \frac{\int_\R |tK_\mu(t,0)|\dd t}{M_\mu}\sup_t\|v_t(t)\|_2
 \le C\mu^{-2/3}\sup_t\|v_t(t)\|_2 .
\end{equation}

We use \eqref{filtererr} only at the end of the argument. Indeed,
an error of order $\mu_j^{-2/3}$ introduced at step $j$ would be
multiplied by $e^{C\mu_{j+1}}$ at the next step.

Take $y$ with $d_{g_*}(p,y)\le T_*-\eta_*/2$. Divide a minimizing geodesic from
$p$ to $y$ into $J$ equal parts with endpoints $p_0=p,\ldots,p_J=y$. Each part
has length at most $\ell-\beta$. Denote
\[
 b_j^*=\sup_{|t|\le T_*-j\ell}\|u_j(t)\|_{L^2(B_{g_*}(p_j,a_*))},
 \qquad 0\le j\le J .
\]
For every time in the $j$-th interval the preceding interval contains
$[t-\ell,t+\ell]$. This holds also for $j=J$, when the last interval consists of
$t=0$. Since $B_{g_*}(p_j,a_*)\subset B_{g_*}(p_{j-1},a_*+\ell-\beta)$,
Proposition~\ref{onestep} gives
\[
 b_j^*\le e^{C\mu_j}b_{j-1}^*+C_J e^{-c\mu_j\beta^{3/2}} E.
\]
We have included the fixed factors from the rescaling in $C_J$. Iterating the
inequality, we obtain
\begin{align*}
 b_J^*&\le e^{C\sum_j\mu_j}b_0^*
 +C_J E\sum_{j=1}^J\exp\left(-c\mu_j\beta^{3/2}+C\sum_{k>j}\mu_k\right)\\
 &\le C_J e^{C'\mu_1}b_0+C_J e^{-c'\lambda\beta^{3/2}} E,
\end{align*}
where we used $\sum_{k>j}\mu_k\le 2\beta^3\mu_j$ for small $\beta$ and $b_0^*=c_*^{n/2}b_0$.

By volume comparison there is an $\eta_*/4$-net of the closed ball of radius
$T_*-\eta_*/2$ about $p$ with at most $C\eta^{-n}$ points in this ball. The
balls of radius $a_*$ about these points cover $B_{g_*}(p,a_*+T_*-\eta_*)$.
Indeed, on a minimizing geodesic from $p$ to a point of the latter ball, take
the point at distance $T_*-\eta_*/2$ from $p$, or the endpoint if the length is
smaller, and use $\eta_*/4<a_*$. Since the function $u_J(0)$ is the same for
every center in the
covering, summing the squares of the preceding estimates gives
\[
 \|u_J(0)\|_{L^2(B_{g_*}(p,a_*+T_*-\eta_*))}
 \le C_J\eta^{-n/2}\big(e^{C'\mu_1}b_0+
                         e^{-c'\lambda\beta^{3/2}}E\big).
\]
We now apply \eqref{filtererr} on the whole manifold. Since
$\sup_t\|\partial_tu_j(t)\|_2\le C_J E$, we have
\[
 \|u_J(0)-u_0(0)\|_2
 \le C_J\sum_{j=1}^J\mu_j^{-2/3}E\le C'_J\lambda^{-2/3}E
\]
by summing the norms of $u_j(0)-u_{j-1}(0)$. In particular, the
factor $\eta^{-n/2}$ does not occur in this error. Since $\eta^{-1}\le
C\lambda^{1/60}$ and $\lambda\beta^{3/2}\ge c\lambda^{39/40}$, we have
\[
 \eta^{-n/2}e^{-c'\lambda\beta^{3/2}}\le C\lambda^{-2/3},\qquad
 C_J\eta^{-n/2}e^{C'\mu_1}\le e^{C\lambda\eta^{-m}}.
\]
Returning to the original scale gives \eqref{preview}.

To prove \eqref{timezero}, we can assume $E,b_0>0$, since for $b_0=0$ we let
$\lambda\to\infty$ in \eqref{preview}. Let $L_b=\log(2+E/b_0)$. If $L_b\ge
C'\eta^{-m-60}$, we take $\lambda=c\eta^m L_b$, where $c$ is small and then $C'$
is large. The first term in \eqref{preview} is bounded by $CEe^{-L_b/2}$ and the
second by $C\eta^{-2m/3}L_b^{-2/3}E$. If $L_b<C'\eta^{-m-60}$, we use
$\|u(0)\|_2\le E$ and $1\le C\eta^{-2(m+60)/3} L_b^{-2/3}$. This proves
\eqref{timezero} since $2(m+60)/3=2(J+19)$. Taking $\lambda=\eta^{-(P-m)}$ in
\eqref{preview} gives \eqref{UC} for sufficiently small $\eta$.
\end{proof}

\begin{remark}
For the loss in the frequency range at each step and the final
estimate of the high frequencies, see \cite[Section~1.3.2]{LaLe}.
As in \cite[Propositions~4.3, 4.4 and~5.1]{FOblowup}, we recover the
solution from the regularized solution after propagation.
The estimate of the high frequencies in
\cite[(5.5)]{FOblowup} contains $C/(\beta_{\rm FO}\mu)$, where $\beta_{\rm FO}\mu$
denotes the final cutoff frequency. The formula for $\beta_{\rm FO}$ in
\cite[Proposition 4.4]{FOblowup} contains the factor $\rho^{Nk_\rho}$ with
$k_\rho=\rho^{-2}$, where we denote the small parameter
$\delta$ of that proposition by $\rho$ as in
Section~\ref{intro-proof}. In the present proof the corresponding error for unit
energy is bounded by
\[
 C_J\mu_J^{-2/3}=C_J\beta^{-2(J-1)}\mu_1^{-2/3}.
\]
The power $2/3$ comes from the first absolute moment of the normalized kernel in
\eqref{filtererr}. The power of $\beta^{-1}$ is fixed because the number $J$ of
successive applications of \eqref{step} is fixed. The covering used at the end
of the proof does not enter this exponent.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{uc}]
Let $T>0$ be fixed, $D_1=T$ and $b=\|f\|_{L^2(M\times[-T,T])}+\eps_0$. We may
assume $b<\Lambda$, since otherwise the assertion follows
from the a priori bound. Let $v$ be the solution of \eqref{wave} with zero
initial data at $t=0$ and put $w=u-v$. By Duhamel's formula
\[
 \sup_{|t|\le T}\big(\|v(t)\|_{H^1(M)}+\|\partial_tv(t)\|_2\big)
 \le C_T\|f\|_{L^2(M\times[-T,T])}.
\]
The homogeneous solution $w$ extends to all times with energy $E_w$ satisfying
\[
 2T E_w^2=\int_{-T}^T(\|A^{1/2}w(t)\|_2^2+\|\partial_tw(t)\|_2^2)\dd t
 \le C_T\Lambda^2 .
\]
Indeed, for $u$ of the stated regularity we first use the scalar equations in
the eigenbasis of $A$ and the energy identity for finite spectral projections of
$w$. Monotone convergence gives the bound on the full initial energy and hence
the extension. By the one-dimensional Sobolev inequality with values in
$L^2(B(p,a))$,
\[
 \sup_{|t|\le T}\|w(t)\|_{L^2(B(p,a))}\le C_T b .
\]

Let $\eta=\sqrt h<\eta_0$. For each $t$ with $T-|t|>\eta$ we apply
\eqref{timezero} to $w(t+\cdot)$ on the symmetric interval of half-length
$T-|t|$. Its constants are uniform for all these intervals. For $x\notin B(p,a)$
we have $d(x,B(p,a))=d(x,p)-a$.
Hence the ball in \eqref{timezero} contains the corresponding section of
$\Omega(h)$, and for $T-|t|\le\eta$ the section is empty. Since
$E(\log(2+E/b))^{-2/3}$ is increasing in both $E$ and $b$ for positive
arguments, integration of the squared estimates gives \eqref{ucest} for $w$ with
$C_2=J+19$. Adding $v$ gives the result for $u$, since $b\le
C\Lambda(\log(2+\Lambda/b))^{-2/3}$ for $0<b<\Lambda$. The case $b=0$ follows by
a limit.
\end{proof}

\section{Stability of Gel'fand's inverse problem with interior data}\label{application}

We first state the result for Schr\"odinger operators. We use the
definition \eqref{data-sp} with the eigenvalues and eigenfunctions of
$-\Delta_g+q$, where now the first eigenvalue need not be zero. Recall
that a map is an $\eps$-isometry if it changes distances by at most
$\eps$ and its image is an $\eps$-net.

\begin{theorem}\label{main}
Let $(M_i,g_i)\in\MC(n,D,K,v_0)$ and let $q_i$ be real-valued smooth
functions with $\|q_i\|_{C^{0,1}(M_i)}\le C_0$, $i=1,2$.
Suppose that $U_i\subset M_i$ are isometric open sets containing balls
of radius $r_0>0$. If the interior spectral data of $-\Delta_{g_i}+q_i$
on $U_i$ are $\delta$-close for $0<\delta<\delta_0$, then $M_1$ and
$M_2$ are diffeomorphic and
\[
 d_L(M_1,M_2)\le C|\log\delta|^{-\alpha}.
\]
Moreover, there exists a $C|\log\delta|^{-\alpha}$-isometry
$\Psi:M_1\to M_2$ such that
\[
 \sup_{x\in M_1}|q_1(x)-q_2(\Psi(x))|\le C|\log\delta|^{-\alpha}.
\]
The constants $C,\alpha,\delta_0>0$ depend only on $n,D,K,v_0,C_0,r_0$.
\end{theorem}

We first prove Theorem~\ref{main}. We follow \cite[Sections~4--6]{Lu}
and use the notation there. We give the choice of parameters in the
approximation of the Fourier coefficients and explain the two changes
needed to dispense with the bounds on the covariant derivatives of
curvature. The proofs for the wave data and the heat kernel data are
given in Sections~\ref{wave-upper} and~\ref{heat-upper}, respectively.

\subsection{Approximation of the Fourier coefficients}\label{fourier}
As in \cite[(2.1)]{Lu}, adding the same constant $C_0+1$ to the
potential and the eigenvalues, we may assume that $1\le q\le 2C_0+1$.
This does not change the eigenfunctions or the errors in
\eqref{data-sp}. We take the first eigenfunction $\pv_1$ positive.
By \cite[Lemma~2.1]{Lu} and interior elliptic estimates in harmonic
coordinates,
\begin{equation}\label{ground}
 \pv_1\ge c_1>0,\qquad \|\pv_1\|_{C^{0,1}(M)}\le C .
\end{equation}
In particular the first eigenfunctions in \eqref{data-sp} can be
taken positive on both manifolds for small $\delta$.

Fix $r=\frac1{20}\min\{r_0,i_0,(1+K)^{-1}\}$, where $i_0$ is the
uniform lower bound for the injectivity radius. We take $B(p,5r)\subset U$
and put $B=B(p,r/2)$. The isometry of the observation sets identifies
these balls, as is seen by mapping radial geodesics from $p$. In
particular, the distances between points in $B(p,2r)$ are given since
any minimizing geodesic between them stays in $B(p,5r)$.

For $0<\eps<r/64$, let $\{z_k\}_{k=1}^N$ be a maximal $\eps/2$-separated
set in $B$ and let $U_k\ni z_k$ be the sets of diameter at most $\eps$
in \cite[(4.1)]{Lu}, with $r$ in place of $r_0$. One can take the
open Voronoi cells about $z_k$ intersected with $B(z_k,\eps/2)$,
assigning boundary points by index for the piecewise constant
functions on $B$. Write
$M(S,t)=\{x\in M:d(x,S)<t\}$. As in \cite[(4.3)]{Lu}, put
\[
 M_\alpha=\bigcup_{k:\alpha_k>0}M(U_k,\alpha_k).
\]
Fix $0<a<\min\{a_0,r/100\}$. We need only multi-indices $\alpha$
with at most $L_*+1$ nonzero entries, all in $[r/16,D+a/4]$,
where $L_*$ is a uniform constant specified in Section~\ref{dist-rec}.
We omit the trivial case $M_\alpha=\emptyset$. Denote by $M_\alpha(s)$ the union with $s$ added to the
nonzero entries.

We record two observations concerning the use of
Proposition~\ref{timeprop}. First, for each $\alpha_k>0$ put
\begin{equation}\label{enlarge}
 \widetilde U_k=M(U_k,a),\qquad b_k=\alpha_k-a,\qquad
 M(\widetilde U_k,b_k)=M(U_k,\alpha_k).
\end{equation}
For the same enlargement of the observation set and shortening of
the time interval in the case of balls, see \cite[Section~4.1, (61)]{BKL2022}.
The sets $\widetilde U_k$ are known subsets of $U$. In the minimization of
\cite[(4.12)--(4.13)]{Lu} we can therefore use $\widetilde U_k$ and $b_k$ in
place of $U_k$ and $\alpha_k$. In fact, for
$W(v)(t)=\cos(t\sqrt{-\Delta_g+q})v$ we have
\begin{equation}\label{domain-uc}
 \|v\|_{L^2(M_\alpha(-2\eta))}
 \le e^{C\eta^{-P}}\max_{k:\alpha_k>0}\sup_{|t|\le b_k}
       \|W(v)(t)\|_{L^2(\widetilde U_k)}+C\eta^3\|v\|_{H^1(M)}
\end{equation}
for $0<\eta<\eta_0$. To see this, take an $\eta$-net of $U_k$
with at most $C\eta^{-n}$ points in $U_k$. For each such point $z$,
$B(z,a)\subset \widetilde U_k$, and the balls $B(z,\alpha_k-\eta)$ cover
$M(U_k,\alpha_k-2\eta)$. Apply \eqref{UC} with $T=b_k$, $D_1=D$
and the exponent $N$ there equal to $n+3$, and sum the estimates.
In particular $P$ is independent of $\eps$ and $\eta$.

Second, uniformly in the choice of $U_k$,
\begin{equation}\label{domain-shell}
 \vol\big(M_\alpha(2\eta)\setminus M_\alpha(-2\eta)\big)\le C\eta .
\end{equation}
Indeed, for a finite set $S$, the ratio
$\vol(M(S,t))/V_{-K^2}(t)$ is nonincreasing in $t$, where
$V_{-K^2}(t)$ is the volume of a ball of radius $t$ in the simply
connected space form of curvature $-K^2$. Apply relative volume
comparison in each Voronoi cell of $S$, which is star-shaped with
respect to its center, and sum over the cells, see
\cite[Lemma~2.4]{HKP}.
The assertion for $U_k$ follows by taking increasing finite subsets
with dense union. This proves \eqref{domain-shell} since the nonzero
radii are bounded away from zero.

\begin{lemma}\label{fourier-lemma}
Let $\{\lambda_j^a,\pv_j^a|_U\}$ be a $\delta$-approximation of the
interior spectral data in the sense of \cite[Definition~1.1]{Lu}.
For all the above multi-indices $\alpha$, these data determine numbers
$\mathcal L^a(M_\alpha)$ satisfying
\begin{equation}\label{integrals}
 \left|\mathcal L^a(M_\alpha)-\int_{M_\alpha}\pv_1^2\dd V_g\right|
 \le C\eta\qquad\text{if}\qquad \delta\le\exp(-C_*\eta^{-P}).
\end{equation}
\end{lemma}

\begin{proof}
We follow the proof of \cite[Proposition~4.1 and Lemma~4.2]{Lu} with $u=\pv_1$,
keeping track of the dependence on $\eta$. Put
$\mathcal V_J=\operatorname{span}\{\pv_1,\ldots,\pv_J\}$ and take
\[
 E=C_E\eta^{-1},\qquad
 \eps_1=e^{-A_1\eta^{-P}},\qquad J=\lceil e^{A_2\eta^{-P}}\rceil .
\]
Choose $C_E$ sufficiently large and $A_1$ larger than the constant
in the exponential in \eqref{domain-uc}. Take $A_2>nA_1$ and
$C_*>A_1+(1+1/n)A_2$. Then for small $\eta$,
$J\le\delta^{-1}$ and $CJ\sqrt{\lambda_J}\,\delta\le\eps_1$, using
the uniform bounds $\lambda_j\asymp j^{2/n}$. For the Laplacian, see
\cite[Theorems~1.1 and~1.3]{HKP}. The min--max principle and the
bounds on the shifted potential give the stated estimates.

For $v=\sum_{j=1}^J v_j\pv_j$ denote by $W^a(v)$ the sum in
\cite[(4.9)]{Lu} with the approximate data. Let $\mathcal U^a$
be given by \cite[(4.12)]{Lu} with the change \eqref{enlarge},
that is, we impose
\[
 \sum_{j=1}^J v_j^2\le1,\qquad
 \sum_{j=1}^J\lambda_j^a v_j^2\le E^2+\delta,\qquad
 \|W^a(v)\|_{H^1(\widetilde U_k\times[-b_k,b_k])}\le 2\eps_1
 \quad(\alpha_k>0).
\]
The number in \eqref{integrals} is the square of the minimum in
\cite[(4.13)]{Lu},
\[
 \mathcal L^a(M_\alpha)=\min_{v\in\mathcal U^a}
 \|\pv_1-v\|_2^2=\min_{v\in\mathcal U^a}
 \left((1-v_1)^2+\sum_{j=2}^J v_j^2\right).
\]
By \cite[(4.10)--(4.11)]{Lu}, $\|v\|_{H^1(M)}\le CE$ and the
corresponding norms of $W(v)$ are at most $3\eps_1$. Since
$b_k\ge r/32$, the one-dimensional Sobolev inequality in time and
\eqref{domain-uc} give
\[
 \|v\|_{L^2(M_\alpha(-2\eta))}
 \le Ce^{C\eta^{-P}}\eps_1+C\eta^3E\le C\eta^2 .
\]
Restricting the norm of $\pv_1-v$ to $M_\alpha(-2\eta)$ and using
\eqref{ground} and \eqref{domain-shell} gives the lower bound.

For the upper bound we use the cutoff and spectral projection
argument of \cite[Lemmas~4.1 and~4.2]{BILL2025}. Take $0\le\chi\le1$
vanishing on $M_\alpha$ and
equal to one outside $M_\alpha(\eta)$, with
$|\nabla\chi|\le C/\eta$, $|\Delta_g\chi|\le C/\eta^2$.
Such a cutoff is obtained by multiplying radial cutoffs about a
maximal $\eta/4$-separated set in $M_\alpha$, each zero up to radius
$\eta/4$ and one beyond $\eta/2$. The bounds follow from bounded
overlap and Hessian comparison. Put $w=\chi\pv_1$ and let $P_J$ be
the orthogonal projection onto $\mathcal V_J$. Then
\[
 \|P_Jw\|_{1;q}\le\|w\|_{1;q}\le E,\qquad
 \|w-P_Jw\|_{1;q}\le
 \lambda_{J+1}^{-1/2}\|(-\Delta_g+q)w\|_2\le CJ^{-1/n}\eta^{-2},
\]
where $\|\cdot\|_{1;q}$ is the energy norm in \cite[(4.6)]{Lu}.
By \eqref{enlarge} and finite propagation speed, $W(w)$ vanishes on
$\widetilde U_k\times[-b_k,b_k]$ whenever $\alpha_k>0$. The last bound and conservation of energy give
$\|W(P_Jw)\|_{H^1(\widetilde U_k\times[-b_k,b_k])}\le\eps_1$ by the choice
of $A_2$. Thus $P_Jw\in\mathcal U^a$ by the same data error estimates.
Since $\pv_1\in\mathcal V_J$, we obtain
\[
 \|\pv_1-P_Jw\|_2^2\le\|\pv_1-w\|_2^2
 \le\int_{M_\alpha(\eta)}\pv_1^2\dd V_g .
\]
This proves \eqref{integrals} by \eqref{domain-shell}. In particular,
if $v$ is a minimizer, the same upper and lower bounds show that
$\|\pv_1-v\|_{L^2(M\setminus M_\alpha(-2\eta))}^2\le C\eta$.
Thus $\pv_1-v$ approximates $\one_{M_\alpha}\pv_1$ in $L^2(M)$
with error $C\sqrt\eta$, as in \cite[Proposition~4.1]{Lu}.
\end{proof}

\subsection{Reconstruction of the metric}\label{dist-rec}
We first prove the estimate for distance coordinates which replaces
\cite[Proposition~3.5]{Lu}. For an earlier choice of distance
coordinates see \cite[Section~2.2, Proposition~2]{BKL2022}. The argument below avoids
a uniform estimate on the continuity of the cut distance.

\begin{lemma}\label{coordinates}
There exist uniform constants $0<r_L<r/64$ and $C>0$ such that
for any $r_L$-net $\{z_k\}_{k=1}^L$ in $B$ containing $p$,
\[
 d(x,y)\le C\max_{1\le k\le L}|d(x,z_k)-d(y,z_k)|,\qquad
 d(x,B),d(y,B)\ge r/32 .
\]
\end{lemma}

\begin{proof}
Fix a unit vector $e\in T_xM$. There is a minimizing geodesic from $x$
to some $w\in B(p,r/4)$ whose initial unit vector $v$ satisfies
$|\langle v,e\rangle|\ge c_0>0$. Indeed, by volume comparison in
polar coordinates at $x$, the set of minimizing directions to
$B(p,r/4)$ has spherical measure uniformly bounded below, see
\cite[Lemma~2.8]{Iva}. For small
$c_0$ the measure of the band $|\langle v,e\rangle|<c_0$ is smaller
than this lower bound.

Let $z$ be the point of this segment at distance $r/128$ before $w$,
and take $z_k$ with $d(z,z_k)\le r_L$. For $\xi=z,z_k$ we have
\[
 d(w,\xi)+d(\xi,x)\le d(w,x)+2r_L .
\]
Both terms on the left are at least $r/256$ for $r_L<r/256$.
Let $\gamma(t)=\exp_x(te)$, $0<t\le t_0<i_0$. Apply
\cite[Proposition~4.3]{FILLN} to $w,\xi,x,\gamma(t)$ with error
$2r_L$, choosing $\Lambda$ there sufficiently large that
$\Lambda^{-1/2}<r/256$ and the bounds in \cite[(1.1)]{FILLN} hold.
For small $t_0,r_L$ this gives
\[
 \frac{d(x,\xi)-d(\gamma(t),\xi)}{t}
 =\langle e,v_\xi\rangle+O(r_L^{1/4}+t_0^{1/3}),
\]
where $v_\xi$ is an initial unit vector of a minimizing geodesic
from $x$ to $\xi$, and $v_z=v$. At $t=t_0$ the two quotients differ
by at most $2r_L/t_0$. Choosing first $t_0$ small and then $r_L$
small shows that the absolute value of the quotient for $z_k$ is at
least $c_0/2$ for every $0<t\le t_0$. Taking $e$ in the direction
of $y$ proves the assertion for $d(x,y)\le t_0$.

Denote the maximum in the lemma by $b$. For small $b$, we have
$d(x,y)\le C\sqrt{b+r_L}$ by \cite[Proposition~5.2(1)]{FILLN},
applied to the exact distance vectors on $\{z_k\}_{k=1}^L$ of an
$r_L$-net of $M$ with $x,y$ added. Here the observation set is $B$,
the distinguished point is $p$ and we may take both errors there
equal to $2r_L$. Decreasing $r_L$ if necessary, $d(x,y)\ge t_0$
therefore implies $b\ge c(t_0)>0$. The lemma follows from the
diameter bound.
\end{proof}

We recall which integrals in Lemma~\ref{fourier-lemma} are needed.
Take $z_1=p$ and choose the first $L$ points of the $\eps/2$-net
to be a maximal $r_L$-separated set in $B$. Thus $L\le L_*$ for a
uniform $L_*$. Put
\begin{equation}\label{precision}
 b_*=4(L_*+n+1),\qquad \eta=\eps^{b_*}.
\end{equation}
Use the slices $M_\beta^*$ and $M_\beta^\eps$ and the multi-indices
$\beta\langle l\rangle$ of \cite[(4.14)--(4.16)]{Lu}. In particular
\[
 M_\beta^*=\bigcap_{k:\beta_k>0}
 \{x:\beta_k\eps-\eps\le d(x,U_k)<\beta_k\eps\},
\]
and $M_\beta^\eps$ is obtained by enlarging each interval by $\eps^2$
at both ends. In testing a distance function we use only the first
$L$ entries and one further entry $l$ at a time. Since
$r/8\le\beta_k\eps\le D+\eps$ for the entries tested in
\cite[Definition~4.4]{Lu}, all nonzero radii are in $[r/16,D+a/4]$
for small $\eps$.

By \cite[Lemma~4.3]{Lu} the error for each enlarged slice
$M^\eps_{\beta\langle l\rangle}$ is at most $C2^{L+1}\eta$,
which is $o(\eps^{2n})$ as required in \cite[(4.17)--(4.19)]{Lu}.
The same argument for $M_\tau^*$ with only the first $L$ entries
gives error at most $C2^L\eta$. Our choice \eqref{precision} therefore also meets the accuracy
requirement \cite[(5.14)]{Lu} for the reconstruction of the potential.

We can now apply the construction of
\cite[Definitions~4.4, 4.6 and Lemma~4.5]{Lu} with
Lemma~\ref{coordinates} in place of \cite[Proposition~3.5]{Lu}.
Indeed the points for which the estimate is used have distance
at least $r/32$ from $B$, by the first $L$ inequalities defining
the slices. We include in $\mathcal R^*_{\rm in}$ the exact functions
$r_\xi=d(\xi,\cdot)|_B$ of an $\eps$-net of $B(p,2r)$ containing $p$.
This includes the points used below for the potential in the given
part of the manifold. We obtain
\[
 d_H\big(\mathcal R^*,\mathcal R_B(M)\big)\le C\eps,\qquad
 \mathcal R_B(M)=\{d(x,\cdot)|_B:x\in M\},
\]
where the Hausdorff distance is taken in $L^\infty(B)$.

As in \cite[Proposition~4.8]{Lu}, applying
\cite[Theorem~1.2]{FILLN} to the values at $z_1,\ldots,z_N$ gives a
manifold $\widehat M$ diffeomorphic to $M$ and numbers $\widehat d_{ij}$
such that
\begin{equation}\label{metric-recovery}
 d_L(M,\widehat M)\le C\eps^{1/12},\qquad
 |\widehat d_{ij}-d(x_i,x_j)|\le C_7\eps^{1/8}
\end{equation}
for the corresponding points $x_i,x_j\in X$ of
\cite[Definition~4.6]{Lu}, see also \cite[Definition~2.3 and (8.4)]{FILLN}.
The exponent $1/12$ results from applying the geometric Whitney
theorem \cite[Corollary~3]{FIKLN}, with exponent $2/3$, to the
distance error of order $\eps^{1/8}$, see \cite[Section~8]{FILLN}.
Here $X$ need not be known. We choose the piecewise constant functions
in $\mathcal R^*$ to take their prescribed values at the centers $z_k$.

We will use the same conclusion for the wave and heat kernel data.
For this purpose it suffices to approximate $\vol(M_\alpha)$ with
error $C\eta$ for all the above $\alpha$. Indeed the proof of
\cite[Lemma~4.5]{Lu} applies verbatim with $1$ in place of $\pv_1$.
If two manifolds give the same approximate numbers, the choices of
$\mathcal R^*$ and $\widehat M$ are common to them. Thus
\begin{equation}\label{metric-comparison}
 d_L(M_1,M_2)+\GH(M_1,M_2)\le C\eps^{1/12}.
\end{equation}

\subsection{Reconstruction of the potential}\label{pot-rec}
Write $\pv=\pv_1$. Take the disjoint sets $V_i=M_\tau^*$ and the
corresponding points $x_i$ of \cite[Definitions~5.1 and~5.3]{Lu}.
By \cite[Lemma~5.2 and Proposition~5.4]{Lu} with
Lemma~\ref{coordinates}, the $V_i$ cover $M\setminus B(p,r)$ and
$V_i\subset B(x_i,C_3\eps)$. For the weighted graph Laplacian on
a net and its normalization, see Burago, Ivanov and Kurylev
\cite[(1.3) and Section~2.3]{BIK}. We use the graph Laplacian
$\Delta_X$ with approximate weights as in
\cite[Definition~5.10 and Remark~5.12]{Lu}, with the same two radii
\[
 \rho_1=\eps^{1/16},\qquad \rho_2=\eps^{1/(64n)}.
\]
As in \cite[(5.4)]{Lu}, the square of $\widehat{\pv}(x_i)$ is
determined by averaging $\pv^2$ at radius $\rho_1$. The graph
Laplacian at radius $\rho_2$ then approximates
\begin{equation}\label{ball-op}
 L_\rho(x)=\frac{2(n+2)}{\rho^2\vol(B(x,\rho))}
 \int_{B(x,\rho)}\big(\pv(y)-\pv(x)\big)\dd V_g(y),\qquad \rho=\rho_2 .
\end{equation}
More precisely, for $d(x_i,p)\ge r+3\rho_2$,
\begin{equation}\label{graph}
 |\widehat{\pv}(x_i)-\pv(x_i)|\le C\eps^{1/16},\qquad
 |(\Delta_X\widehat{\pv})(x_i)-L_{\rho_2}(x_i)|\le C\eps^{1/64}.
\end{equation}
These estimates follow from \cite[Lemmas~5.5--5.8, Corollary~5.9 and
the first part of the proof of Proposition~5.11]{Lu}, using only
\eqref{ground}, \eqref{metric-recovery} and volume comparison.
As in \cite[Section~5.3]{Lu}, we may replace $\int_{V_i}\pv^2\dd V_g$
by $\mathcal L^a(V_i)$, setting negative approximations to zero. Indeed, by
\eqref{precision} the sum of the errors in these integrals is at most
$C\eps^{-L_*}2^{L_*}\eta$. This is sufficient even after division by
$\rho_1^n\rho_2^{n+2}$ in the two averages.

It remains to compare \eqref{ball-op} with the Laplacian, as in
\cite[(5.10)--(5.12)]{Lu}, without bounds on derivatives of curvature. We claim that, uniformly
in $x\in M$ and for small $\rho$,
\begin{equation}\label{ball-laplace}
 |L_\rho(x)-\Delta_g\pv(x)|\le C\rho .
\end{equation}
In fact, put $I(t)=\int_{\partial B(x,t)}(\pv-\pv(x))\dd S$.
Differentiating in polar coordinates and using the divergence theorem,
we obtain
\begin{align*}
 I'(t)-\frac{n-1}{t}I(t)
 &=\int_{B(x,t)}\Delta_g\pv\dd V_g
   +\int_{\partial B(x,t)}(\pv-\pv(x))
       \left(\Delta_g d(x,\cdot)-\frac{n-1}{t}\right)\dd S\\
 &=\nu_n t^n\Delta_g\pv(x)+O(t^{n+1}),
\end{align*}
where $\nu_n$ is the Euclidean unit ball volume. For the second
equality we used $\Delta_g d(x,\cdot)=(n-1)/t+O(t)$ by Hessian
comparison and the fact that $\Delta_g\pv=(q-\lambda_1)\pv$ is
uniformly Lipschitz by \eqref{ground}. Dividing by $t^{n-1}$,
integrating from zero and using $t^{1-n}I(t)\to0$ gives
\[
 I(t)=\tfrac12\nu_n t^{n+1}\Delta_g\pv(x)+O(t^{n+2}).
\]
Integrating once more and using
$\vol(B(x,\rho))=\nu_n\rho^n(1+O(\rho^2))$ proves \eqref{ball-laplace}.

\begin{proof}[Proof of Theorem~\ref{main}]
Use the spectral data of $M_2$ in \eqref{data-sp} as a common
$\delta$-approximation for $M_1,M_2$. Put
$\eps=(2C_*/|\log\delta|)^{1/(b_*P)}$. By
\eqref{integrals} and \eqref{precision} we have \eqref{metric-comparison}.
For the indices satisfying \cite[(5.15)]{Lu}, namely
$\widehat d_{0i}\ge r+3\rho_2+C_7\eps^{1/8}$ with $x_0=p$, take
as in \cite[(5.16)]{Lu}
\[
 \widehat q_i=\lambda_1^a+
     \frac{(\Delta_X\widehat{\pv})(x_i)}{\widehat{\pv}(x_i)} .
\]
By \eqref{ground}, \eqref{graph} and \eqref{ball-laplace},
$|\widehat q_i-q(x_i)|\le C\rho_2$. The $C_3\eps$-neighborhood
of these points covers $M\setminus B(p,3r/2)$, as in
\cite[Proposition~5.13]{Lu}. On the chosen net in $B(p,2r)$ we
apply \cite[(6.1)--(6.5)]{Lu} with \eqref{ball-laplace} and
$\rho=\eps^{1/4}$, giving error $C(\rho+\delta\rho^{-2})$.

Thus on the two manifolds we have corresponding $C\eps$-nets with
the same approximate distances and the same approximate potentials.
As in \cite[(6.6)]{Lu}, map each Voronoi cell of the first net to
the corresponding point of the second, resolving ties by index.
This gives a Borel $C\eps^{1/8}$-isometry by \eqref{metric-recovery}.
The variation of $q_1$ on a cell is at most $C\eps$. Subtracting
the constant added to the potentials proves Theorem~\ref{main}.
For $q_1=q_2=0$ we obtain the upper bound in Theorem~\ref{optimal}
for the spectral data.
\end{proof}

\subsection{Reconstruction from wave data}\label{wave-upper}
Let $G=M_\alpha$ be as in Section~\ref{fourier}. We apply the
minimization method of Oksanen \cite[Section~2, Theorems~1 and~2]{Oks}
to interior sources, taking the constant function as the target. To choose the regularization parameter in terms of the
error in the data we need a rate of convergence for the minimum.

It suffices to use the measurements up to time $2D$. With
$\widetilde U_k$ and $b_k$ as in \eqref{enlarge}, put
\[
 \Sigma_\alpha=\bigcup_{k:\alpha_k>0}
       (D-b_k,D)\times\widetilde U_k,\qquad
 \mathcal S_\alpha=L^2(\Sigma_\alpha),\qquad Wf=u^f(D),
\]
where $u^f$ is the wave in the definition of $\Lambda_{2D}$ and the
source is extended by zero. By finite propagation speed $Wf$ vanishes
outside $\overline G$, and $\vol(\partial G)=0$ by \eqref{domain-shell}.
Integrating the wave equation over $M$ gives
\[
 \langle Wf,\one_G\rangle=\int_{\Sigma_\alpha}(D-t)f(t,x)\dd t\dd V_g(x)
 =:\ell(f).
\]
The Blagovestchenskii identity for interior sources
\cite[Appendix, Theorem~12, (44)]{HLOS} gives, with $\Lambda=\Lambda_{2D}$,
\begin{equation}\label{blago}
 \langle Wf,Wh\rangle
 =\langle f,(\mathcal J\Lambda-\Lambda^*\mathcal J)h\rangle_{\HH_{2D}},
 \qquad
 \mathcal J h(t)=\frac12\one_{(0,D)}(t)\int_t^{2D-t}h(s)\dd s .
\end{equation}
In particular the wave data determine the following number for any
$\gamma>0$,
\begin{equation}\label{oks-min}
 V_\gamma(G)=-\min_{f\in\mathcal S_\alpha}
       \big(\|Wf\|_2^2-2\ell(f)+\gamma\|f\|_2^2\big).
\end{equation}
Let $f_\gamma$ be the unique minimizer. Then
\begin{equation}\label{oks-residual}
 \vol(G)-V_\gamma(G)=\|Wf_\gamma-\one_G\|_2^2
                         +\gamma\|f_\gamma\|_2^2.
\end{equation}

\begin{lemma}\label{wave-cost}
There is a uniform constant $C_w$ such that
\[
 0\le\vol(G)-V_\gamma(G)
 \le C\big(\eta+\gamma e^{C_w\eta^{-P}}\big).
\]
Here $P$ is the same as in \eqref{domain-uc}.
\end{lemma}

\begin{proof}
We adapt Robbiano's duality argument for approximate controllability
\cite[Section~3, proof of Theorem~2]{R95}, cf.\ \cite[Lemma~5.2]{HL}.
Write $H=-\Delta_g$ and put
\[
 C(t)=\cos(t\sqrt H),\qquad S(t)=\frac{\sin(t\sqrt H)}{\sqrt H},
\]
where the second multiplier has value $t$ at zero. Then
$(W^*v)(D-t,x)=S(t)v(x)$ for $0<t<b_k$, $x\in\widetilde U_k$.
We claim that for $v\in L^2(M)$,
\begin{equation}\label{dual-wave}
 |\langle\one_G,v\rangle|\le
 e^{C\eta^{-P}}\|W^*v\|_{\mathcal S_\alpha}+C\sqrt\eta\,\|v\|_2 .
\end{equation}

We first observe that \eqref{UC} holds for $u(t)=C(t)w$ with
$E$ replaced by $\|w\|_{H^1(M)}$. In fact, the lower bound on $Q$
in Proposition~\ref{timeprop} was used to bound
$\sup_t\|u(t)\|_2$ by the energy. Here
$\|C(t)w\|_2\le\|w\|_2$ and $\|\partial_t C(t)w\|_2\le\|\nabla w\|_2$.
The proof of Proposition~\ref{onestep} applies with $Q=0$, since
only the upper bound on $|Q|$ is used in \eqref{car}.
Thus the proof of \eqref{domain-uc} applies to these waves as well.

Let $\zeta_\eta(s)=\eta^{-1}\zeta(s/\eta)$ for a smooth even
probability density $\zeta$ supported in $(-1,1)$, and put
$Fv=\int\zeta_\eta(s)C(s)v\dd s$. Then
$\|Fv\|_{H^1}\le C\eta^{-1}\|v\|_2$ by the spectral theorem.
For $|t|\le b_k-\eta$ we have
\[
 C(t)Fv=-\int\zeta_\eta'(s)S(t+s)v\dd s,\qquad
 \|C(t)Fv\|_{L^2(\widetilde U_k)}
 \le C\eta^{-3/2}\|W^*v\|_{\mathcal S_\alpha}
\]
by the evenness of $\zeta_\eta$, the oddness of $S$ and
$\|\zeta_\eta'\|_2=C\eta^{-3/2}$. Repeating the proof of
\eqref{domain-uc} with $b_k-\eta$ in place of $b_k$ gives
\[
 \|Fv\|_{L^2(M_\alpha(-3\eta))}
 \le e^{C\eta^{-P}}\|W^*v\|_{\mathcal S_\alpha}
       +C\eta^2\|v\|_2 .
\]
Write $G'=M_\alpha(-3\eta)$. Since $F$ is a self-adjoint contraction,
$F1=1$ and $F\one_{G'}$ vanishes outside $G$, we have
\[
 \|\one_G-F\one_{G'}\|_2^2
 \le\vol(G)-\vol(G')\le C\eta
\]
by \eqref{domain-shell}. Pairing with $v$ gives \eqref{dual-wave}.

Finally, let $v=\one_G-Wf_\gamma$. The normal equation for
\eqref{oks-min} gives $W^*v=\gamma f_\gamma$. Hence
\[
 \|v\|_2^2+\gamma\|f_\gamma\|_2^2=\langle\one_G,v\rangle
 \le e^{C\eta^{-P}}\gamma\|f_\gamma\|_2+C\sqrt\eta\,\|v\|_2 .
\]
The lemma follows from Young's inequality and \eqref{oks-residual}.
\end{proof}

We choose the regularization parameter by setting
\begin{equation}\label{gamma}
 A=(C_w+2)\eta^{-P},\qquad\gamma=e^{-A}.
\end{equation}
For two manifolds satisfying \eqref{data-w}, the quadratic forms
$\|W_i f\|_2^2$ differ by at most $C\delta\|f\|_2^2$ by \eqref{blago}.
The space $\mathcal S_\alpha$ and $\ell$ are the same. Testing each
minimum with the other minimizer and using
$\gamma\|f_{\gamma,i}\|_2^2\le\vol(M_i)$ gives
\[
 |\vol(G_1)-\vol(G_2)|\le C(\eta+\delta e^A)\le C\eta
 \quad\text{if}\quad \delta\le e^{-2A}.
\]
Thus we can use $V_\gamma(G_1)$ for both manifolds in the construction
of Section~\ref{dist-rec}. Taking $\eta=\eps^{b_*}$ and
$\eps=(2(C_w+2)/|\log\delta|)^{1/(b_*P)}$ in \eqref{metric-comparison}
proves the upper estimate of Theorem~\ref{optimal} for the wave data.

\subsection{Reconstruction from heat kernel data}\label{heat-upper}
For exact data one can first determine the interior spectral data and
then the interior distance functions, see \cite[Lemmas~5.1 and~5.3]{HL}.
For the stability estimate we approximate the quadratic form in
Oksanen's minimization problem \cite[Section~2]{Oks} directly from
the heat data. To this end we average the waves in \eqref{oks-min}
in time. We need an
approximation error smaller than the regularization parameter
$\gamma=e^{-A}$. The point of the averaging is that its order can be
chosen after $\gamma$ is fixed.

Let $k$ be a positive integer and denote
\begin{equation}\label{heat-filter}
 f_{\eta,k}(\xi)=\sinc(\eta\xi/k)^k,\qquad
 F_k=f_{\eta,k}(\sqrt H),\qquad \sinc s=\frac{\sin s}{s},\quad \sinc 0=1 .
\end{equation}
Let $\rho$ be the convolution of $k$ copies of the uniform probability
measure on $[-\eta/k,\eta/k]$. Then $F_k=\int C(s)\dd\rho(s)$ and
$\supp\rho\subset[-\eta,\eta]$. Hence $F_kWf$ vanishes outside
$\overline{G^+}$, $G^+=M_\alpha(\eta)$, and
$\langle F_kWf,\one_{G^+}\rangle=\ell(f)$. Write $V_{\gamma,k}(G)$
for \eqref{oks-min} with $W$ replaced by $F_kW$. We have
\begin{equation}\label{heat-min}
 V_\gamma(G)\le V_{\gamma,k}(G)\le\vol(G^+).
\end{equation}
The first inequality follows from $\|F_k\|\le1$ and the second by
completing the square. By \eqref{domain-shell}, Lemma~\ref{wave-cost}
and \eqref{gamma}, we obtain
$|V_{\gamma,k}(G)-\vol(G)|\le C\eta$ uniformly in $k$.

Denote by $E_U$ extension by zero from $U$ to $M$. We have
\[
 Wf=\int_0^D S(D-t)E_U f(t)\dd t,\qquad
 S(t)=\int_0^t C(u)\dd u .
\]
Thus the product formula for two cosines gives
the following integral kernel in the time variables for $W^*F_k^2W$,
\[
 \frac12\int_0^{D-t}\int_0^{D-s}
       \big(K_k(u-v)+K_k(u+v)\big)\dd v\dd u ,
 \qquad K_k(\tau)=E_U^*F_k^2 C(\tau)E_U .
\]
Here we extend the input by zero and restrict the output to $\Sigma_\alpha$.
It therefore suffices to approximate $K_k(\tau)$ for $|\tau|\le2D$.

\begin{lemma}\label{ev-polynomials}
Let $0<\eta\le1$, $A\ge1$, $k=\lceil 4A\rceil$ and
\[
 L_\eta=\frac{4k^2}{\eta^2\log(4/3)}.
\]
For every $|\tau|\le 2D$ there is a real polynomial $p_\tau(y)=\sum_{j=1}^d c_j y^j$ such that
\begin{align}
 &\sup_{\xi\ge0}\left|f_{\eta,k}(\xi)^2\cos(\tau\xi)
             -p_\tau(e^{-\xi^2/L_\eta})\right|\le C e^{-2A},\label{ev-appr}\\
 &d\le CA/\eta,\qquad \sum_{j=1}^d|c_j|\le e^{CA/\eta}.\label{ev-coeff}
\end{align}
The constants depend only on $D$.
\end{lemma}

\begin{proof}
Put $y=e^{-\xi^2/L_\eta}$ and $g(y)=f_{\eta,k}(\xi)^2\cos(\tau\xi)$, with $g(0)=0$. If $0<y\le 3/4$, then $\xi\ge2k/\eta$, so that
\begin{equation}\label{ev-tail}
 |g(y)|\le 4^{-k}.
\end{equation}
On the complex disk $|1-y|<1$ we have the holomorphic extension
\[
 g(y)=\int\cos\big((\tau+s)\sqrt{-L_\eta\log y}\big)\dd(\rho*\rho)(s).
\]
Indeed the cosine is even, and we take the branch of the logarithm vanishing at $1$. On $|1-y|\le7/8$ the absolute value is bounded by $e^{C\sqrt{L_\eta}}$ since $|s|\le2\eta$. The Taylor polynomial $q_m$ at $1$ of degree $m$ therefore satisfies
\[
 \sup_{1/4\le y\le1}|g(y)-q_m(y)|
 \le 7 e^{C\sqrt{L_\eta}}(6/7)^{m+1}\le e^{-2A}
\]
for $m=\lceil C_1(\sqrt{L_\eta}+A)\rceil$ with $C_1$ sufficiently large. Write $|q|_1$ for the sum of absolute values of the coefficients in powers of $y$. Cauchy's estimates and $|(1-y)^j|_1=2^j$ give $|q_m|_1\le e^{C_2m}$.

To control $q_m$ near zero put
\[
 B_l(y)=\sum_{j=l}^{2l}\binom{2l}j y^j(1-y)^{2l-j}.
\]
We have $0\le B_l\le1$ on $[0,1]$, $B_l(0)=0$ and $|B_l|_1\le 3^{2l}$. Moreover,
\[
 \sup_{[0,1/4]} B_l\le(3/4)^l,\qquad
 \sup_{[3/4,1]} (1-B_l)\le(3/4)^l.
\]
For the first bound, $y^j(1-y)^{2l-j}\le[y(1-y)]^l$ for $j\ge l$ on this interval. The second follows by applying the same argument to the complementary sum.

Take $l=\lceil C_3(m+A)\rceil$ so that $(3/4)^l e^{C_2m}\le e^{-2A}$. Set $p_\tau=B_l q_m$. On $[0,1/4]$ both $g$ and $p_\tau$ are bounded in absolute value by $e^{-2A}$. On $[1/4,3/4]$ use \eqref{ev-tail} and the Taylor error, and on $[3/4,1]$ use the Taylor error and the estimate for $1-B_l$. This proves \eqref{ev-appr}. Since $m+2l\le CA/\eta$ and $|p_\tau|_1\le |B_l|_1|q_m|_1$, \eqref{ev-coeff} follows.
\end{proof}

Take $A$ as in \eqref{gamma}, $k=\lceil4A\rceil$ and $L_\eta$ as in
Lemma~\ref{ev-polynomials}. By \eqref{ev-appr} and the spectral theorem,
\[
 \left\|K_k(\tau)-\sum_{j=1}^d c_j E_U^*e^{-(j/L_\eta)H} E_U\right\|
 \le Ce^{-2A}.
\]
The coefficients and times are the same on the two manifolds.
By \eqref{data-h} the restricted heat operators at each time differ
in norm by at most $\vol(U)\delta$. Thus
\[
 \sup_{|\tau|\le 2D}\|K_{k,1}(\tau)-K_{k,2}(\tau)\|
 \le C\big(e^{-2A}+e^{CA/\eta}\delta\big).
\]
Integration in time gives the same bound, up to a uniform factor,
for the difference of the two operators $W_i^*F_{k,i}^2 W_i$.
By completing the square with $\one_{G_i^+}$, the squared norm
of each minimizer is at most $\vol(G_i^+)/\gamma$.
Comparing the minima as in Section~\ref{wave-upper} and using
\eqref{heat-min} gives
\[
 |\vol(G_1)-\vol(G_2)|\le
 C\eta+Ce^A\big(e^{-2A}+e^{CA/\eta}\delta\big)\le C'\eta
 \quad\text{if}\quad \delta\le e^{-C_*\eta^{-P-1}}
\]
for a sufficiently large $C_*$. Taking $\eta=\eps^{b_*}$ and
$\eps=(2C_*/|\log\delta|)^{1/(b_*(P+1))}$ in
\eqref{metric-comparison} proves the assertion for the heat kernel.

\begin{remark}\label{few-times}
The polynomial $p_\tau$ in Lemma~\ref{ev-polynomials} is divisible by
$y^l$, and $m,l$ in the proof are independent of $\tau$ and $\alpha$.
Thus we only use the measurements at times $j/L_\eta$ for $l\le j\le 2l+m$.
Since $l\asymp m\asymp A/\eta$ and $L_\eta\asymp(A/\eta)^2$, these are at
most $C|\log\delta|$ times in $[c/|\log\delta|,C/|\log\delta|]$.
\end{remark}

\section{Comparison of distances under small perturbations of the metric}\label{sec:geometry}

We now turn to the proof of Theorem~\ref{instability}. The examples
will be small perturbations of a fixed metric $G$ on a torus, supported
away from the given open set. In particular, the identity map gives
the upper bound in \eqref{lower-dist}. For the lower bound we have to
consider arbitrary correspondences. We first show that, up to an
isometry of $G$, the displacement of a comparison map is bounded
by a constant times the perturbations of the metric. We then compute its
contribution to the first variation of squared distances.

\begin{lemma}\label{lem:rigidity}
Let $(M,G)$ be a closed connected smooth Riemannian manifold. There
exist $C,e_0>0$ depending on $(M,G)$ such that for any $e$-isometry
$f:M\to M$, $0<e<e_0$, there is an isometry $I$ of $(M,G)$ satisfying
\[
 \sup_{p\in M}d_G(f(p),I(p))\le Ce.
\]
\end{lemma}
\begin{proof}
If the assertion fails, take $e_j\to0$ and let $\sigma_j$ be the uniform distance
from $f_j$ to the isometry group with $e_j/\sigma_j\to0$. Compactness using finite
nets and a diagonal subsequence gives a limiting isometry. Indeed, it
suffices to obtain convergence on a countable dense subset. The distortion
bound implies uniform convergence on $M$, and the density of the images
implies surjectivity of the limit. In particular $\sigma_j\to0$.
Compose on the target by the inverse of a closest isometry, which exists by
compactness of the isometry group. The rescaled displacements
$X_j(p)=\exp_p^{-1}(f_j(p))/\sigma_j$ have supremum norm one. For nearby $p,q$
below a fixed normal radius, Taylor expansion of the smooth squared distance gives
uniformly
\[
 D_1 d_G^2(p,q)X_j(p)+D_2d_G^2(p,q)X_j(q)
      =O(e_j/\sigma_j+\sigma_j).
\]
On each of finitely many small balls fix $n$ nearby landmarks $q$ so that the
first differentials form a coframe throughout the ball. We can take
$q_\nu=\exp_{p_0}(\rho e_\nu)$, $1\le\nu\le n$, for a fixed sufficiently
small $\rho>0$ and an orthonormal basis $(e_\nu)$ at the center $p_0$,
since the first gradients at $p_0$ are $-2\rho e_\nu$. Pass to a subsequence on which the vectors at
all landmarks converge. Solving these linear systems gives uniform convergence to
a smooth field $X$. Write $\Phi_t$ for its flow. Applying the limiting
identity at $\Phi_t(p),\Phi_t(q)$ gives
\[
 \frac{d}{dt}d_G^2\big(\Phi_t(p),\Phi_t(q)\big)=0
\]
whenever the two points are sufficiently close. Hence $\Phi_t$ preserves
the metric. But $\Phi_{\sigma_j}(p)=\exp_p(\sigma_j X(p)+O(\sigma_j^2))$
uniformly in $p$, so that the distance of $f_j$ from this isometry is
$o(\sigma_j)$, a contradiction.
\end{proof}

Suppose $g_\pm=G+O(a)$ uniformly on a fixed closed manifold $M$,
$a=a_N\to0$, and $\GH((M,g_+),(M,g_-))=o(a)$. Choose Borel
maps $f_N:(M,g_+)\to(M,g_-)$ with distortion $o(a)$
and $o(a)$-dense image. For example, choose images of a finite
$o(a)$-net from a correspondence of distortion $o(a)$, then extend by
a nearest-net map with a fixed rule at ties. The distortion and density
errors for $G$ are $O(a)$. By Lemma~\ref{lem:rigidity}, in local affine
coordinates on a flat band we can write
\[
 f_N(p)=I_N(p+u_N(p)),\qquad I_N\in\operatorname{Isom}(G),
 \qquad \sup |u_N|\le C a .
\]
Here we only need affine coordinates on the source, after composing
with $I_N^{-1}$.

\begin{lemma}[Comparison on a flat band]\label{lem:segments}
Suppose on this band that $g_+=G+aH_++O(a^2)$ and
$I_N^*g_-=G+aH_-+O(a^2)$ in $C^0$, with
$\|H_\pm\|_\infty\le C$, $\|\partial H_\pm\|_\infty\le CN$
and both metrics having first derivatives bounded by $CaN$.
For $p$ in a fixed compact subset of the band and $w$ sufficiently
short in the affine coordinates,
\begin{equation}\label{nc:dist-expansion}
\begin{split}
 a\int_0^1 (H_+-H_-)(p+tw)[w,w]\,dt
   &=2\langle w,u_N(p+w)-u_N(p)\rangle_G\\
   &\quad+O(a^2 N^2)+o(a).
\end{split}
\end{equation}
The constants are uniform for these segments.
\end{lemma}
\begin{proof}
The integral in \eqref{nc:dist-expansion} comes from the first
variation of squared distance with fixed endpoints, cf.\
\cite[Section~3.1, (3.1.4)]{Sh}. We also need the contribution of
the moving endpoints and an error bound uniform in $N$.

Use short affine lifts in which the minimizing geodesics stay in
the flat band by uniform metric equivalence. For either metric, the
constant-speed geodesic on $[0,1]$ between fixed endpoints differs
from its chord by $O(aN)$ in $C^1$, by the geodesic equation and the
bound on the Christoffel symbols. In fact, if we write the geodesic
as $p+tw+\xi(t)$, then $\xi(0)=\xi(1)=0$, $|\xi''|\le CaN$, and
\[
 \int_0^1 |w+\xi'|_G^2\,dt=|w|_G^2+\int_0^1|\xi'|_G^2\,dt
 =|w|_G^2+O(a^2N^2).
\]
Replacing the geodesic by the chord in the $aH_\pm$ part of the energy
costs at most $Ca(\|\xi'\|_\infty+N\|\xi\|_\infty)\le Ca^2N^2$.
On the target, moving the chord endpoints by $O(a)$ changes the
perturbation energy by $O(a^2(1+N))$. In the constant metric energy
this displacement contributes the displayed linear term and $O(a^2)$.
The squared distances differ by $o(a)$ by the distortion assumption.
\end{proof}
For $a=N^{-6}$ the remainder in \eqref{nc:dist-expansion} is $o(a)$.
In dimension two we eliminate the linear term by taking three
segments and a Fourier coefficient in one variable. In dimension
four it suffices to integrate in the two extra variables. Neither
argument requires regularity of $u_N$.

\section{The examples in dimensions two and three}\label{sec:low}

We first prove the assertions of Theorem~\ref{instability} concerning
the metric and the spectral data in dimensions two and three. We use
the local estimate of Lemma~\ref{low:local}, whose proof is given in
Section~\ref{sec:local}. The estimate applies also to the isospectral
examples in Section~\ref{sec:high}.

\subsection{Two oscillations on a conformal torus}
Use coordinates $x\in\R/24\Z$, $y\in\R/2\pi\Z$. Fix
$r=10^{-3}$, $I=(5,7)$ and $I'=(-8,-6)$. Choose $r\le R(x)\le1$ smooth, equal to
one near $\overline I\cup\overline I'$ and with minimum set exactly
$[-3,3]\cup[8,10]$. Since the two intervals have different lengths and
their centers are not antipodal, no nonidentity translation or reflection
preserves $R$. Take nonnegative, nonzero Gevrey
functions $\chi_1,\chi_2$ of order two compactly supported in $I',I$,
respectively. For background on Gevrey classes see
\cite[Section~2.6]{KRS}. For example, on a smaller interval $(x_0,x_1)$ take
$\exp(-1/(x-x_0)-1/(x_1-x))$, extended by zero. The bound
$\|\chi_i^{(j)}\|_\infty\le C^{j+1}(j!)^2$ follows by applying
Cauchy's estimate on the complex disk of radius half the distance
$d$ to the nearer endpoint and using $d^{-j}e^{-c/d}\le C^{j+1}j!$.

In the rest of the proof of Theorem~\ref{instability} we use $K$ for
the frequency cutoff, independent of the curvature bound in \eqref{class}.
Set
\[
 a=N^{-6},\qquad \alpha=1/\sqrt3,\qquad K=\exp(N^{1/5}),\qquad
 \Theta=N(y+\alpha x).
\]
We use the indicated lifts of $x$ on the supports. Write $\smallerr$ for a bound
$C_B K^{-B}$ for every fixed $B>0$. It absorbs any fixed power of $K$ multiplying
$\exp(-N^{21/100})$.

For $0\le s\le\pi$ define
\begin{align}
 \rho_{s,t}&=R^2+a\chi_1\cos\Theta+a\chi_2\cos(\Theta+s)+p_t,\label{eq:rho}\\
 g_{s,t}&=\rho_{s,t}(dx^2+dy^2),\qquad H_{s,t}=\rho_{s,t}^{-1}(-\partial_x^2-\partial_y^2).
 \nonumber
\end{align}
The common real perturbation $p_t$ will be supported in $3/4<|x|<5/4$, with
integral zero and $C^6$ norm at most $K^{-1000}$. Take
\[
 U=(-1/4,1/4)\times\T_y,\qquad
 U_* =(-1/2,1/2)\times\T_y.
\]
We use the same symbols for their products with the whole extra circle in
dimension three. We will choose $t=t(N)$ below, so that $p_t$ is the
function denoted by $p_N$ in \eqref{surface}. Take $g_N^+=g_{0,t}$
and $g_N^-=g_{\pi,t}$.

The area equals that of $g_0=R^2(dx^2+dy^2)$ since the oscillations
have zero integral in $y$ and $\int p_t=0$. All metrics agree with
$g_0$ on $U_*$ and converge to $g_0$ in $C^5$ since $aN^5=N^{-1}$.
Even the ambient distances on $U$ agree. In fact, for two points
of $U$ let $\Delta y\le\pi$ denote their angular distance.
A path reaching $|x|=3/4$ has total variation in $x$ at least one.
Since the metric is bounded below by
$(1-o(1))r^2(dx^2+dy^2)$, its length is at least
$(1-o(1))r\sqrt{1+\Delta y^2}$, by the triangle inequality for the
integral of $(|\dot x|,|\dot y|)$. The straight segment in the
strip has length at most $r\sqrt{1/4+\Delta y^2}$.

\subsection{Changing the phase of a single oscillation}\label{sec:phase}

We fix $t$ for the moment and write $\rho_s=\rho_{s,t}$ and
$H_s=H_{s,t}$. For a real spectral parameter $z$ put
$P_s(z)=-\partial_x^2-\partial_y^2-z\rho_s$. A dot denotes the
$s$ derivative. We first construct a correction supported away from
$U_*$.

\begin{lemma}\label{lem:correction}
Let $0\le z=k^2\le K^2$. Suppose $P_s(z)u=0$ on $2<x<10$, and $\|u\|_{H^1}$ there
is bounded by a fixed power of $K$. There exists $w$, supported in $2<x<10$, with
$H^2$ norm bounded by a fixed power of $K$, such that
\begin{equation}\label{eq:correct}
 \|P_s(z)w-z\dot\rho_s u\|_2=\smallerr .
\end{equation}
Here $\dot\rho_s u$ is extended by zero to the torus. All estimates
are uniform in $s$ and in $p_t$ satisfying the above assumptions.
\end{lemma}

\begin{proof}
In this strip $\dot\rho_s=N^{-1}\partial_y\rho_s$. Hence $P_s(z)(N^{-1}\partial_y
u)=z\dot\rho_s u$. As explained following \eqref{generator}, the problem is to
cut off this derivative without introducing a large error. Choose $\zeta(x)$ supported in $(2,10)$, equal to one near $[3,8]$,
with transitions compactly contained in $(2,3)$ and $(8,10)$. There the equation
for the coefficient $u_j$ of $(2\pi)^{-1/2}e^{\iu jy}$ is
\[
 u_j''=(j^2-r^2 k^2)u_j .
\]
For $k\ge N$ we retain the indices $|j|\le k/20$, which we call
\emph{visible}. For $k<N$, in each residue class modulo $N$ we retain
one index of smallest absolute value, choosing either one in case of
equality. In both cases each discarded index satisfies
\[
 j^2-r^2k^2\ge c\big(j^2+\max(k,N)^2\big).
\]
On the transitions the discarded coefficients, including their first $x$
derivatives and multiplied by any fixed power of $1+|j|$, are $\smallerr$ in
$\ell^2 L^2$. Indeed the two exponentials solving the ODE decay from the two ends
of a slightly larger closed interval. Their coefficients are controlled by the
local $L^2$ norm up to a polynomial in the decay rate. More precisely, on
an interval $[x_1,x_2]$ of fixed length $d_0$ put $\nu=\sqrt{j^2-r^2k^2}$.
The Gram matrix of $e^{-\nu(x-x_1)}$ and $e^{-\nu(x_2-x)}$ has diagonal
entries $(1-e^{-2\nu d_0})/(2\nu)$ and off-diagonal entries $d_0 e^{-\nu d_0}$.
Thus at distance at least $d_1>0$ from the endpoints,
\[
 |u_j|+\nu^{-1}|u_j'|\le C\sqrt{\nu}\,e^{-\nu d_1}
                    \|u_j\|_{L^2([x_1,x_2])}.
\]
Summing the squares gives the assertion.

On $2<x<10$ write $u^{(b)}$ for the sum of the Fourier modes of $u$
in a residue class $b$ modulo $N$. Since $\rho_s$ has only the Fourier
frequencies $0,\pm N$ there, we have $P_s(z)u^{(b)}=0$ on this strip.
The function $p_t$ can couple different residue classes elsewhere. For $k<N$ use
$v_{\ell}=u^{(b)}$ for the retained $\ell$ in that residue. For $k\ge N$ and each
visible $\ell$, apply Lemma~\ref{low:local} of Section~\ref{sec:local} on $I$ to
the corresponding residue, after division by a polynomial bound on its norm and
rescaling back. In that lemma take
$\gamma=0$, $\kappa=k$, $\epsilon=a$, $F_0=0$, $F_1=-\chi_2$,
and $\varphi=s$. The condition $|\ell|\le k/20$ implies
$|\ell|\le\kappa/\sqrt{399}$. It gives a local approximate solution $v_\ell$ of
polynomial norm with residual $\smallerr$ and equal on both end collars to the
projection of $u$ onto a set $S_\ell$ containing $\ell$ and at most two nonvisible
indices. Extend by precisely this projection throughout the strip outside $I$.
This extension solves the equation there because outside $I$ the coefficients in
this strip depend only on $x$.

In both cases put
\[
 w=\frac{\zeta}{N}\left(\partial_y u-\sum_\ell \iu\ell v_\ell\right).
\]
We have the identity
\[
 P_s(z)w-z\dot\rho_s u =
 -\frac{\zeta}{N}\sum_\ell\iu\ell P_s(z)v_\ell
 +\frac{[P_s(z),\zeta]}{N}\Big(\partial_y u-\sum_\ell\iu\ell v_\ell\Big),
\]
since $\zeta=1$ on the support of $\dot\rho_s$.
On the support of $\zeta'$ the coefficient at each visible or retained
index cancels exactly, and all others in the expression are exponentially small as just shown,
including their first axial derivatives. The sum has at most $C K$ terms and
$|\ell|\le K$. Thus applying
$[P_s(z),\zeta]=-2\zeta'\partial_x-\zeta''$ to the expression in
parentheses gives an $L^2$ error of order $\smallerr$. The first
sum has the same bound by construction. This proves \eqref{eq:correct}.
The formula for $w$ gives a polynomial $L^2$ bound. Extend it by
zero to the torus. Flat elliptic regularity gives
$\|w\|_{H^2}\le C(\|P_s(z)w\|_2+(1+K^2)\|w\|_2)$, proving the stated
norm bound.
\end{proof}

\begin{proposition}\label{pr:motion}
For ordered surface eigenvalues with $\lambda_j(0)\le K^2/2$ one has, uniformly for $0\le s\le\pi$,
\begin{equation}\label{eq:ev}
 |\lambda_j(s)-\lambda_j(0)|=\smallerr.
\end{equation}
Let $E$ denote extension by zero from $L^2(U_*,r^2\,dx\,dy)$ to
$L^2(\T^2,\rho_s\,dx\,dy)$. For each real $0\le z\le K^2$ whose
distance to the spectrum is at least $K^{-B}$ throughout the path for some fixed
$B$,
\begin{equation}\label{eq:res}
 \|E^*(H_\pi-z)^{-1}E-E^*(H_0-z)^{-1}E\|=\smallerr .
\end{equation}
Here $H_0$ denotes the operator at phase zero for the current $N,t$.
\end{proposition}
\begin{proof}
For any normalized eigenfunction $u$ at $z=\lambda\le K^2$ the $H^1$ norm is at
most $C K$. Pair \eqref{eq:correct} with $u$ in coordinate measure.
Self-adjointness of $P_s(\lambda)$ gives
\[
 \left|\lambda\int\dot\rho_s |u|^2\,dx\,dy\right|=\smallerr .
\]
This holds for every vector of norm one in the eigenspace. The min--max principle
applied to the fixed Dirichlet integral and varying mass shows that each ordered
eigenvalue is Lipschitz in $s$, and changes at most by a relative $O(a)$
throughout the path. At a differentiability point its derivative is
$-\lambda\int\dot\rho_s |u|^2$ for some unit vector in the eigenspace. Indeed take
unit eigenfunctions for $\lambda_j(s+h)$ and pass to a subsequence
converging weakly in $H^1$ and strongly in $L^2$ to $u$ by the energy bound.
Passing to the limit in the weak equation gives $H_su=\lambda_j(s)u$. Test their equations against $u$, subtract the
equation at $s$ and divide by $h$. More explicitly, denoting these
eigenfunctions by $u_h$, we have
\[
 \frac{\lambda_j(s+h)-\lambda_j(s)}{h}\int \rho_s u_h\bar u
 =-\lambda_j(s+h)\int\frac{\rho_{s+h}-\rho_s}{h}u_h\bar u.
\]
The integral on the left tends to one. This proves the formula even
at a differentiability point with multiplicity. Integration proves \eqref{eq:ev}.

For \eqref{eq:res} let $u_s=(H_s-z)^{-1}Ef$ for $\|f\|_{L^2(U_*)}=1$. Then
$P_s(z)u_s=\rho_s Ef$ with right side independent of $s$. The resolvent bound and
energy identity give polynomial control of $\|u_s\|_{H^1}$. Differentiation of
this invertible equation gives
\[
 P_s(z)\dot u_s=z\dot\rho_s u_s .
\]
Since $P_s(z)=\rho_s(H_s-z)$, we have
$P_s(z)^{-1}=(H_s-z)^{-1}\rho_s^{-1}$ and the weighted and coordinate
$L^2$ norms are uniformly equivalent. Subtract \eqref{eq:correct}, use the
polynomial resolvent bound once more, and recall that $w$ vanishes on $U_*$. Thus
$\|\dot u_s\|_{L^2(U_*)}=\smallerr$. Integrating proves the assertion.
\end{proof}

\subsection{Variation of nearly equal eigenvalues}\label{sec:ties}

Proposition~\ref{pr:motion} controls the restricted resolvent only
away from the spectrum. In order to recover a single eigenfunction
from this estimate, we will need to separate its eigenvalue from the
others. We choose $p_t$ so that whenever two eigenvalues are too close
to be separated, both eigenfunctions are small on $U_*$.
A related observation of Dietlein and Elgart
\cite[Lemma~3.1, (3.5)--(3.6)]{DE} is that if the width of an
isolated cluster of eigenvalues remains small compared with the
length of the parameter interval throughout a linear perturbation,
then the compression of the perturbation to the cluster is nearly
scalar. Here we average second differences
of sums of eigenvalues to choose one parameter for all the pairs
simultaneously. We shall use the same argument in Section~\ref{sec:high}.

\begin{lemma}\label{lem:variation}
Consider a finite collection of families of nonnegative self-adjoint
operators with compact resolvent, depending on
$t\in[-2\tau_0,2\tau_0]^d$, $0<\tau_0\le1$. For each family suppose
the Hilbert space and the form domain are fixed, and the quadratic
form $A(t)$ is twice continuously differentiable in each coordinate.
Write $\lambda_i(t)$ for the ordered eigenvalues of each family.
Let $L$ be a positive integer. Assume the following bound with a
common $P\ge1$. For any parameter $t$ and any orthonormal tuple
$(v_j)_{j=1}^i$, $i\le L$, in the span of the first $L$ eigenvectors
at $t$, the first and second derivatives in any one coordinate of
\[
 s\longmapsto \sum_{j=1}^i A(s)[v_j,v_j]
\]
have absolute value at most $P$ throughout the larger box. At a
multiple eigenvalue any ordered eigenbasis is allowed.

Let $M_0$ be the number of families times $dL$.
For any $0<h<\tau_0$ there is $t\in[-\tau_0,\tau_0]^d$ such that
for every family, every coordinate $q$, and any two members $u_i,u_j$
of an ordered orthonormal eigenbasis at $t$, with $i<j\le L$,
\begin{equation}\label{eq:fdlow}
 \max\{2|V_{ij}|,|V_{ii}-V_{jj}|\}
 \le C M_0 P h/\tau_0+(\lambda_j-\lambda_i)/h,\qquad
 V_{ab}=(\partial_{t_q} A)(t)[u_a,u_b].
\end{equation}
\end{lemma}

\begin{proof}
Put $F_i(t)=\sum_{j=1}^i\lambda_j(t)$. By the Ky Fan variational
principle for sums of eigenvalues (see \cite[Theorem~1]{Fan} for the
finite-dimensional case),
$F_i(t)$ is the minimum of the form trace over all orthonormal
$i$-tuples in the form domain. Using minimizing tuples at the two
parameters in turn, we see that $F_i$ is $P$-Lipschitz in each coordinate.
For the $q$-th coordinate vector $e_q$ put
\[
 D_{i,q}(t)=2F_i(t)-F_i(t+he_q)-F_i(t-he_q)+Ph^2 .
\]
Using a minimizing tuple at $t$ for both comparisons gives $D_{i,q}\ge0$.
Its average over the smaller box is bounded by $CPh^2/\tau_0$.
Indeed, writing $F$ for the restriction of $F_i$ to a coordinate
line, the integral of the first three terms on that line equals
\[
 \int_0^h\!\big(F(-\tau_0+s)-F(-\tau_0-h+s)
             + F(\tau_0-s)-F(\tau_0+h-s)\big)\,ds,
\]
which is bounded in absolute value by $2Ph^2$.
The sum of all the $D_{i,q}$ over the families, indices and
coordinates is at most its average at some $t$. At this same $t$
we therefore have $D_{i,q}(t)\le C M_0 P h^2/\tau_0$ for every term.

Fix this $t$. In the trial tuples for $F_i(t\pm he_q)$ replace
$u_i$ by $(u_i\mp \sigma u_j)/\sqrt2$, respectively, where
$|\sigma|=1$ is chosen so that the mixed term in the first
variation has real part $|V_{ij}|$ before applying the sign.
For real eigenfunctions it suffices to take $\sigma=\pm1$.
Adding the two Taylor expansions gives
\[
 F_i(t+he_q)+F_i(t-he_q)
 \le 2F_i(t)+\lambda_j-\lambda_i-2h|V_{ij}|+Ph^2 .
\]
Alternatively, replace $u_i$ by $u_j$ in just one of the two tuples,
choosing the sign so that the first order term in the sum is
$-h|V_{ii}-V_{jj}|$. These two inequalities give \eqref{eq:fdlow}.
The argument applies also when $\lambda_i=\lambda_j$.
\end{proof}

We will also use the following elementary estimate for the Fourier
coefficients of the eigenfunctions in both constructions.

\begin{lemma}\label{lem:between}
Let $J_L,J_*,J_R$ be three disjoint open subintervals, in the indicated
order, of a fixed bounded interval $J$. For $-f''+\nu f=g$ in $J$,
where $\nu\in\R$ and $g\in L^2(J)$, we have
\begin{equation}\label{nc:between}
 \|f\|_{L^2(J_*)}\le C\big(\|f\|_{L^2(J_L\cup J_R)}+\|g\|_{L^2(J)}\big),
\end{equation}
where $C$ depends only on the intervals.
\end{lemma}
\begin{proof}
For $\nu\ge0$, choose one point in each of $J_L,J_R$ where the
absolute value of $f$ is bounded by $C\|f\|_{L^2(J_L\cup J_R)}$.
Between these points the solution of the homogeneous Dirichlet
problem with the given endpoint values is bounded by their sum.
The Dirichlet Green kernel is bounded by the kernel for $\nu=0$,
by comparison. This proves \eqref{nc:between} in this case.
For $\nu=-\mu^2<0$ subtract the solution with zero initial data
at the left endpoint of $J$, whose integral kernel is bounded by
$|\sin(\mu s)/\mu|\le |s|$. The remaining homogeneous function on
$J$ is controlled in $L^2$ by its norm on $J_L$. Indeed, for
$\mu\ge1$ the Gram matrix of $\cos(\mu x),\sin(\mu x)$ on $J_L$
has uniformly positive minimum eigenvalue by continuity and its
limit at infinity. For $0\le\mu\le1$ use $\cos(\mu x),\sin(\mu x)/\mu$,
with second function $x$ at zero, and compactness.
\end{proof}

\subsection{A common perturbation of the two metrics}

We now choose the common perturbation $p_t$ in \eqref{eq:rho}.
The exponents below are chosen successively. We first localize
the metric variations on a scale much smaller than the reciprocal
of the $C^1$ bound on the eigenfunctions. We then choose the size
of the parameter box so that $p_t$ is small in $C^6$, and finally
choose $h$ so that the right hand side of \eqref{eq:fdlow} is small
for gaps at most $h^2$.

Let $F_l=[-1.1,-0.9]\times\T_y$ and $F_r=[0.9,1.1]\times\T_y$. Put
$d=K^{-400}$. Take a $d$-net on $F_l\cup F_r$ with at most $C K^{800}$ points. At
each point $q$ take a nonnegative smooth bump $\beta_q$ of coordinate integral
one, a translate and rescaling of a fixed smooth profile, supported in the disk of radius $d$ about $q$. Fix one of the bumps $\beta_*$ and set
\[
 b_q=\beta_q-\beta_*,\qquad p_t=\sum_q t_q b_q,\qquad
 |t_q|\le \tau_0=K^{-10000},\qquad h=K^{-40000}.
\]
Even on the doubled box, $p_t$ has integral zero and $C^6$ norm at most $C
K^{800}\tau_0 d^{-8}\le K^{-1000}$. Our use of differences of bumps keeps the volume
fixed.

\begin{lemma}\label{lem:ties}
There exists a parameter $t$ in this box such that the following holds
at both $s=0$ and $s=\pi$. If $i\ne j$ and $\lambda_i,\lambda_j\le K^2$
with
$|\lambda_i-\lambda_j|\le h^2$, then their real orthonormal eigenfunctions satisfy
\[
 \|u_i\|_{L^2(U_*)}+\|u_j\|_{L^2(U_*)}\le K^{-150}.
\]
The assertion holds in any ordered real orthonormal eigenbasis.
\end{lemma}
\begin{proof}
Fix $s=0$ or $\pi$ and write $\rho=\rho_{s,t}$. Under the unitary
map $u\mapsto v=\rho^{1/2}u$ to the fixed space $L^2(\T^2,dx\,dy)$,
the operator and its quadratic form become
\[
 A_t=\rho^{-1/2}(-\Delta_{\rm flat})\rho^{-1/2},\qquad
 A_t[v,v]=\int|\nabla(\rho^{-1/2}v)|^2\,dx\,dy .
\]
Write $v_i=\rho^{1/2}u_i$. Comparison with the flat Laplacian shows that
the number of eigenvalues up to $K^2$, counted with multiplicity,
is bounded by $L=\lceil C_0K^2\rceil$ with $C_0$ uniform, and $\lambda_L\le
CK^2$. For any orthonormal tuple of at most $L$ vectors from the span of the first
$L$ at a base point, the sum of squared $H^1$ norms is $\le CK^4$. At any
parameter of the doubled box the first and second derivatives in one coordinate of
the trace of the form on this fixed tuple are bounded by $P=K^{3000}$. Indeed
$\|b_q\|_{C^1}\le C K^{1200}$, and the differentiated forms are bounded by $C
K^{2400}$ times the squared $H^1$ norm.

Apply Lemma~\ref{lem:variation} to the two families corresponding to
$s=0,\pi$. We have $M_0\le CK^{802}$ and $P=K^{3000}$. Hence
at the common parameter $t$, for any pair as in the statement
and in every coordinate direction, we obtain
\[
  \max\{2|V_{ij}|,|V_{ii}-V_{jj}|\}
  \le CK^{3802} h/\tau_0+h\le K^{-25000}.
\]
Here $V_{ab}$ is the derivative of the form evaluated on the fixed
vectors $v_a,v_b$. Differentiating $\rho^{-1/2}$ at the base point
gives $-b_q\rho^{-3/2}/2$. By the eigenfunction equations,
\begin{align*}
 V_{ab}&=-\frac12\int\big(
       \nabla(b_q u_a/\rho)\cdot\nabla u_b+
       \nabla u_a\cdot\nabla(b_q u_b/\rho)\big)\,dx\,dy\\
       &=-\tfrac12(\lambda_a+\lambda_b)\int b_q u_a u_b\,dx\,dy .
\end{align*}
The constant mode cannot belong to this pair because the positive spectral gap is
uniform by min--max. Consequently, with $W=u_i+\iu u_j$,
\[
 \left|\int b_q W^2\,dx\,dy\right|\le K^{-20000}.
\]
In passing from the diagonal difference to this formula the error is bounded by $Ch^2\|b_q\|_\infty$.

The equation $-\Delta_{\rm flat}u=\lambda\rho u$ and uniform $C^2$ bounds on
$\rho$ give $\|u\|_{C^1}\le CK^4$ by two elliptic estimates and Sobolev embedding.
Averaging at radius $d$ and then using the net gives, for $c_*=\int\beta_*W^2$,
\[
 \sup_{F_l\cup F_r}|W^2-c_*|\le C K^8d+K^{-20000}\le K^{-380}.
\]
Each $W$ value is therefore within $K^{-190}$ of one of the two square roots of
$c_*$. If the disks overlap then $|W|\le 2K^{-190}$. Otherwise connectedness makes
$W$ within $K^{-190}$ of a single constant on each of the two strips. Let $c$ be the
corresponding real or imaginary part of this constant, and $u$ the
associated eigenfunction on one of the strips. Take a fixed nonnegative
nonzero smooth function $\xi$ compactly supported in its interior. Then
\[
 \lambda c\int \rho\xi
   = \int (u-c)(-\Delta_{\rm flat}\xi)-\lambda\int\rho(u-c)\xi .
\]
Using $\lambda\ge c_0>0$ and the uniform positive lower bound for
$\rho$ gives $|c|\le CK^{-190}$. This proves
smallness on both strips.

Finally for $|x|<1.2$ each axial coefficient satisfies
\[
 -f''+(j^2-r^2\lambda)f=g,\qquad g=\lambda(p_t u)_j .
\]
Apply Lemma~\ref{lem:between} with $J=(-1.2,1.2)$,
$J_*=(-1/2,1/2)$ and $J_L,J_R$ the interiors of the $x$-intervals
of $F_l,F_r$. Summing the squares and using Parseval's identity
gives
\[
 \|u\|_{L^2(U_*)}\le C\big(\|u\|_{L^2(F_l\cup F_r)}
                   +\lambda\|p_tu\|_{L^2}\big)
 \le C(K^{-190}+K^{-998}).
\]
This proves the lemma.
\end{proof}

\subsection{Comparison of the ordered eigenfunctions}\label{sec:matching}
Fix the parameter of Lemma~\ref{lem:ties}. We claim that we can choose
real orthonormal eigenbases so that, for all $i$ with
$\lambda_i(0)\le K^2/4$,
\begin{equation}\label{eq:matched}
 |\lambda_i(0)-\lambda_i(\pi)|=\smallerr,\qquad
 \|u_i(0)-u_i(\pi)\|_{C^2(U')}\le K^{-120},
 \qquad U'=(-0.4,0.4)\times\T_y .
\end{equation}
The first assertion is Proposition~\ref{pr:motion}. Put $g=h^2$.
If $|\lambda_j(0)-\lambda_i(0)|\le g/2$ for some $j\ne i$, then
$|\lambda_j(\pi)-\lambda_i(\pi)|\le g$ by \eqref{eq:ev}.
Hence Lemma~\ref{lem:ties} gives smallness of the observed eigenfunctions
at both endpoints. This includes any eigenvalue which is multiple
at either endpoint. Indeed, the relative form comparison gives
$\lambda_j(0)\le K^2/2$ for every $j$ which can enter the interval
of radius $g$ about $\lambda_i(s)$ for some $s$, and the error in
\eqref{eq:ev} is $o(g)$.

Otherwise the eigenvalue stays simple, with gap at least $g/3$ along
the entire path by \eqref{eq:ev}. Put $\tau=h^3$ and $z=\lambda_i(0)+\tau$. Its
spectral distance is at least $\tau/2$ throughout the path. On the observed space
$L^2(U_*)$, write $a_s=E^*u_i(s)$. By the spectral theorem at the two endpoints,
\[
 -\tau E^*(H_s-z)^{-1}E
   = a_s\otimes a_s + O(\tau/g)+\smallerr
\]
in operator norm. The coefficient on the indicated eigenspace differs from one by
$\smallerr$ and the remaining multipliers are bounded by $C\tau/g$. By \eqref{eq:res} the
two rank-one operators differ by $O(h)$. Choose the sign so that the inner
product of the two real vectors $a_0,a_\pi$ is nonnegative. Then
\[
 \|a_0-a_\pi\|^2 \le 2\|a_0\otimes a_0-a_\pi\otimes a_\pi\|
 \le Ch .
\]
Indeed, pairing the difference of the two operators applied to
$a_0+a_\pi$ with $a_0-a_\pi$ gives
$\frac12\big(\|a_0-a_\pi\|^2\|a_0+a_\pi\|^2+
(\|a_0\|^2-\|a_\pi\|^2)^2\big)$, and
$\|a_0+a_\pi\|\ge\|a_0-a_\pi\|$.

Thus in all cases the restriction difference $v=u_i(0)-u_i(\pi)$
has $L^2(U_*)$ norm bounded by $CK^{-150}$. In $U_*$ we have
\[
 (-\Delta_{\rm flat}-r^2\lambda_i(0))v
    =r^2(\lambda_i(0)-\lambda_i(\pi))u_i(\pi).
\]
Applying the interior $H^2$ estimate three times on nested strips
and using the eigenfunction equation for $u_i(\pi)$ yields
$\|v\|_{H^6(U')}\le C(1+K)^6\|v\|_{L^2(U_*)}+\smallerr$. Sobolev embedding
proves \eqref{eq:matched}. The choices at simple eigenvalues only
change signs. At a multiple eigenvalue any real orthonormal basis
works by Lemma~\ref{lem:ties}.

\subsection{The three-dimensional product}
Adjoin the circle $z\in\R/2\pi\Z$ with metric $\xi^{-1}dz^2$. It is
important to choose one $\xi\in[1,2]$ independent of $N$. The product
eigenvalues are $\lambda_i(s)+\xi m^2$, $m\in\Z$. For each $N$ exclude
those $\xi$ for which
\[
 |\lambda_i(0)-\lambda_j(0)+\xi(m^2-p^2)|\le K^{-20},\qquad m^2\ne p^2,
\]
among the $O(K^2)$ surface eigenvalues at most $K^2/4$ and
$|m|,|p|\le K$. There are at most $C K^6$ conditions, each excluding
an interval of length at most $2K^{-20}$. Since $\sum_N K^{-14}<\infty$,
the sum of the excluded lengths over all sufficiently large $N$ is
less than one. Choose a fixed remaining $\xi$. Then by \eqref{eq:ev}
two eigenvalues with $m^2\ne p^2$ in this range keep their relative
order. For $m^2=p^2$ use the ordering on the surface and a fixed real
trigonometric basis in a common order at ties.

In both dimensions the first $\lfloor K\rfloor$ eigenvalues are
bounded by $CK$ by comparison with the flat surface, using test
functions constant in the extra variable in dimension three. If a
product eigenvalue lies in this range at either endpoint, the
relative form comparison implies $\lambda_i(0)\le 2CK\le K^2/4$
and $|m|\le K$. Thus every index which can occur among the first
$\lfloor K\rfloor$ at either endpoint has been included in the
ordering argument.
Tensoring with the circle eigenfunctions, which have $C^2$ norms at most
$C(1+K)^2$ here, preserves \eqref{eq:matched} with $K^{-110}$ in place of
$K^{-120}$ for the first $\lfloor K\rfloor$ eigenfunctions. In particular
the extra circle and the metric on the observation set are fixed
throughout the sequence.

\subsection{Separation without a prescribed identification}\label{sec:gh}
Before or after adjoining the circle,
\begin{equation}\label{eq:gh}
 c a\le\GH((\T^n,g_{0,t}),(\T^n,g_{\pi,t}))\le C a .
\end{equation}
Here and below the notation for the two surface metrics includes the fixed product
factor when present. The upper bound follows from the identity. We give details of
the lower bound because a coordinate translation could remove either oscillation
separately.

\smallskip
\noindent\emph{The background group.}
Write $G=R^2(dx^2+dy^2)$, with the fixed circle factor in dimension three. On the
surface an isometry is conformal or anticonformal in the lifted plane. Its complex
derivative, after reflection if necessary, is bounded by the metric comparison,
hence constant. The area of a fundamental domain fixes the dilation to one. The
rectangular lattice with unequal periods forces diagonal signs since the $y$
direction is the unique shortest primitive direction up to sign. Asymmetry of $R$
fixes $x$. In dimension three the parallel fields are precisely those in the extra
direction, since the nonflat surface has no nonzero parallel field. Thus the
product splitting is preserved. Every background isometry acts on the surface as
\[
 (x,y)\mapsto(x,\sigma y+\beta),\qquad \sigma\in\{-1,1\}.
\]

If the lower bound in \eqref{eq:gh} fails along a subsequence,
use Section~\ref{sec:geometry} to write the comparison maps as
$I_N\circ(\mathrm{Id}+u_N)$, with $\sup|u_N|\le Ca$.

\smallskip
\noindent\emph{Cancellation of the displacement.}
Write $g_{0,t}=G+a H_+$ and $I_N^*g_{\pi,t}=G+a H_-$ on the two
flat bands. For $p$ in a compact inner band and short
$w=(w_x,w_y,0)$, Lemma~\ref{lem:segments} gives
\begin{equation}\label{eq:segments}
 a\int_0^1 (H_+-H_-)(p+tw)[w,w]\,dt
   =2\langle w,u_N(p+w)-u_N(p)\rangle_G+o(a).
\end{equation}
The error is uniform and we omit the last coordinate when $n=2$.

Choose $l>0$ small and set $w_j=(l,-\alpha l+2\pi j/N,0)$ for $j=-1,0,1$. Take the
Fourier coefficient of \eqref{eq:segments} at frequency $N$ in $y$, multiplying by
$e^{-\iu N\alpha x}$ as well. The coefficient of $u_N(p+w_j)$ is independent of $j$,
because all three $e^{\iu N(w_j)_y}$ agree. In fact, denoting
the Fourier coefficient with normalization $1/(2\pi)$ by a hat, we have
\[
 \widehat{u_N(\cdot+w_j)}(x,N,z)=
 e^{-\iu N\alpha l}\widehat{u_N}(x+l,N,z).
\]
Thus the second difference with weights $1,-2,1$ cancels the linear
term on the right, since $w_{-1}-2w_0+w_1=0$.

Write $\chi$ for the bump on this band. After division by $a$, the
corresponding expression for the plus metric, before taking the
second difference, is
\[
 \frac12 |w_j|^2\int_0^1\chi(x+tl)e^{2\pi\iu jt}\,dt .
\]
Since $w_j\to w_0$ as $N\to\infty$, the second difference tends to
\[
 |w_0|^2\int_0^1\chi(x+tl)(\cos(2\pi t)-1)\,dt .
\]
This is strictly negative for suitable interior $x$ and sufficiently small fixed
$l$. If $\sigma=-1$, the target coefficient is $O(1/N)$ before taking the
difference by integration in $t$, since its phase slope has modulus $2N\alpha
l+O(1)$. This is impossible. If $\sigma=1$, the target term is the plus term times
$e^{\iu N\beta}$ on $I'$ and $-e^{\iu N\beta}$ on $I$. Consequently both $e^{\iu N\beta}$
and $-e^{\iu N\beta}$ would converge to one. This contradiction proves \eqref{eq:gh}.

\begin{proposition}\label{low:conclusion}
For $n=2,3$ the above metrics $g_N^\pm$ satisfy (1) and (2) of
Theorem~\ref{instability}. There are real orthonormal eigenbases,
ordered by increasing eigenvalues with multiplicity, such that for
$K=\exp(N^{1/5})$ and $N$ sufficiently large,
\begin{equation}\label{low:spectral}
 |\lambda_j^+-\lambda_j^-|
 +\|\pv_j^+-\pv_j^-\|_{C^{0,1}(U)}\le K^{-90},
 \qquad 1\le j\le\lfloor K\rfloor.
\end{equation}
\end{proposition}
\begin{proof}
Property (1) follows from \eqref{eq:rho} and the choice of $p_t$,
and (2) is \eqref{eq:gh}. The estimate \eqref{low:spectral} follows
from \eqref{eq:matched} and the product construction, since on the
fixed flat strip the $C^1$ norm controls the Lipschitz norm.
In particular \eqref{data-sp} holds with $\delta=K^{-1}$.
\end{proof}

\section{Separation of angular frequencies}\label{sec:local}

We now prove the local estimate used in Sections~\ref{sec:low}
and~\ref{sec:high}. In both constructions, the equation in the
oscillatory strip couples the Fourier coefficient of index $\ell$
in the $y$ variable to the coefficients of indices $\ell\pm N$.
In particular, projecting a solution onto the $\ell$-th harmonic in
the strip need not give a good approximate solution. We prescribe the
projection only near the two ends of the strip. The point is to use
the \emph{same} projection at both ends, with an error in the equation
smaller than any fixed negative power of $\exp(N^{1/5})$.

Let $I$ be a fixed bounded open interval, $A\Subset I$ a fixed compact
set and $F_0,F_1$ real-valued smooth functions supported in $A$
satisfying
\[
 \|F_i^{(r)}\|_\infty\le C_0^{r+1}(r!)^2,\qquad r=0,1,\ldots,\quad i=0,1 .
\]
We allow the functions to depend on $N$ with $C_0$ independent of $N$.
We use the notation
\begin{equation}\label{low:operator}
 \begin{split}
 \mathcal L&=-\partial_x^2-\partial_y^2-\kappa^2
                      +\epsilon\kappa^2 F(x,\theta),\\
 F(x,\theta)&=F_0(x)+F_1(x)\cos\theta,\qquad
 \theta=N(y+\alpha x)+\varphi,\qquad \alpha=1/\sqrt3 .
 \end{split}
\end{equation}
For $\gamma,\varphi\in\R$ and $b\in\Z/N\Z$,
consider functions of the form
\begin{equation}\label{isolation:series}
 u(x,y)=(2\pi)^{-1/2}\sum_{j\in b+N\Z} u_j(x)e^{\iu\eta_j y},
 \qquad \eta_j=j+\gamma .
\end{equation}
Thus $u(x,y+2\pi)=e^{2\pi\iu\gamma}u(x,y)$. We take norms over
$I\times(0,2\pi)$ with respect to $dx\,dy$.

\begin{lemma}\label{low:local}
Let $N$ be a sufficiently large integer and suppose that
\[
 K=\exp(N^{1/5}),\qquad N\le k\le K,\qquad
 \sqrt{399/400}\,k\le\kappa\le k,\qquad 0\le\epsilon\le N^{-6}.
\]
Suppose $u$ is of the form \eqref{isolation:series} and satisfies
\[
 \mathcal L u=0\quad\text{on } I\times\R,\qquad
 \|u\|_{L^2}+k^{-1}\|u\|_{H^1}\le1 .
\]
For every $\ell\in b+N\Z$ with $|\eta_\ell|\le\kappa/\sqrt{399}$,
there exist $S\subset b+N\Z$ and a smooth function $w$ of the
form \eqref{isolation:series} such that
\begin{gather*}
 \ell\in S,\qquad \#S\le3,\qquad
 |\eta_j|\ge\kappa/2\quad\text{for }j\in S\setminus\{\ell\},\\
 \|w\|_{L^2}\le C,\qquad \|\mathcal L w\|_{L^2}\le e^{-N^{21/100}} .
\end{gather*}
In fixed neighborhoods of both endpoints of $I$ we have
\begin{equation}\label{isolation:end}
 w_j(x)=\mathbf 1_{\{j\in S\}}u_j(x)\qquad\text{for every }j .
\end{equation}
For $k\ge N^3$ one can take $S=\{\ell\}$. The constants and the sizes
of the neighborhoods depend only on $I,A,C_0$.
\end{lemma}

The decomposition into residue classes modulo $N$ is used only
on $I$. We impose no boundary condition at the endpoints of $I$.
In the interior, $u$ is smooth by elliptic regularity.
We divide the proof of Lemma~\ref{low:local} into two cases according to
whether $k<N^3$ or $k\ge N^3$. In the first case we use the bound
$\epsilon\kappa^2\le1$. In the second case we use the smallness of
$\kappa^{-1}$ and $\epsilon$ separately.

\subsection{Intermediate frequencies}
Suppose $N\le k<N^3$. Put $D_x=-\iu\partial_x$ and
$f_j=e^{-\iu\alpha\eta_j x}u_j$. The change of unknown removes
the factors $e^{\pm\iu N\alpha x}$ from the off-diagonal terms of the
equation. We obtain
\begin{equation}\label{nc:medium-system}
 (p(D_x)+Q)f=0,\qquad
 p_j(\tau)=(\tau+\alpha\eta_j)^2+\eta_j^2-\kappa^2 ,
\end{equation}
where $p$ acts diagonally and
\[
 (Qf)_j=\epsilon\kappa^2\left(F_0 f_j+
 \tfrac12 F_1(e^{\iu\varphi} f_{j-N}+e^{-\iu\varphi} f_{j+N})\right).
\]
The three coefficients of $Q$ have uniform Gevrey bounds of order two.
By the assumption on $u$,
\[
 \|f\|_{L^2(I;\ell^2)}\le1,\qquad
 \|D_x f\|_{L^2(I;\ell^2)}+\|(\eta_j f_j)_j\|_{L^2(I;\ell^2)}
 \le C k .
\]
In this subsection the index $j$ runs over $b+N\Z$. All Fourier
multipliers in the $x$ variable act on the real line. We first multiply
the function by a cutoff compactly supported in $I$ and extend it
by zero.

\smallskip
\noindent\textit{The choice of $S$.}
Put $d=N^{19/20}$. For every $j$ with $|\eta_j|\le\kappa$ consider the
two real roots of $p_j$,
\[
 \tau_j^\pm=\pm\sqrt{\kappa^2-\eta_j^2}-\alpha\eta_j .
\]
Join two indices if the distance between some root of the first and
some root of the second is at most $d$. Let $S$ be the connected
component of $\ell$. We include both roots for each index since
\eqref{isolation:end} requires the entire coefficient $u_j$.

To estimate the number of indices in $S$, consider the linear
function $\tau=\xi-\alpha\eta$ on the circle
$\xi^2+\eta^2=\kappa^2$. The two points at which $\tau$ has a given
value are related by reflection about the line of angle $-\pi/6$
with the $\xi$-axis. The two roots for a given index correspond to
reflection about the $\eta$-axis. The product of these reflections
is a rotation by $2\pi/3$ or $-2\pi/3$. Hence the orbit of
$(\sqrt{\kappa^2-\eta_\ell^2},\eta_\ell)$ has just three possible
second coordinates,
\begin{equation}\label{nc:medium-orbit}
 \eta_\ell,\qquad
 -\tfrac12\eta_\ell\pm\tfrac{\sqrt3}{2}
                  \sqrt{\kappa^2-\eta_\ell^2}.
\end{equation}
The last two have absolute value between $0.8\kappa$ and $0.9\kappa$.
In particular, all points of the orbit satisfy $|\xi|\ge c\kappa$ and
$|\eta+\alpha\xi|\ge c\kappa$. These two inequalities give uniform
bounds for the derivatives of the local inverse maps on the circle
for $\eta$ and $\tau$, respectively. Indeed, the derivatives of
$\eta$ and $\tau$ with respect to arc length are, up to sign,
$\xi/\kappa$ and $(\eta+\alpha\xi)/\kappa$.

If the component had at least four indices, we could start with
$\ell$ and add three indices successively, each joined to one of the
preceding indices. At each step a change of $\tau$ by at most $d$
moves each of its two inverse images by at most $Cd$. Reflection
about the $\eta$-axis then gives the other point for the new index.
Since we take at most three steps and $d=o(\kappa)$, the points for all
four indices would be within $Cd$ of the orbit. This is impossible, since the four
distinct $\eta_j$ are spaced by at least $N$ and $d=o(N)$. This proves
$\#S\le3$ and $|\eta_j|\ge\kappa/2$ for $j\in S\setminus\{\ell\}$.

\smallskip
\noindent\textit{An estimate away from the characteristic roots.}
Let $\Lambda$ denote the set of all roots corresponding to $S$ and put
$z(\tau)=\operatorname{dist}(\tau,\Lambda)$. Choose a Gevrey function
$\zeta$ of order two with $0\le\zeta\le1$, equal to one on
$[-1/4,1/4]$ and zero outside $(-1/2,1/2)$. Put
\[
 P(\tau)=1-\prod_{\nu\in\Lambda}
 \left(1-\zeta\left(\frac{\tau-\nu}{d}\right)\right),
 \qquad B_j=\mathbf 1_{\{j\in S\}} .
\]
We will use the Fourier multiplier $P(D_x)$ in a neighborhood of
$A$ and the diagonal projection $B$ near the endpoints of $I$.
The commutator with $Q$ and the difference $P(D_x)-B$ lead us to
consider, respectively, the sets
\[
 E=\{d/8\le z\le 5d/8\},\qquad
 E_j=\begin{cases}
 \{z\ge d/4\},& j\in S,\\
 \{z\le d/2\},& j\notin S .
 \end{cases}
\]
On the $d/32$-neighborhood of $E\cup E_j$ we have
\begin{equation}\label{nc:medium-ell}
 |p_j(\tau)|\ge c d(1+|\tau|+|\eta_j|).
\end{equation}
For $j\in S$ this follows by factoring $p_j$ since its two roots
are separated by at least $c\kappa$. For $j\notin S$ we have
$z(\tau)\le3d/4$. The estimate is immediate if $|\eta_j|\ge2\kappa$.
Otherwise, the quadratic polynomial in $\eta$
\[
 (\tau+\alpha\eta)^2+\eta^2-\kappa^2
\]
has two real roots separated by at least $c\kappa$, corresponding to
points within $Cd$ of the orbit. Indeed, this follows from the
inverse maps for $\tau$ considered above. If
$|p_j(\tau)|<\varepsilon_0\kappa d$, the distance from $\eta_j$ to
one of these roots is at most $C\varepsilon_0d$. At that point
$|\xi|\ge c\kappa$, so $p_j$ has a real root within
$C'\varepsilon_0d$ of $\tau$. Taking $\varepsilon_0$ sufficiently
small, we obtain an edge joining $j$ to $S$, a contradiction.
This proves \eqref{nc:medium-ell}, also for indices without real roots.

For a fixed Gevrey cutoff $a$ of order two compactly supported in $I$
we claim that
\begin{equation}\label{nc:medium-small}
 \left(\sum_j\int_{G_j}(1+|\tau|+|\eta_j|)^2
       |\widehat{a f_j}(\tau)|^2\,d\tau\right)^{1/2}
 \le C\exp(-cN^{11/50})
\end{equation}
in the following two cases. First, $G_j=E$ for all $j$. Second,
$G_j=E_j$ and $\operatorname{supp}a$ is disjoint from $A$. Here
and below the Fourier transform is taken in $x$.
In the first case the set in frequency space is the same for all
coupled indices. In the second case $Q$ vanishes near the support
of the cutoff. This distinction allows us to iterate
\eqref{nc:medium-ell} without enlarging the set of angular indices.

Let $m=\lfloor N^{11/50}\rfloor$ and $a_0=a$. Choose cutoffs
$a_1,\ldots,a_m$, each equal to one near the support of the previous
one, in a fixed compact subset of $I$ and still away from $A$ in the
second case. Using fixed Gevrey profiles on intervals of length $c/m$,
we can arrange that
\[
 \|a_i^{(s)}\|_\infty\le C(Cm)^s(s!)^2 .
\]
For example, the profiles can be obtained by integrating the function
$e^{-1/(1-x^2)}$ on $(-1,1)$, extended by zero, and normalizing the
integral. The derivative bound for this function follows from Cauchy's
formula on disks of radius a small multiple of the distance $r$ to the
endpoints, which gives the bound $s!(C/r)^s e^{-c/r}$.

For $g=a_i',a_i''$ or any coefficient of $a_i Q$, integration by
parts $s$ times gives
\[
 |\widehat g(\sigma)|\le C m^2(Cm/|\sigma|)^s(s!)^2 .
\]
Taking $s$ to be the integer part of a small multiple of
$\sqrt{|\sigma|/m}$ gives a bound $C m^2 e^{-c\sqrt{|\sigma|/m}}$.
In particular,
\[
 \|\widehat g\|_{L^1}\le Cm^3,\qquad
 \int_{|\sigma|\ge d/(32m)}|\widehat g(\sigma)|\,d\sigma
 \le Cm^3 e^{-c\sqrt d/m}.
\]
Put $G_j^{(0)}=G_j$ and for $1\le i\le m$ let $G_j^{(i)}$ denote
the enlargement of $G_j$ by $id/(32m)$. Write
\[
 A_i=\left(\sum_j\int_{G_j^{(i)}}|\widehat{a_i f_j}(\tau)|^2
 \,d\tau\right)^{1/2}.
\]
By \eqref{nc:medium-system},
\[
 p_j(D_x)(a_i f_j)
 =-(a_i Q f)_j-2\iu(D_x+\alpha\eta_j)(a_i' f_j)+a_i'' f_j .
\]
For $i<m$ we can replace $f$ on the right by $a_{i+1}f$. The
derivative in the middle term acts on the whole product. Thus after
Fourier transformation and division by $p_j$ on $G_j^{(i)}$,
the multipliers of the three terms are bounded by $C/d$ by
\eqref{nc:medium-ell}. For $|\sigma|<d/(32m)$ and
$\tau\in G_j^{(i)}$, one has $\tau-\sigma\in G_j^{(i+1)}$.
In the terms involving $Q$ we also have
$G_{j\pm N}^{(i+1)}=G_j^{(i+1)}$ whenever $a_i Q\ne0$.
Using Young's inequality for the convolutions, the above tail estimate
and $\|a_{i+1}f\|_{L^2(I;\ell^2)}\le C$, we obtain
\begin{equation}\label{isolation:rec}
 A_i\le (Cm^3/d) A_{i+1}+ Cm^3 e^{-c\sqrt d/m}.
\end{equation}
There is no factor depending on the number of angular indices, since
the shifts $j\mapsto j\pm N$ preserve the $\ell^2$ norm.

For $i=0$ we can insert the weight $W=1+|\tau|+|\eta_j|$ on the left
of \eqref{isolation:rec} at the cost of a factor $Ck$ on the right.
Indeed, $W(1+|\tau+\alpha\eta_j|)/|p_j(\tau)|\le Ck/d$ by
\eqref{nc:medium-ell} for $W\le C_1 k$ and by quadratic growth for
$W>C_1 k$, for a sufficiently large $C_1$. Since $A_m\le C$, the left
side of \eqref{nc:medium-small} is bounded by
\[
 Ck\left((Cm^3/d)^m+m^3 e^{-c\sqrt d/m}\right).
\]
Now $m^3/d\le N^{-29/100}$, $\sqrt d/m\ge N^{51/200}$ and $k<N^3$.
This proves \eqref{nc:medium-small}.

\smallskip
\noindent\textit{Construction of the approximate solution.}
Take fixed Gevrey cutoffs $0\le\omega,\beta\le1$ of order two compactly
supported in $I$, with $\omega=1$ near $A$ and $\beta=1$ near
$\operatorname{supp}\omega$. We define $w$ by
\[
 e^{-\iu\alpha\eta_j x}w_j
   =B_j f_j+\omega (P(D_x)-B_j)(\beta f_j).
\]
Clearly \eqref{isolation:end} holds, and $\|w\|_2\le C$ by Plancherel's
theorem. In the variables of \eqref{nc:medium-system}, the expression
for $\mathcal L w$ is
\begin{equation}\label{isolation:patch}
 \omega P(D_x)[p(D_x),\beta]f
 +\omega [Q,P(D_x)]\beta f
 +[p(D_x),\omega](P(D_x)-B)\beta f .
\end{equation}
Indeed, the transformed function is
$(1-\omega)Bf+\omega P(D_x)\beta f$, and $(1-\omega)Q=0$.

For the first term, the kernel of $P(D_x)$ is bounded by
$Cd\exp(-c\sqrt{d|x|})$. This follows by integration by parts as
above, since the support of $P$ has length at most $6d$ and
$\|P^{(s)}\|_\infty\le C^{s+1}d^{-s}(s!)^2$. The derivative of the
kernel satisfies the same bound multiplied by $Ck$, as is seen by
applying the argument to $\tau P(\tau)$. The supports of $\omega$
and $\beta'$ have a fixed positive distance and
$\|[p(D_x),\beta]f\|_2\le Ck$. Hence the first term is bounded by
$Ckd\exp(-c\sqrt d)$.

In the second term the integrand in Fourier variables contains the
factor $P(\tau)-P(\sigma)$, where $\sigma$ is the frequency of
$\beta f$. If $|\tau-\sigma|<d/8$, the factor vanishes unless
$\sigma\in E$. Thus \eqref{nc:medium-small} applies with $a=\beta$.
For $|\tau-\sigma|\ge d/8$ we use the Fourier tail estimate for the
coefficients of $Q$.

In the last term of \eqref{isolation:patch} replace $\beta$ by a
Gevrey cutoff $a$ equal to one near $\operatorname{supp}\omega'$
and supported away from $A$. The local part containing $B$ is
unchanged. For the other part the kernel bounds and
$\|(\eta_j f_j)_j\|_2\le Ck$ give an error at most
$Ckd\exp(-c\sqrt d)$. Since $P-B_j$ is supported in $E_j$,
the second case of \eqref{nc:medium-small} bounds this term,
including the first derivatives in the commutator. We obtain
$\|\mathcal L w\|_2\le C\exp(-cN^{11/50})$, which proves the desired
estimate for $N\le k<N^3$.

\subsection{High frequencies}
Suppose $N^3\le k\le K$. In this case the coefficient
$\epsilon\kappa^2$ in \eqref{low:operator} can be exponentially
large in $N^{1/5}$. We first construct two approximate solutions
which have only the harmonic $\ell$ near both endpoints. These
solutions will be independent of $u$. Applying Green's formula to
each of them and $u$, we then determine the two coefficients of the
$\ell$-th harmonic at one end in terms of its coefficients at the
other end, up to an exponentially small error.

Set $h=\kappa^{-1}$ and $q=\eta_\ell/\kappa$. Consider
\[
 P=h^2\mathcal L=-h^2(\partial_x^2+\partial_y^2)-1+\epsilon F(x,\theta).
\]
For each $\sigma=\pm1$ put
\[
 p=\sigma\sqrt{1-q^2},\qquad \beta=\alpha p+q .
\]
Since $|q|\le1/\sqrt{399}$, we have $|p|,|\beta|\ge1/2$. In particular,
on a straight line in direction $(p,q)$, the derivative of $\theta$
has absolute value at least $N/2$. This will allow us to solve the
transport equations on the nonconstant harmonics of $\theta$ by
successive integrations by parts.

\smallskip
\noindent\textit{The phase and the amplitude.}
For a function of $x$ and $\theta$, write
\[
 \mathcal D=(\partial_x+\alpha N\partial_\theta,N\partial_\theta),
 \qquad \mathcal D^2=\mathcal D\cdot\mathcal D,\qquad
 T=2(p\partial_x+N\beta\partial_\theta).
\]
Here $\partial_x$ holds $\theta$ fixed. After substitution of
$\theta=N(y+\alpha x)+\varphi$, the operators $\mathcal D$ and $T$
give the gradient in $(x,y)$ and twice the directional derivative
in the direction $(p,q)$, respectively. We seek a solution of the form
\[
 V_\sigma=(2\pi)^{-1/2} e^{\iu(px+qy+\Phi)/h} B ,
\]
where $\Phi=\Phi(x,\theta)$ is real and $B=B(x,\theta)$ can be
complex-valued. Direct calculation gives
\begin{equation}\label{isolation:phase}
 \begin{split}
 (2\pi)^{1/2}e^{-\iu(px+qy+\Phi)/h}P V_\sigma
 &=\big(T\Phi+\mathcal D\Phi\cdot\mathcal D\Phi+\epsilon F\big) B\\
 &\quad-\iu h\big(TB+2\mathcal D\Phi\cdot\mathcal D B
                   +(\mathcal D^2\Phi)B-\iu h\mathcal D^2 B\big).
 \end{split}
\end{equation}

Let $x_-$ be the left endpoint of $I$ and $L=\lfloor N^{11/50}\rfloor$.
For a trigonometric polynomial $f=\sum_n f_n(x)e^{\iu n\theta}$ define
$\mathcal R f$ by
\begin{equation}\label{isolation:inverse}
 \begin{split}
 (\mathcal R f)_0&=\frac1{2p}\int_{x_-}^x f_0(s)\,ds,\\
 (\mathcal R f)_n&=\frac1{2\iu nN\beta}
 \sum_{r=0}^{L-1}\left(\frac{-p\partial_x}{\iu nN\beta}\right)^r f_n,
 \qquad n\ne0 .
 \end{split}
\end{equation}
On the constant harmonic we have $T\mathcal R f=f$ after projection.
On each nonconstant harmonic the finite geometric sum gives
\[
 \big((T\mathcal R-1)f\big)_n
 =-\left(\frac{-p\partial_x}{\iu nN\beta}\right)^L f_n .
\]
The important property of this approximate inverse is the following.
If $f$ vanishes near the two endpoints, $\mathcal R f$ vanishes near
the left endpoint and is constant near the right endpoint. Indeed,
only the primitive of $f_0$ can be nonzero there. Moreover,
$\mathcal R$ maps real-valued functions to real-valued functions.

We expand the phase in $\epsilon$ and the amplitude in both
$\epsilon$ and $h$,
\[
 \Phi=\sum_{d=1}^L\epsilon^d\phi_d,\qquad
 B=\sum_{j,d=0}^L h^j\epsilon^d B_{jd}.
\]
In particular, we keep the whole exponential $e^{\iu\Phi/h}$ in
$V_\sigma$, since $\epsilon/h$ need not be small. For $1\le d\le L$
let
\begin{equation}\label{isolation:eikonal}
 \phi_d=\mathcal R\left(-\mathbf 1_{\{d=1\}}F
       -\sum_{r=1}^{d-1}\mathcal D\phi_r\cdot\mathcal D\phi_{d-r}\right).
\end{equation}
Put $B_{00}=1$, $B_{-1,d}=0$. For $0\le j,d\le L$, $j+d>0$, set
\begin{equation}\label{isolation:transport}
 B_{jd}=\mathcal R\left(
 \iu\mathcal D^2 B_{j-1,d}
 -\sum_{r=1}^d
 \big(2\mathcal D\phi_r\cdot\mathcal D B_{j,d-r}
             +(\mathcal D^2\phi_r)B_{j,d-r}\big)\right).
\end{equation}
These equations are obtained by equating the coefficients in the
two parentheses in \eqref{isolation:phase} to zero and using
$\mathcal R$ to solve for each coefficient. Thus the errors through
the indicated orders of the expansions are given by
$T\mathcal R-1$ applied to the expressions inside $\mathcal R$ in
\eqref{isolation:eikonal} and \eqref{isolation:transport}.

By induction, $\phi_d$ and $B_{jd}$ have degree at most $d$ in
$\theta$, and all $\phi_d$ are real. In fixed neighborhoods of
the endpoints disjoint from $A$, each expression to which we apply
$\mathcal R$ vanishes. This follows since every product in
\eqref{isolation:eikonal} and \eqref{isolation:transport} contains
a derivative of a preceding coefficient, and $F$ vanishes there.
Thus $\Phi=0$ and $B=1$ near the left endpoint, while $\Phi$ and
$B$ are constant near the right endpoint.

\smallskip
\noindent\textit{Estimate of the remainder.}
The number of terms in both expansions and the number of integrations
by parts in \eqref{isolation:inverse} grow with $N$. We give the
derivative estimates to keep track of the dependence on these
parameters. Set $S_*=5(L+2)^2$, $M=C_1 S_*$ and put
\[
 \|f\|_{(s)}=\sum_{r=0}^s\frac{1}{M^r r!}
                     \sum_n\|\partial_x^r f_n\|_{L^\infty(I)},
 \qquad 0\le s\le S_* .
\]
By Leibniz's rule, $\|fg\|_{(s)}\le\|f\|_{(s)}\|g\|_{(s)}$.
Choosing $C_1$ sufficiently large depending on $C_0$, we have
$\|F\|_{(S_*)}\le C$, since $r!\le S_*^r$ for $r\le S_*$.
We also have
\[
 \|\partial_x f\|_{(s-1)}\le Ms\|f\|_{(s)},\qquad
 \|\mathcal D f\|_{(s-1)}\le CNL\|f\|_{(s)}
\]
for trigonometric polynomials of degree at most $2L$. In fact,
$MS_*\le CL^4$ and $\|\partial_\theta f\|_{(s)}\le2L\|f\|_{(s)}$.
It follows from \eqref{isolation:inverse} that for $L\le s\le S_*$
\begin{equation}\label{isolation:inversebound}
 \|\mathcal R f\|_{(s-L)}\le C\|f\|_{(s)},\qquad
 \|(T\mathcal R-1)f\|_{(s-L)}
       \le (CL^4/N)^L\|f\|_{(s)} .
\end{equation}
Here the constant harmonic is estimated by integration on the fixed
interval $I$. On nonconstant harmonics the successive terms are
bounded by a geometric series with ratio $CL^4/N=o(1)$.

Assign the integer $w=2d-1$ to $\phi_d$ and $w=2d+j$ to $B_{jd}$.
For either coefficient $a$ with assigned integer $w$ we claim
\begin{equation}\label{isolation:induct}
 \|a\|_{(S_*-(L+2)w)}\le N^{11w/4}.
\end{equation}
This holds for $B_{00}=1$. In each term defining a coefficient of
order $w\ge1$, the integers assigned to the factors sum to $w-1$,
where $F$ has order zero. For instance, for the product of
derivatives of $\phi_r$ and $B_{j,d-r}$, the sum is
$(2r-1)+2(d-r)+j=w-1$. By induction, after taking at most two
derivatives we can bound the expression inside $\mathcal R$ in the
norm of order $S_*-(L+2)w+L$ by
\[
 CL(NL)^2N^{11(w-1)/4}.
\]
We have counted at most $CL$ terms. Applying
\eqref{isolation:inversebound} proves \eqref{isolation:induct},
since $CL(NL)^2\le C N^{133/50}\le N^{11/4}$ for large $N$.
As $w\le3L$, we still have at least two derivatives left for evaluating
\eqref{isolation:phase}.

For convenience put
\[
 X=N^{11/2}\epsilon\le N^{-1/2},\qquad
 Y=N^{11/4}h\le 2N^{-1/4}.
\]
It follows from \eqref{isolation:induct} that
$\|\epsilon^d\phi_d\|_\infty\le N^{-11/4} X^d$ and
$\|h^j\epsilon^d B_{jd}\|_\infty\le X^dY^j$. In particular,
$\|B-1\|_\infty=o(1)$. Applying the second estimate of
\eqref{isolation:inversebound} to the same expressions as in the
induction and summing the geometric series, the terms of
\eqref{isolation:phase} arising from $T\mathcal R-1$ are bounded by
$C(CL^4/N)^L$. In the first parenthesis of \eqref{isolation:phase},
the remaining terms have degree $d>L$ in $\epsilon$. In the second,
either $d>L$ or the degree $j$ in $h$ is $L+1$. Each such product,
including its powers of $h,\epsilon$, is bounded by
$C(NL)^2 X^dY^j$, where $j=0$ for the first parenthesis.
There are at most a fixed power of $L$ such products. Since
$L^4/N\le N^{-3/25}$ and $\Phi$ is real, we conclude that for some
$c>0$,
\begin{equation}\label{isolation:residual}
 \|V_\sigma\|_{L^2}\le C,\qquad \|PV_\sigma\|_{L^2}\le N^{-cL}.
\end{equation}

\smallskip
\noindent\textit{Matching the coefficients at the two ends.}
Let $E_\sigma=(2\pi)^{-1/2}e^{\iu(px+qy)/h}$. By the construction,
$V_\sigma=E_\sigma$ near the left endpoint and
$V_\sigma=\tau_\sigma E_\sigma$ near the right endpoint for some
complex constant $\tau_\sigma$ with $|\tau_\sigma|=1+o(1)$.
Also $q/h=\eta_\ell$, so $V_\sigma$ belongs to the same residue
class as $u$, since the remaining factor is $2\pi$-periodic in
$\theta$.

For two functions with the same quasiperiodic boundary condition
in $y$, put
\[
 \mathcal W_x(f,g)=\int_0^{2\pi}
       (\bar f\,\partial_x g-\partial_x\bar f\,g)\,dy .
\]
Take $x_L,x_R$ in the left and right neighborhoods, respectively.
The boundary terms in $y$ cancel in Green's formula, giving
\[
 \mathcal W_{x_R}(f,g)-\mathcal W_{x_L}(f,g)
 =h^{-2}\int_{x_L}^{x_R}\!\int_0^{2\pi}
   \big(\overline{Pf}\,g-\bar f\,Pg\big)\,dy\,dx .
\]
By \eqref{isolation:residual} the right hand side is bounded in
absolute value by $CK^2 N^{-cL}$ for both $(f,g)=(V_\sigma,V_\sigma)$
and $(f,g)=(V_\sigma,u)$.

On the two end intervals the projection of $u$ onto the $\ell$-th
harmonic is a solution of the constant coefficient equation. Write it
as $\sum_{\sigma=\pm1} A_\sigma^- E_\sigma$ on the left and
$\sum_{\sigma=\pm1} A_\sigma^+ E_\sigma$ on the right. We have
$|A_\sigma^\pm|\le C$, since on either interval the Gram matrix of
$E_+,E_-$ has diagonal entries equal to the length of the interval
and off-diagonal entries $O(h)$. The identities
\[
 \mathcal W_x(E_\sigma,E_\sigma)=2\iu p/h,\qquad
 \mathcal W_x(E_\sigma,E_{-\sigma})=0
\]
and orthogonality in $y$ now imply
\[
 \big||\tau_\sigma|^2-1\big|
   +\big|\overline{\tau_\sigma} A_\sigma^+-A_\sigma^-\big|
       \le C K^2N^{-cL}.
\]
In particular $|A_\sigma^+-\tau_\sigma A_\sigma^-|\le CK^2N^{-cL}$.
The estimate of $|\tau_\sigma|^2-1$ from Green's formula is needed
here, since the preceding $o(1)$ estimate alone is insufficient.

Let $v=\sum_\sigma A_\sigma^- V_\sigma$. On the left this agrees
with the $\ell$-th harmonic of $u$, and on the right it differs
from that harmonic by at most $CK^3 N^{-cL}$ in $C^1$.
Choose a smooth function $\chi$ of $x$ vanishing outside the right
end interval and equal to one on a smaller right end interval. Put
\[
 w=(1-\chi)v+\chi(2\pi)^{-1/2}u_\ell(x)e^{\iu\eta_\ell y}.
\]
Then \eqref{isolation:end} holds with $S=\{\ell\}$ and
$\|w\|_{L^2}\le C$. Since the projected harmonic solves the equation
on the support of $\chi$, the commutator with $\chi$ acts only on
the difference just estimated. Consequently,
\[
 \|\mathcal L w\|_{L^2}
 \le C h^{-2} N^{-cL}+CK^3 N^{-cL}
 \le \exp(-N^{21/100})
\]
for large $N$, as $1/5<21/100<11/50$. This finishes the proof of
Lemma~\ref{low:local}.\qed

\section{Isospectral pairs in dimensions at least four}\label{sec:high}
We first consider the four-dimensional case. The passage to
higher dimensions is simpler than the passage from dimension two to
dimension three, since here we have equality of the spectra.

\begin{theorem}\label{nc:main}
There are metrics on $\T^4$ satisfying (1), (2) and (4) of
Theorem~\ref{instability} and the estimate \eqref{low:spectral}.
\end{theorem}

The construction uses a Fourier decomposition along torus orbits,
as in Gordon \cite[Theorem~1.2]{Go} and Schueth
\cite[Theorem~1.4]{Sch}, see also \cite[Section~4]{GPS}.
In each Fourier mode a translation in one
of the angular variables intertwines the two Laplacians. The
translation depends on the mode, so that this argument does not
give an isometry between the two tori. In order to compare the
restrictions of the eigenfunctions we will show that on the
observation set this translation acts, up to a small error, by
multiplication by a scalar of absolute value one. For this purpose
we combine the separation of angular frequencies in
Lemma~\ref{low:local} with four variations of the metric outside
the observation set.

\subsection{The metric and exact isospectrality}
\label{nc:setup}
Use coordinates $(x,y,z_1,z_2)$ of period $2\pi$, write $z=(z_1,z_2)$,
and take $v\in(0,1)^2$ with algebraically independent entries. Set
\[
  M=dy^2+|dz-v\,dy|^2,\qquad g_0=dx^2+R(x)^2 M .
\]
Choose disjoint intervals $I=(-2,-1)$, $J=(0,2)$ on the $x$ circle.
Fix $r_*=10^{-3}$ and a smooth function $r_*\le R\le1$ equal to one
near $\overline I$ and to $r_*$ near $\overline J$, with no translation
or reflection symmetry. For example take a single minimum plateau
containing $\overline J$, a single maximum plateau containing
$\overline I$, and monotone transitions of unequal lengths.
Let $J_0=(0.9,1.1)$ and $U=J_0\times\T^3$.
Take $0\le\psi\le1$ smooth, compactly supported in $J$, equal to
one on $J_L=(0.4,0.6)$ and $J_R=(1.4,1.6)$, and zero on $(0.7,1.3)$.
With $x_0=-1.6$ and $x_1=-1.2$, set
$\chi(x)=\exp(-1/(x-x_0)-1/(x_1-x))$ on $(x_0,x_1)$ and zero elsewhere.
It is a real Gevrey function of order two, so
$\|\chi^{(s)}\|_\infty\le C^{s+1}(s!)^2$.
This follows from the Cauchy estimate used in Section~\ref{sec:low}.
Put
\begin{equation}\label{nc:scales}
 a=N^{-6},\qquad \alpha=1/\sqrt3,\qquad K=\exp(N^{1/5}),\qquad
 \tau_0=K^{-1000},\qquad t\in[-\tau_0,\tau_0]^4 .
\end{equation}
Constants are uniform in $N,t$ and the modes under consideration.
In particular $\exp(-N^{21/100})$ is smaller than every fixed
inverse power of $K$ for large $N$.

\smallskip
\noindent\emph{Inverse metrics.}
We write $g_\pm=g_N^\pm$ and take $dx^2$ for the radial part of
both metrics, with no mixed radial terms. We specify the
inverse angular block by its quadratic form on a covector
$\ell\,dy+m\cdot dz$. Define $\eta_\ell=\ell+v\cdot m$. For $x\in I$
the form is
\begin{equation}\label{nc:band}
 \eta_\ell^2+c_N(x)|m|^2+
 a\chi(x)\operatorname{Re}\!\left((m_1\pm \iu m_2)^2
                       e^{\iu N(y+\alpha x)}\right),\qquad
 c_N=(1+a^2\chi^2)^{1/2}.
\end{equation}
The lift of $x$ here is fixed by the interval $I$. Outside $I$
both metrics have the same form
\begin{equation}\label{nc:outside}
 R^{-2}\left[
 \big(\eta_\ell+\psi(t_3m_1+t_4m_2)\big)^2+
 m^{\mathrm{t}}\exp\!\big(\psi(t_1Z_1+t_2Z_2)\big)m\right],
\end{equation}
where $Z_1=\operatorname{diag}(1,-1)$ and $Z_2$ exchanges the two coordinates.
These formulas glue smoothly. After a determinant-one shear, the
vertical block in \eqref{nc:band} has eigenvalues $c_N\pm a\chi$,
whose product is one. The two matrices $Z_i$ are trace-free.
Thus the common volume density is $R^3$ for all parameters, including
the doubled box $[-2\tau_0,2\tau_0]^4$. The metrics are uniformly elliptic
and $\|g_\pm-g_0\|_{C^j}\le C_j(a N^j+\tau_0)$ for $0\le j\le 6$.
This proves (1) of Theorem~\ref{instability} in dimension four.
The observed metric is a fixed flat product. Even ambient distances
on $U$ agree, since a path leaving $(0.7,1.3)$ has length at least $0.4$
and a product path has length at most $0.2+C r_*<0.4$ for the above $v$
(one can take $C=12$).

\smallskip
\noindent\emph{Fourier decomposition.}
Write $D=-\iu\partial$ with the indicated coordinate as subscript.
For fixed $m\in\Z^2$ the vertical character is preserved.
On $I$ the radial and $y$ terms of the Laplacian in this character
are $D_x^2+(D_y+v\cdot m)^2$, and the remaining terms are the
multiplication terms in \eqref{nc:band}. In particular no derivative
falls on the oscillating coefficient, since its two differential
indices are vertical. Away from $I$ the radial part is
$-R^{-3}\partial_x R^3\partial_x$ and the angular part is diagonal
with values \eqref{nc:outside}. Thus each space
\[
  \mathcal H_{m,b}=
  \left\{(2\pi)^{-3/2} e^{\iu m\cdot z}
   \sum_{\ell\in b+N\Z} u_\ell(x)e^{\iu\ell y}\right\},
  \qquad b\in\Z/N\Z ,
\]
is invariant. The squared norm of an element of this space is $\sum_\ell\int R^3|u_\ell|^2\,dx$.
These spaces give an orthogonal decomposition over the complex numbers.

If $m\ne0$, let $\varphi_m=\arg((m_1+\iu m_2)^2)$ and choose $s_m$
with $Ns_m=-2\varphi_m$ modulo $2\pi$, using $s_{-m}=s_m$.
The translation $\mathcal T_m u(x,y,z)=u(x,y+s_m,z)$ intertwines
the two operators in this sector. Indeed, the oscillatory part of
\eqref{nc:band} in the plus metric is
$a\chi |m|^2\cos(N(y+\alpha x)+\varphi_m)$, and under this translation
$\varphi_m$ is replaced by $-\varphi_m$. The other terms commute
with the translation. Thus
\[
 (-\Delta_{g_-})\mathcal T_m=\mathcal T_m(-\Delta_{g_+})
          \quad\text{on }\mathcal H_{m,b}.
\]

For $m=0$ the two operators coincide and we use the identity.
This proves exact isospectrality for every $t$. From now on $H$
denotes the plus operator, and $u$ a unit eigenfunction in one
sector, with eigenvalue $k^2$ and $0\le k\le K$.

\subsection{Angular modes on the observation region}
Call $\ell$ \emph{visible} if
\[
 \eta_\ell^2+|m|^2\le(k/20)^2 .
\]
For $k\ge N$ this bound is chosen so that all remaining coefficients
are small on $J_0$, while Lemma~\ref{low:local} applies to each visible
index.
If any mode is visible, set $\kappa=(k^2-|m|^2)^{1/2}$.
For $k>0$ one has $\kappa\asymp k$ and $|\eta_\ell|/\kappa\le1/\sqrt{399}$
for visible $\ell$.

\begin{lemma}\label{nc:plateau}
On every fixed compact subinterval $J'\Subset J$, for $k\ge N$
the sum of squared $L^2(J',R^3dx)$ norms of the nonvisible
coefficients is at most $Ce^{-ck}$. For $k<N$, retain one index in
$b+N\Z$ minimizing $|\eta_\ell|$. The corresponding sum over
all other indices is at most $Ce^{-cN}$.
\end{lemma}
\begin{proof}
On $J$ each coefficient satisfies $u_\ell''=(V_\ell-k^2)u_\ell$,
with $V_\ell$ from \eqref{nc:outside} and $R=r_*$.
For large $N$, $V_\ell\ge (2r_*^2)^{-1}(\eta_\ell^2+|m|^2)$
uniformly. Thus for the discarded indices $V_\ell-k^2\ge c k^2$
in the first case and $\ge cN^2$ in the second, since all but
a nearest index have $|\eta_\ell|\ge N/2$. Let $B=k$ or $N$,
respectively. The nonnegative function $F=|u_\ell|^2$ satisfies
$F''\ge cB^2 F$. Choose two points in fixed intervals flanking
$J'$ inside $J$ where $F$ is bounded by $C\int_J F$.
Comparison with the sum of decaying exponentials from those points
bounds $\sup_{J'} F$ by $Ce^{-c'B}\int_J F$. Sum and use the normalization.
\end{proof}

\begin{corollary}\label{nc:isolate}
Suppose $N\le k\le K$ and $\ell$ is visible in the sector $(m,b)$.
One can choose a set $S\subset b+N\Z$ with at most three
members and a smooth function $w$ in that sector such that
\[
 \ell\in S,\qquad |\eta_j|\ge\kappa/2\quad(j\in S\setminus\{\ell\}),
 \qquad w_j=\mathbf 1_{j\in S}u_j\quad\text{outside }I,
\]
\[
 \|w\|_2\le K^{10},\qquad
 \|(H-k^2)w\|_2\le C\exp(-N^{21/100}).
\]
\end{corollary}
\begin{proof}
On $I$ suppress the normalized $z$ character of $u$ and multiply by
$e^{\iu (v\cdot m)y}$. This gives the equation of Lemma~\ref{low:local}
with
\[
 \gamma=v\cdot m,\quad \kappa^2=k^2-|m|^2,\quad
 \epsilon=\frac{a|m|^2}{\kappa^2},\quad
 F_0=\frac{a\chi^2}{1+c_N},\quad F_1=\chi,\quad \varphi=\varphi_m
\]
where $\varphi_0=0$. Indeed $c_N-1=a^2\chi^2/(1+c_N)$, and
visibility implies $\sqrt{399/400}\,k\le\kappa\le k$ and $0\le\epsilon\le a$.
The Gevrey bounds are uniform. To see this for $F_0$, expand the
analytic function of $a^2\chi^2$ around zero. By Leibniz's rule a
product of $d$ copies of $\chi$ has derivative bound $C^{s+d}(s!)^2$,
summing over at most $2^{s+d}$ weak compositions of $s$. The factors
$a^{2j}$ make the resulting series summable for large $N$.
The energy identity and uniform ellipticity give the norm hypothesis
after division by a fixed constant, since $|v\cdot m|\le Ck$.
Undo this normalization, the gauge and the suppression of the
$z$ character. Extend the result on both sides by the projection
onto $S$. The angular operator is diagonal outside $I$, so the
extension is exact there, smooth across the collars, and bounded in
$L^2$ by a constant.
\end{proof}
\subsection{Choice of the four parameters in the metric}
\label{nc:average}

We explain the reason for the four parameters in \eqref{nc:outside}.
Were the eigenvalue $k^2$ simple and sufficiently far from the other
eigenvalues in its sector, the function $w$ of
Corollary~\ref{nc:isolate} would be close to a multiple of $u$.
Outside $I$, however, $w$ contains just one visible harmonic. Comparing
the two functions there would show that at most one visible harmonic
of $u$ can have appreciable size. In place of a lower bound for the
spectral gap we apply Lemma~\ref{lem:variation}. It will suffice that
$w$ and $\langle u,w\rangle u$ give nearly the same inner products
against the four functions $(\partial_{t_q} H)u$.

\begin{lemma}\label{nc:mass}
For each sufficiently large $N$ there exists a single
$t\in[-K^{-1000},K^{-1000}]^4$ with the following property in every
sector $(m,b)$ with $m\ne0$. Let $u$ be any normalized eigenfunction
of $H$ in this sector with $N\le k\le K$. Write
\[
 A_\ell=\int \psi(x)|u_\ell(x)|^2 R(x)^3\,dx .
\]
There is a set $B$ of at most one visible index such that
$\sum_{\ell\notin B} A_\ell\le K^{-200}$.
\end{lemma}

\begin{proof}
Put $\tau_0=K^{-1000}$ and $h=K^{-3000}$. We consider the family $H(t)$
on the common Hilbert space with the given weight $R^3$.
Uniform ellipticity and comparison with the flat torus show that
all eigenfunctions with eigenvalue at most $K^2+1$ have
$|m|\le C_0K$ in their respective sectors, and their total count
with multiplicities is at most $L=\lceil C_0 K^4\rceil$ for a fixed
large $C_0$. These bounds hold throughout $[-2\tau_0,2\tau_0]^4$.

\smallskip
\noindent\emph{Application of Lemma~\ref{lem:variation}.}
In each sector with $|m|\le C_0K$, write $\lambda_i(t)$ for the
ordered eigenvalues. We have $\lambda_L(t)\le CK^8$ throughout
the larger box. Indeed, we can fix a representative $|\ell|\le N$
of $b$ and use the span of $L$ consecutive $x$ frequencies starting
at zero, with angular factor $e^{\iu(\ell y+m\cdot z)}$.
Uniform ellipticity and equivalence of the volume density with the
constant one bound all Rayleigh quotients on this space by
$C(L^2+N^2+|m|^2)$. The first and second coordinate derivatives
of the form evaluated on a fixed function $f$ are bounded by
$C\|f\|_{H^1}^2$, by \eqref{nc:outside}. Thus the trace on any
orthonormal tuple from the span of the first $L$ eigenvectors at
a fixed base point satisfies the hypotheses of
Lemma~\ref{lem:variation} with $P=CL(1+CK^8)\le C' K^{12}$.

There are at most $CK^2N$ sectors in this comparison. With
$M_0\le CK^7$, Lemma~\ref{lem:variation} gives a common $t$ as
in the statement such that for $V_q=\partial_{t_q}H(t)$,
\begin{equation}\label{nc:fd}
 |\langle u_i,V_q u_j\rangle|\le CK^{19}h/\tau_0+h\le K^{-1970}
\end{equation}
whenever $u_i,u_j$ are distinct members of an ordered orthonormal
eigenbasis in one of these sectors, with eigenvalues at most
$K^2+1$ and $|\lambda_j-\lambda_i|\le h^2$. The estimate holds
for every choice of such a basis. We keep this $t$ fixed.

\smallskip
\noindent\emph{Testing with a quasimode.}
Extend the given $u$ to such an eigenbasis. For a visible $\ell$
let $w$ be the corresponding quasimode from
Corollary~\ref{nc:isolate}, and let $\Pi$ denote the spectral
projection of $H$ in this sector onto the interval
$[k^2-h^2,k^2+h^2]$. By the spectral theorem,
$\|(1-\Pi)w\|\le h^{-2}\|(H-k^2)w\|\le Ch^{-2}\exp(-N^{21/100})$. In the fixed $m$ sector the operators
$V_q$ have at most one $y$ derivative with coefficient $O(|m|)$
and a zeroth order term $O(|m|^2)$, so $\|V_q u\|\le CK^2$.
The projection has rank at most $L$. In the expansion of
$\langle\Pi w,V_q u\rangle$, all entries except the one corresponding
to $u$ satisfy \eqref{nc:fd}. By Cauchy--Schwarz and $\|w\|\le K^{10}$
we obtain
\begin{equation}\label{nc:compression}
 \big|\langle w,V_q u\rangle
      -\langle w,u\rangle\langle u,V_q u\rangle\big|
 \le K^{10}\sqrt L\,K^{-1970}
       +CK^2h^{-2}\exp(-N^{21/100})\le K^{-1900}.
\end{equation}
Here and above we use the inner product linear in its second argument.

\smallskip
\noindent\emph{Two independent variations.}
Choose $p,d\in\{1,2\}$ so that
$|m^{\mathrm{t}} Z_p m|\ge |m|^2/\sqrt2$ and $|m_d|\ge |m|/\sqrt2$.
The first choice is possible since the two squared quadratic forms
sum to $|m|^4$. On harmonic $j$ the pair of multipliers
$(V_p,V_{2+d})$ is
\[
 r_*^{-2}\psi(x)\big(m^{\mathrm{t}} Z_p m,\, 2m_d\eta_j\big)
       +O(\tau_0\psi(x)|m|^2).
\]
This follows by differentiating the matrix exponential at zero with
an $O(\tau_0\psi^2)$ derivative error and differentiating the square in
the inverse metric. Both variations vanish off the support of $\psi$.

On this support $w_j=u_j$ for $j$ in the set supplied by the
quasimode lemma, and $w_j=0$ otherwise. The only visible member of
that set is $\ell$. In particular, for either variation, denoting
its multiplier on harmonic $j$ by $V_{q,j}(x)$,
\[
 \langle w,V_q u\rangle
   =\sum_{j\in S}\int_J V_{q,j}(x)|u_j(x)|^2R(x)^3\,dx .
\]
By Lemma~\ref{nc:plateau} on a compact subinterval containing
$\operatorname{supp}\psi$, the contribution from $S\setminus\{\ell\}$
is $O(K^2 e^{-ck})$ by Cauchy--Schwarz and the bound on
$\|V_q u\|$, decreasing $c>0$ if necessary. Set
\[
 D_u=(\langle u,V_p u\rangle,\langle u,V_{2+d}u\rangle).
\]
Together with \eqref{nc:compression} this proves, for each visible
$\ell$ and its own $w$,
\[
 r_*^{-2} A_\ell\big(m^{\mathrm{t}} Z_p m,\,2m_d\eta_\ell\big)
       =\langle w,u\rangle D_u+O(K^{-990}).
\]
For distinct visible $\ell,\ell'$ the determinant of the two left
sides has absolute value
\[
 2r_*^{-4} A_\ell A_{\ell'}
       |m^{\mathrm{t}} Z_p m|\,|m_d|\,|\ell-\ell'|
       \ \ge\ c A_\ell A_{\ell'} .
\]
The right sides have determinant $O(K^{-978})$ since their leading
vectors are parallel and have norms at most $CK^{12}$. Hence at
most one visible index has $A_\ell>K^{-400}$. There are at most
$CK$ visible indices. Summing over the others and adding the
nonvisible bound of Lemma~\ref{nc:plateau} proves the assertion.
\end{proof}

\subsection{Matching the restrictions of the eigenfunctions}\label{nc:matching}

We now fix the common parameter $t$ of Lemma~\ref{nc:mass}. For $m\ne0$
and $N\le k\le K$ let $\ell_*$ be the exceptional index if present,
and otherwise any index of the sector. We claim that
\begin{equation}\label{nc:observed}
 \sum_{\ell\ne\ell_*}\|u_\ell\|_{L^2(J_*,dx)}^2\le C K^{-200},
 \qquad J_*=(0.8,1.2).
\end{equation}
For nonvisible indices this follows from Lemma~\ref{nc:plateau}.
For a visible index the equation on $J$ reads
\[
 -f''+\nu f=g,\qquad
 f=u_\ell,\qquad \nu=r_*^{-2}(\eta_\ell^2+|m|^2)-k^2,\qquad
 \|g\|_{L^2(J)}\le C\tau_0 K^2\|f\|_{L^2(J)} .
\]
This follows from the difference between \eqref{nc:outside} at $t$
and at zero, using visibility. Apply \eqref{nc:between} on $J$ with
the intervals $J_L,J_*,J_R$ chosen above. Since $\psi=1$ on $J_L\cup J_R$,
summing the squares over the visible $\ell\ne\ell_*$ gives a bound
$C\sum_{\ell\ne\ell_*}A_\ell+C\tau_0^2 K^4$.
Using Lemma~\ref{nc:mass} and $\tau_0=K^{-1000}$ proves \eqref{nc:observed}. When $k<N$, use a nearest
index from Lemma~\ref{nc:plateau} to obtain \eqref{nc:observed} directly.

For each normalized plus eigenvector choose the minus eigenvector
\[
 u^- = e^{-\iu\ell_* s_m}\mathcal T_m u
\]
when $m\ne0$, and $u^-=u$ when $m=0$. Although the scalar may depend
on the eigenvector, orthonormality is unchanged since the translation
is common to the sector. The $\ell_*$ coefficients agree exactly.
By \eqref{nc:observed},
\[
 \|u^--u\|_{L^2(J_*\times\T^3)}^2
  =r_*^3\sum_{\ell\ne\ell_*}|e^{\iu(\ell-\ell_*)s_m}-1|^2
        \|u_\ell\|_{L^2(J_*)}^2\le CK^{-200}.
\]
Both functions solve the same constant-coefficient equation in that
strip. Interior estimates and the Sobolev embedding $H^4\subset C^1$
in dimension four give
\begin{equation}\label{nc:lip}
 \|u^--u\|_{C^{0,1}(U)}\le C(1+k)^4 K^{-100}\le C K^{-96}.
\end{equation}
Indeed, two nested interior $H^2$ estimates yield the $H^4$ bound,
and the fixed product metric controls the Lipschitz norm by the
supremum and the first derivatives.

Choose sector bases for representatives of the nonzero pairs
$m,-m$ and the conjugate bases for their partners, with opposite
choices of the distinguished harmonic. This is possible because
$s_{-m}=s_m$ and the reflection of the indices leaves all estimates
unchanged. Replace each conjugate pair by its normalized real and
imaginary parts. They form a real orthonormal pair since the two
complex sectors are orthogonal. The loss in \eqref{nc:lip} is at most
$\sqrt2$. For the entire $m=0$ subspace choose a common real basis.
This procedure works also at accidental degeneracies between sectors.

Finally the first $\lfloor K\rfloor$ eigenvalues lie below $K^2$.
Indeed a four-dimensional Fourier box of side order
$K^{1/4}$ has dimension at least $\lfloor K\rfloor$ and Rayleigh
quotients at most $C K^{1/2}$ by uniform ellipticity. Order the
matched bases with exactly the same choices at ties.
Together with \eqref{nc:lip} this proves \eqref{low:spectral} even
if the cutoff falls inside a multiple eigenvalue. To finish the proof
of Theorem~\ref{nc:main}, it remains to estimate the distance.

\subsection{Separation in unmarked Gromov--Hausdorff distance}
\label{nc:geometry}

\begin{proposition}\label{nc:dist}
Uniformly over the parameter box, for all large $N$ we have
\begin{equation}\label{nc:gh}
 c a\le d_{\mathrm{GH}}\big((\T^4,g_+),(\T^4,g_-)\big)\le C a.
\end{equation}
\end{proposition}

\begin{proof}
The main point is to account for arbitrary changes of coordinates.
Write $g_0$ for the background metric, with the oscillation and the
small parameters set to zero. The expansions in the fixed torus
coordinates are
\[
 g_\pm=g_0+a h_N^\pm+o(a)\quad\text{in }C^0,
 \qquad
 \|h_N^\pm\|_{C^0}+N^{-1}\|h_N^\pm\|_{C^1}\le C .
\]
Here $h_N^\pm$ is the first variation in $a$. Both metrics
converge to $g_0$ in $C^3$. The $C^0$ estimate gives the upper
bound by comparing lengths under the identity map.

\smallskip
\noindent\emph{Background isometries.}
Every isometry of $g_0$ has the form
\begin{equation}\label{nc:group}
 I(x,y,z)=(x,sy+\tau,sz+b),\qquad s\in\{1,-1\}.
\end{equation}
Indeed, the scalar curvature $-3(R^2)''/R^2$ is nonconstant. If it
were constant, integration after multiplication by $R^2$ would give
zero for that constant, forcing $R$ to be constant. On a slab where
the scalar curvature has nonzero derivative, the isometry sends the
angular slices into angular slices and sends the unit normals to unit
normals. Consequently its form there is
$(x,p)\mapsto(\pm x+c,F(p))$ with $p=(y,z)$. In fact, preservation
of the gradient of the scalar curvature forces the differential
to take $\partial_x$ to $\pm\partial_x$ there, with constant sign
by connectedness. This formula extends to
all $x$ by following the complete normal geodesics. Since
\[
 R(\pm x+c)^2 F^*M=R(x)^2 M ,
\]
the ratio of the two warping functions is constant, hence one by
taking maxima. The asymmetry of $R$ excludes nontrivial radial
symmetries. The flat torus isometry $F$ lifts to an affine map with
linear part preserving the lattice and the form $M$. The only
integer vectors of $M$-length one are the four signed coordinate
vectors in the $z$-plane. Thus the linear part takes the form
$(y,z)\mapsto(sy,Qz+wy)$ with $Q\in O(2,\Z)$ and
$w\in\Z^2$. The mixed terms of $M$ give $w=sv-Qv$.
Algebraic independence of the entries of $v$ gives $Q=s\,\mathrm{Id}$
and $w=0$.

\smallskip
\noindent\emph{Vertical distances on the flat band.}
Suppose the lower bound fails along a subsequence. By
Section~\ref{sec:geometry} we have Borel comparison maps
$I_N\circ(\mathrm{Id}+u_N)$ with $\sup|u_N|\le Ca$ and $I_N$ as
in \eqref{nc:group}. On $I$ the expansions have $O(a^2)$
remainders and the first derivatives of the metrics are $O(aN)$
by \eqref{nc:band}. Fix a compact subinterval containing
$\operatorname{supp}\chi$ in its interior. For $p=(x,y,z)$ in this
subband, take a fixed short vector $w$ in the $z$-plane. Both
first variations are independent of $z$. With
$\Delta u=u_N(p+w)-u_N(p)$, Lemma~\ref{lem:segments} gives
\[
 a(h_N^+-I_N^*h_N^-)(p)[w,w]
 =2\langle w,\Delta u\rangle_{g_0}+o(a)
 \quad\text{in } L^1(dp).
\]
The linear term vanishes after averaging over $z$ by periodicity,
whereas the left side is independent of $z$. Taking short multiples
of the two coordinate vectors and their sum, we conclude that
\begin{equation}\label{nc:linear}
 (h_N^+-I_N^*h_N^-)_{zz}=o(1)\quad\text{in }L^1.
\end{equation}
The same holds in $L^2$ by the uniform $L^\infty$ bound.
To compute the two vertical blocks, put
$\theta=N(y+\alpha x)$. The derivative of the angular inverse metric
in \eqref{nc:band} at $a=0$ is zero outside the $zz$ block and
equals
\[
 \chi(x)\begin{pmatrix}
 \cos\theta&\mp\sin\theta\\
 \mp\sin\theta&-\cos\theta
 \end{pmatrix}
\]
in that block. By differentiation of the inverse matrix the
corresponding block of the metric derivative is the negative of
this matrix, since $(g_0)_{zz}$ is the identity on the band.
Identify a trace-free symmetric matrix $B$ with the complex number
$(B_{11}-B_{22})/2-\iu B_{12}$. Pullback by \eqref{nc:group} acts
on a vertical matrix by evaluation at the image point, since
the linear part on the $z$-plane is $s\,\mathrm{Id}$. Thus the
two terms in \eqref{nc:linear} correspond respectively to
\[
 -\chi(x)e^{\iu N(y+\alpha x)},\qquad
 -\chi(x)e^{-\iu N(sy+\tau+\alpha x)} .
\]
For $s=1$ the angular frequencies are orthogonal. For $s=-1$ their
inner product tends uniformly in $\tau$ to zero, by integration of
$\chi(x)^2e^{2\iu \alpha Nx}$ and $\alpha\ne0$. Both norms are fixed and positive.
This contradicts \eqref{nc:linear} and proves \eqref{nc:gh}.
\end{proof}

\subsection{Higher dimensions}

\begin{proposition}\label{high:conclusion}
For every $n\ge4$ there are metrics $g_N^\pm$ satisfying (1), (2)
and (4) of Theorem~\ref{instability} and \eqref{low:spectral}.
\end{proposition}

\begin{proof}
For $n=4$ the result is Theorem~\ref{nc:main}. For $d=n-4>0$,
take the product with the standard flat $d$-torus of periods $2\pi$
and observe on $U$ times this torus. Property (1) is immediate.
The spectrum consists of sums with the flat eigenvalues, so that
the two products are isospectral. Tensor the matched real bases with
a fixed real orthonormal trigonometric basis in the extra variables,
using the same order at ties. The first $\lfloor K\rfloor$ product
eigenvalues are at most $K^2$, by testing with functions constant in
the new variables. Each flat basis function involved has supremum
bounded by $C_d$ and Lipschitz norm bounded by $C_d K$. Since
\eqref{nc:lip} holds for \emph{every} four-dimensional eigenvector
of the chosen basis with $k\le K$, the product error in
$C^{0,1}$ is at most $C_d K^{-95}$. This gives \eqref{low:spectral}.

For (2), only the lower bound requires proof. We verify that the
argument of Proposition~\ref{nc:dist} still applies to arbitrary
correspondences on the products. The scalar curvature of the
background metric is unchanged. As in the proof of
\eqref{nc:group}, its isometries have the form $(\pm x+c,F)$
with $F$ independent of $x$ and affine on the angular $(3+d)$-torus.
Writing $A$ for the unimodular linear part of $F$, we have
\[
 A^{\mathrm{t}}\big(R(\pm x+c)^2M\oplus\mathrm{Id}_d\big)A
        =R(x)^2M\oplus\mathrm{Id}_d .
\]
Taking determinants shows that $R(\pm x+c)=R(x)$, hence the radial
coordinate is fixed. Subtracting the identities at two different
values of $R$ shows that $A$ preserves $M\oplus0$ and therefore
its kernel. By orthogonality for the full metric, it also preserves
the original three angular directions. Its action on these directions
is consequently as in \eqref{nc:group}. We may now use
Lemmas~\ref{lem:rigidity} and~\ref{lem:segments} for this fixed product
background. Taking the short segments in the original $z$-plane
and integrating in $z$ gives \eqref{nc:linear} as before. The extra
variables only multiply the squared norms and inner products by the
volume of the extra torus. The same contradiction proves (2).
\end{proof}

\section{Proof of Theorem~\texorpdfstring{\ref{instability}}{2}}\label{sec:transfer}

By Propositions~\ref{low:conclusion} and~\ref{high:conclusion} it remains
to estimate the errors in the wave and heat kernel data. We use only
\eqref{data-sp} with $\delta=K^{-1}$, where $K=\exp(N^{1/5})$, and
the fact that the metrics agree with $g_0$ in a fixed neighborhood
of $\overline U$. Throughout this section the identification of $U$
is the identity. Write $H_\pm=-\Delta_{g_N^\pm}$, and let $E_\pm$
be extension by zero. We have, with uniform constants,
\begin{equation}\label{evo:localbounds}
 1+\lambda_j^\pm\asymp j^{2/n},\qquad \lambda_2^\pm\ge c>0,\qquad
 \|\pv_j^\pm\|_{L^\infty(U)}\le C(1+\lambda_j^\pm)^{m/2}
\end{equation}
for a fixed even integer $m>n/2$. The eigenvalue bounds follow by
comparison of the Rayleigh quotients with those of a fixed flat
torus. For the last bound we use interior elliptic estimates on
the common neighborhood and Sobolev embedding.

\subsection{Wave data}
Put $J=\lfloor\delta^{-1}\rfloor$ and let $A_\pm$ map the standard
basis of $\R^J$ to the first $J$ restricted eigenfunctions of
$H_\pm$. By orthonormality and \eqref{data-sp}, $\|A_\pm\|\le1$
and $\|A_+-A_-\|\le\sqrt{J\vol(U)}\,\delta$. For $0\le t\le T$ put
\[
 s_t(\lambda)=\frac{\sin(t\sqrt\lambda)}{\sqrt\lambda}
  =\int_0^t\cos(u\sqrt\lambda)\dd u .
\]
Then $|s_t(\lambda)|\le t$ and $|\partial_\lambda s_t(\lambda)|\le t^3/6$
for $\lambda\ge0$. The first $J$ terms of the restricted sine
propagator $S_{U,\pm}(t)=E_\pm^*s_t(H_\pm)E_\pm$ give
$A_\pm\mathrm{diag}(s_t(\lambda_j^\pm))A_\pm^*$.
For the remaining terms the operator norm is at most
$(\lambda_{J+1}^\pm)^{-1/2}$ by the spectral theorem. In particular,
\begin{align*}
 \sup_{0\le t\le T}\|S_{U,+}(t)-S_{U,-}(t)\|
 &\le 2T\sqrt{J\vol(U)}\,\delta+\tfrac16T^3\delta
       +\sum_\pm(\lambda_{J+1}^\pm)^{-1/2}\\
 &\le C_T(\sqrt\delta+\delta^{1/n}).
\end{align*}
Young's inequality for the time convolution gives the same estimate
with an additional factor $T$ for the norm in \eqref{data-w}.

\subsection{Heat kernel data}
For the passage from spectral data to heat kernel data in the
qualitative stability problem, see \cite[Proposition~6.3(1)]{HL}.
Here we need an exponentially small additive error uniform down to
$t=0$, including on the diagonal. For small times we first estimate
the difference of the two kernels by finite propagation speed,
following the method of Cheeger, Gromov and Taylor
\cite[Sections~1--2]{CGT}.

Fix $b>0$ such that the two metrics agree out to distance $2b$ from
$U$, independently of $N$. By finite propagation speed,
\[
 E_+^*\cos(s\sqrt{H_+}) E_+=E_-^*\cos(s\sqrt{H_-}) E_-
 \quad\text{for } |s|< b .
\]
Indeed a wave with smooth initial displacement supported in $U$
and zero initial velocity stays in the common region for these
times and solves the same Cauchy problem on either manifold.
The assertion follows by density.

We use the Gaussian integral representation of the heat operator,
\[
 e^{-tH}=(4\pi t)^{-1/2}\int_\R e^{-s^2/(4t)}\cos(s\sqrt H)\dd s .
\]
In the difference of the restricted operators we can insert a smooth
even cutoff $\chi$ vanishing on $[-b/2,b/2]$ and equal to one for
$|s|\ge b$, cf.\ \cite[proof of Theorem~2.1, (2.3)]{LS}.
Denote the resulting scalar multiplier by $m_t(\lambda)$.
Integrating by parts with $(1-\partial_s^2)^p$ gives, for $0<t\le1$,
\[
 (1+\lambda)^p|m_t(\lambda)|
 \le(4\pi t)^{-1/2}
 \int_\R\big|(1-\partial_s^2)^p(\chi(s)e^{-s^2/(4t)})\big|\dd s
 \le C_p e^{-c/t}.
\]
Taking $p>m+n/2$ in view of \eqref{evo:localbounds}, the two
resulting kernel series converge absolutely and uniformly on
$U\times U$. We obtain
\begin{equation}\label{evo:smallheat}
 \sup_{x,y\in U}|p_+(t,x,y)-p_-(t,x,y)|\le Ce^{-c/t},\quad 0<t\le1 .
\end{equation}

Take $J_0=\lfloor\delta^{-\beta}\rfloor$ with
$0<\beta<1/(2+4m/n)$. For $t<J_0^{-1/n}$ we use
\eqref{evo:smallheat}. For $t\ge J_0^{-1/n}$ the part of either
heat kernel series with $j>J_0$ is bounded by
\[
 C e^{-c J_0^{1/n}}\sum_{j>J_0} j^{2m/n}
                 e^{-c J_0^{-1/n}j^{2/n}}\le C'e^{-c' J_0^{1/n}} .
\]
For $2\le j\le J_0$ we have
$|e^{-t\lambda_j^+}-e^{-t\lambda_j^-}|\le t e^{-ct}\delta\le C\delta$.
Since $\lambda_1^+=\lambda_1^-=0$, the first terms are independent of time. Hence the difference of the
partial sums on $U\times U$ is bounded by $C\delta J_0^{1+2m/n}$
by \eqref{data-sp} and \eqref{evo:localbounds}. Combining the estimates for
the two time intervals gives
\[
 \sup_{t>0}\sup_{x,y\in U}|p_+(t,x,y)-p_-(t,x,y)|\le C\sqrt\delta .
\]

\begin{proof}[Completion of the proof of Theorem~\ref{instability}]
Since $\delta=e^{-N^{1/5}}$, all three errors are less than
$C_T e^{-N^{1/5}/n}$ for sufficiently large $C_T$. This proves
\eqref{upper-data}. The lower bound in Theorem~\ref{optimal} now
follows from the calculation at the end of Section~\ref{ideas-inst}.
\end{proof}

\section{Recovery of a potential from wave measurements in a half-space}
\label{hs:section}

\subsection{Logarithmic stability}\label{hs:upper}
For integers $m\ge2$ define $\mathcal Q_{m,M}$ and $\omega_{m,T}$ as
in Section~\ref{hs:intro} with $C^3$ replaced by $C^m$. Thus
$\omega_{3,T}=\omega_T$. We write $x=(x_1,y)\in\R\times\R^{n-1}$ and
$\delta_T(q_1,q_2)=\|\Lambda_{q_1,T}-\Lambda_{q_2,T}\|_{\HH\to\HH}$.
For $T>2d_K$ we prove
\begin{equation}\label{hs:upperbound}
 \omega_{2,T}(\delta)\le C|\log\delta|^{-\alpha}.
\end{equation}
Put $D=T/2$ and $H_s=\{x_1>-s\}$. Fix $0<s_0<s_1<D$ such that
$K\subset\{s_0<-x_1<s_1\}$. The estimates for $s\in[s_0,s_1]$ hold
on a slightly larger closed interval in $(0,D)$. Sources and waves
are real-valued. Constants may depend on $n,M,K,T$.

Following Filippas and Oksanen \cite[Proposition~3.3, Lemma~3.6
and Proposition~3.7]{FO}, we compare inner products of waves on
$H_s$ by the minimization in Section~\ref{wave-upper} with a wave
in place of the constant function. Subtracting at two nearby depths
gives inner products on a slab. We then use the one-dimensional
wave equation in the normal variable, including the tangential
derivatives in the source.

\smallskip
\noindent\emph{Continuation from a ball.}
Let $q\in\mathcal Q_{2,M}$, $A=-\Delta+q$ on $\R^n$ and put
\[
 C_q(t)=\cos(t\sqrt A),\qquad S_q(t)=\frac{\sin(t\sqrt A)}{\sqrt A}.
\]
The two multipliers are entire functions of the spectral variable,
including at zero and on the negative spectrum. For a fixed sufficiently
small $a>0$, any $p\in\R^n$, $0\le b\le D$ and $0<r<r_0$, we have
\begin{equation}\label{hs:ball}
 \|w\|_{L^2(B(p,a+b-r))}
 \le e^{Cr^{-P}}\sup_{|t|\le b}\|C_q(t)w\|_{L^2(B(p,a))}
       +Cr^{n+3}\|w\|_{H^1(B(p,L))},
\end{equation}
where $L=D+3$, $w\in H^1(\R^n)$ and $P$ is fixed. We take
$r_0<\min\{a,s_0/8,1\}$.

To apply Proposition~\ref{timeprop}, take a flat torus of side $4L$
centered at $p$ and fix $a<\min\{1,a_0\}$ for this torus. Multiply
$w$ and $q$ by a smooth cutoff between zero and one supported in
$B(p,L)$ and equal to one on $B(p,D+1)$. Denote the resulting functions
on the torus by $\widetilde w,\widetilde q$. By finite propagation
speed the observed cosine wave is unchanged for $|t|\le b$.
To account for the sign of the potential, let $B=-\Delta+\widetilde q$
on the torus and $c=M+1$. Then
\[
 \cos(t\sqrt{B+c})\widetilde w
 =\big(e^{cV}\cos(\,\cdot\,\sqrt B)\widetilde w\big)(t),
 \qquad (Vf)(t)=-\frac t2\int_0^t f(\tau)\dd\tau .
\]
Indeed, for each spectral value $\lambda$ the derivative in $c$ of
$\cos(t\sqrt{\lambda+c})$ equals $V$ applied to the same function of
time. The identity follows by spectral calculus. Since $V$ is bounded
on $C([-b,b];L^2(B(p,a)))$ uniformly for $b\le D$, the shift increases
the observation norm by at most a fixed factor and preserves the
initial displacement. Now $1\le\widetilde q+c\le 2M+1$, so \eqref{UC}
with $N=n+3$ proves \eqref{hs:ball}.

\smallskip
\noindent\emph{Approximation on a half-space.}
Let $E_H$ be extension by zero from $H$. For $X=L^2((0,D)\times H)$ put
\[
 W_q f=\int_0^D S_q(D-t)E_H f(t)\dd t,\qquad
 X_s=L^2((D-s,D)\times H),\qquad W_{q,s}=W_q|_{X_s},
\]
where $X_s$ is viewed as a subspace of $X$ by extension by zero.
Then $W_{q,s}g$ vanishes outside $\overline H_s$ and
$(W_{q,s}^*z)(D-t)=E_H^*S_q(t)z$ for $0<t<s$.

\begin{lemma}\label{hs:control}
Let $s\in[s_0,s_1]$ and $0<r<r_0$. For every $v\in H^1(\R^n)$
with $\|v\|_{H^1}\le1$,
\[
 \inf_{\substack{g\in X_s\\ \|g\|_{X_s}\le \exp(Cr^{-P})}}
 \|\one_{H_s}v-W_{q,s}g\|_2\le C\sqrt r .
\]
\end{lemma}

\begin{proof}
We modify the duality argument of Lemma~\ref{wave-cost}, cf.\
\cite[Section~3, proof of Theorem~2]{R95} and
\cite[Theorem~2.3 and Remark~2.4]{FO}. As there, let $\zeta_r$
be a smooth even probability density obtained by rescaling a fixed one
supported in $(-1,1)$, and put $F_r=\int\zeta_r(t)C_q(t)\dd t$.
Spectral calculus on $[-M,\infty)$ gives
\[
 \|F_rz\|_{H^1}\le Cr^{-1}\|z\|_2,\qquad
 \|(I-F_r)v\|_2\le Cr\|v\|_{H^1}.
\]
Indeed $\|(A+M+1)^{1/2}v\|_2\asymp\|v\|_{H^1}$. On the positive
spectrum use the rapid decay of $\widehat\zeta(r\sqrt\lambda)$ and
$|1-\widehat\zeta(r\sqrt\lambda)|\le Cr\sqrt\lambda$, and on $[-M,0]$
use Taylor's formula. For $|t|\le s-r$ we have
\[
 C_q(t)F_rz=-\int\zeta_r'(\tau) S_q(t+\tau)z\dd\tau .
\]
By oddness of $S_q$, the $L^2$ norm on any open $U\subset H$ of
the left hand side is at most
$Cr^{-3/2}\|W_{q,s}^*z\|_{L^2((D-s,D)\times U)}$.

Use \eqref{hs:ball} with $w=F_rz$, $b=s-r$ and
$p=(a,y_j)$, where the $y_j$ form a lattice of mesh $r/(2\sqrt n)$
in $\R^{n-1}$. The balls $B(p,a)$ lie in $H$ and the balls
$B(p,a+s-2r)$ cover $H_{s-3r}\setminus H$. The balls $B(p,L)$
have overlap at most $Cr^{-(n-1)}$. Squaring and summing, and using
the observation at $t=0$ on $H$, gives
\[
 \|F_rz\|_{L^2(H_{s-3r})}
 \le e^{Cr^{-P}}\|W_{q,s}^*z\|_{X_s}+Cr^2\|z\|_2 .
\]
Indeed the second term of \eqref{hs:ball} contributes at most
$Cr^{n+3-(n-1)/2-1}\|z\|_2$, and the polynomial factor multiplying
the first term is absorbed in the exponential.

Let $\chi_r$ increase linearly from zero to one on
$-s+3r\le x_1\le-s+4r$, constant elsewhere. By the one-dimensional
Sobolev inequality $\sup_{x_1}\|v(x_1,\cdot)\|_{L^2_y}\le C$, so
\[
 \|\one_{H_s}v-\chi_r v\|_2\le C\sqrt r,\qquad
 \|\chi_r v\|_{H^1}\le Cr^{-1/2}.
\]
Using self-adjointness of $F_r$ we obtain
\[
 |\langle\one_{H_s}v,z\rangle|
 \le |\langle\chi_r v,F_rz\rangle|+C\sqrt r\|z\|_2
 \le e^{Cr^{-P}}\|W_{q,s}^*z\|_{X_s}+C\sqrt r\|z\|_2 .
\]
The term $e^{Cr^{-P}}\|W_{q,s}^*z\|_{X_s}$ is the supremum of
$\langle W_{q,s}g,z\rangle$ over the ball in the statement.
The result follows by separation of convex sets.
\end{proof}

\smallskip
\noindent\emph{Inner products on a slab.}
Suppose $\delta_T(q_1,q_2)\le\delta$, $q_i\in\mathcal Q_{2,M}$.
Write $W_i=W_{q_i}$ and $S_i=S_{q_i}$. The identity \eqref{blago}
holds also for real potentials on $\R^n$, by the same integration
of the wave equation, cf.\ \cite[proof of Lemma~3.2, (3.2)]{FO}.
Applying it with
$f,g\in X$ extended by zero to $(0,2D)$ gives
\begin{equation}\label{hs:gram}
 |\langle W_1 f,W_1 g\rangle-\langle W_2 f,W_2 g\rangle|
 \le C\delta\|f\|_X\|g\|_X .
\end{equation}
Let $\|f\|_{L^1((0,D);L^2(H))}\le2$ and $\|f\|_X\le2r^{-1/2}$.
By the energy inequality $\|W_i f\|_{H^1}\le C$. Applying
Lemma~\ref{hs:control} and completing the square gives, for
$R=\exp(C_1r^{-P})$ with $C_1$ sufficiently large,
\[
 \|\one_{H_s}W_i f\|_2^2
 =\sup_{\substack{g\in X_s\\\|g\|_{X_s}\le R}}
  \big(2\langle W_i f,W_i g\rangle-\|W_i g\|_2^2\big)+O(r).
\]
Indeed the error is the square of the distance in the lemma. For
the use of a wave as the target in recovering its restriction to
a domain of influence, see \cite[Sections~3.2--3.3]{BKLS}.
The two suprema differ by at most $C\delta R^2$ by \eqref{hs:gram}.

For $\phi,\psi$ in the unit ball of $L^2(H)$ take
$U_i=S_i(t)E_H\phi$, $V_i=S_i(\tau)E_H\psi$, $0\le t,\tau\le D$.
Use as sources $r^{-1}\one_I\phi$ and $r^{-1}\one_{I'}\psi$, where
$I,I'\subset[0,D]$ have length $r$ and contain $D-t,D-\tau$,
respectively. The resulting waves at $D$ differ from $U_i,V_i$ in
$L^2$ by at most $Cr$, since $\|C_{q_i}(t)\|\le\cosh(D\sqrt M)$.
The sums and differences of the two sources satisfy the bounds on $f$.
Polarization therefore gives
\[
 \left|\int_{H_s}(U_1 V_1-U_2 V_2)\dd x\right|
 \le C(r+\delta e^{Cr^{-P}}).
\]
Let $\Pi_{s,\eta}$ be multiplication by $\one_{\{|x_1+s|<\eta\}}$.
For small $\eta>0$ write the integral over the slab as the difference
of the integrals over $H_{s+\eta}$ and $H_{s-\eta}$. Taking the supremum
over $\psi$ and using self-adjointness gives
\begin{equation}\label{hs:slab}
 \|E_H^*(S_1(\tau)\Pi_{s,\eta}U_1-S_2(\tau)\Pi_{s,\eta}U_2)\|_2
 \le C(r+\delta e^{Cr^{-P}}).
\end{equation}

\smallskip
\noindent\emph{The first arrival.}
In the Boundary Control method the amplitude of a jump returning
to the boundary gives pointwise information about the wave, see
Belishev \cite[Sections~2.4 and~4.2--4.4]{Bel}. Here we estimate
the average of the initial velocity across a slab of positive width.
We use the following estimate twice, first for the return of a wave
from the slab to $H$ and then for a wave sent from $H$ to $K$.

\begin{lemma}\label{hs:first}
Let $W(t)=S_q(t)g$ where $g$ vanishes outside $|x_1-a|\le h$,
$0<h<1$, and $B=\|g\|_{L^2_{x_1}H^2_y}<\infty$.
For $|x_1-a|\ge h$ and
$|x_1-a|+h\le t\le |x_1-a|+3h$, $t\le D$, we have
\[
 \left\|W(t,x_1,\cdot)-\frac12\int_{a-h}^{a+h}g(v,\cdot)\dd v
 \right\|_{L^2_y}\le C h^{3/2}B .
\]
\end{lemma}

\begin{proof}
Differentiating the equation up to twice in $y$ and applying the
energy inequality successively gives
$\sup_{0\le l\le D}\|W(l)\|_{H^1_{x_1}H^2_y}\le CB$.
This uses only the $C^2$ bound on $q$. Write
$W_{tt}-\partial_1^2 W=F$, $F=(\Delta_y-q)W$.
By d'Alembert's formula with values in $L^2_y$,
\[
 W(t,x_1)=\frac12\int_{x_1-t}^{x_1+t}g(v)\dd v+
 \frac12\int_0^t\int_{x_1-t+l}^{x_1+t-l}F(l,v)\dd v\dd l .
\]
The first integral includes all of $g$. Suppose $x_1>a$.
By finite propagation speed $W(l,v)=0$ for $v>a+h+l$,
whereas $x_1-t+l\ge a-3h+l$. Thus the second integral at each $l$
involves an interval of length at most $4h$. Integrating $\partial_1W$
from the front $a+h+l$ gives $\|W(l,v)\|_{H^2_y}\le C\sqrt h B$
on this interval. Hence $\|F(l,v)\|_{L^2_y}\le C\sqrt h B$ there.
Integration proves the claim. The other case follows by reflection.
\end{proof}

Choose $d>0$ with $s_1+d<D$. Let $\phi\in L^2_{x_1}H^2_y$ be supported
in $H$ with norm at most one, and keep $U_i=S_i(t)E_H\phi$.
The energy bound in the proof of Lemma~\ref{hs:first} implies
$\sup_v\|U_i(v,\cdot)\|_{H^2_y}\le C$. Thus the initial velocity
$\Pi_{s,\eta}U_i$ has $L^2_{x_1}H^2_y$ norm at most $C\sqrt\eta$.
At time $\tau=s+d+2\eta<D$ and for $d\le x_1\le d+\eta$,
Lemma~\ref{hs:first} gives
\[
 (S_i(\tau)\Pi_{s,\eta}U_i)(x_1,\cdot)
 =\eta A_\eta U_i(-s,\cdot)+O_{L^2_y}(\eta^2),\qquad
 A_\eta U(v,\cdot)=\frac1{2\eta}\int_{v-\eta}^{v+\eta}U(w,\cdot)\dd w .
\]
Comparing on this receiver strip of width $\eta$ by \eqref{hs:slab}
yields
\[
 \|A_\eta(U_1-U_2)(-s,\cdot)\|_{L^2_y}
 \le C\big(\eta+\eta^{-3/2}(r+\delta e^{Cr^{-P}})\big).
\]
We now take the $L^2$ norm in $s$. This allows us to remove the average
using just $\|A_\eta U_i-U_i\|_2\le\eta\|\partial_1 U_i\|_2\le C\eta$.
Taking $r=\eta^{5/2}$ and writing $G=\{s_0<-x_1<s_1\}$, we obtain
by homogeneity, for arbitrary such $\phi$,
\begin{equation}\label{hs:profile}
 \delta\le\exp(-C_2\eta^{-5P/2})
 \quad\Longrightarrow\quad
 \sup_{0\le t\le D}\|(S_1(t)-S_2(t))E_H\phi\|_{L^2(G)}
 \le C\eta\|\phi\|_{L^2_{x_1}H^2_y}
\end{equation}
for a sufficiently large $C_2$ and all sufficiently small $\eta>0$.

\smallskip
\noindent\emph{Determination of the potential.}
Take $0\le\chi\in C_c^\infty(G)$ equal to one on $K$ and
$g_0\in C_c^\infty(\R^{n-1})$ equal to one on the projection of
$\supp\chi$. Choose $b_0\in C_c^\infty((-1,1))$ with integral two.
For $0<h<d/2$ with $s_1+d+3h<D$, let
\[
 \phi_h(x_1,y)=h^{-1}b_0((x_1-d)/h)g_0(y),\qquad
 u_i(t)=S_i(t)\phi_h,\quad v=u_1-u_2,\quad p=q_2-q_1 .
\]
Here we identify $\phi_h$ with its extension by zero.
Its $L^2_{x_1}H^2_y$ norm is $O(h^{-1/2})$. Consequently,
\eqref{hs:profile} gives $\|v\|_{L^2((0,D)\times G)}\le C\eta h^{-1/2}$.
Applying Lemma~\ref{hs:first} in the opposite direction gives
\[
 \|u_1(t,-s,\cdot)-g_0\|_{L^2_y}\le Ch
 \quad\text{for }\ s_0<s<s_1,\quad |t-s-d-2h|\le h .
\]
Allowing the width $h$ of the initial pulse to tend to zero will let
us use this estimate directly, without a Sobolev embedding in $y$.

Let $\beta\in C_c^\infty((-1,1))$ be nonnegative with integral one
and put $\chi_h(t,x)=\chi(x)\beta((t+x_1-d-2h)/h)$. Then
$\int\chi_h|u_1-1|^2\dd x\dd t\le Ch^3$. Since $|p|\le 2M$,
Young's inequality gives
\[
 \frac h2\|p\|_{L^2(K)}^2
 \le \int\chi_h p^2u_1\dd x\dd t+Ch^3
 =\int v(\partial_t^2-\Delta+q_2)(\chi_h p)\dd x\dd t+Ch^3 .
\]
In the equality we used the equation for $v$. The terms containing
$\beta''$ cancel since the argument of $\beta$ depends on $t+x_1$.
Thus $\|(\partial_t^2-\Delta+q_2)(\chi_h p)\|_2\le Ch^{-1/2}$
by the $C^2$ bound and the width of the support in time. It follows
that
\[
 \|p\|_{L^2(K)}^2\le C(h^2+\eta h^{-2}).
\]
Taking $h=\eta^{1/4}$ and $\eta=(2C_2/|\log\delta|)^{2/(5P)}$
proves \eqref{hs:upperbound} with $\alpha=1/(10P)$ and hence the
upper bound in Theorem~\ref{hs:thm}.

\subsection{Exponential instability}\label{hs:instability}

We prove the lower bound of Theorem~\ref{hs:thm} in a slightly more
general form. For every integer $m\ge2$ and every $\gamma>1$ we construct
real $q_N^\pm\in C_c^\infty(\operatorname{int}K)$ with
$\|q_N^\pm\|_{C^m(\R^n)}\le M$ such that, for each fixed $T>0$,
\begin{equation}\label{hs:pair}
 \|q_N^+-q_N^-\|_{L^2(K)}\ge cN^{-m},\qquad
 \delta_T(q_N^+,q_N^-)\le C_T\exp(-c_T N^{1/\gamma})
\end{equation}
for all sufficiently large integers $N$.

In his explicit complex-valued example for the elliptic
Dirichlet-to-Neumann map, Mandache \cite[Section~5, Theorem~2]{Mandache}
used an angular oscillation that shifts frequencies in one direction.
As he observed, squaring a real oscillation brings back the constant
angular mode. By comparing opposite real potentials we cancel all
even orders in the expansion of the wave response.

As in Sections~\ref{sec:low} and~\ref{sec:local}, we change the phase of
an oscillation by $\pi$. A single oscillation suffices since the
potentials are compared in fixed coordinates. Multiplication by
$\cos(Ny_1+\varphi)$ shifts the first tangential frequency by $\pm N$
with factors $e^{\pm\iu\varphi}/2$. A sequence of such shifts with
total $\ell N$ thus acquires the phase factor $e^{\iu\ell\varphi}$.
Since $\ell$ has the same parity as the number of shifts, every
odd order has $\ell\ne0$ and changes sign between phases $0$ and $\pi$.
We estimate these contributions directly in the wave equation, allowing
also for the additional frequencies introduced by a cutoff in $y$.

Write $s=-x_1$ and choose $0<d_0<d_1$ and a box $Y\subset\R^{n-1}$
with $[-d_1,-d_0]\times\overline Y\subset\operatorname{int}K$. Put
\begin{equation}\label{hs:osc}
 q_N^\pm(-s,y)=\pm a_N\chi(s)\psi(y)\cos(Ny_1),\qquad
 a_N=a_*N^{-m},
\end{equation}
where $\chi,\psi$ are nonzero real Gevrey functions of order $\gamma$
compactly supported in $(d_0,d_1)$ and $Y$, respectively. For small
$a_*>0$ the product rule gives the required $C^m$ bound. By the
Riemann--Lebesgue lemma,
\[
 N^m\|q_N^+-q_N^-\|_{L^2(K)}
 \longrightarrow \sqrt2\,a_*\|\chi\|_2\|\psi\|_2 .
\]
If compact support in $K$ is dropped, one can take $\psi=1$ throughout
and obtain the same lower estimate by integrating over the box.

Put $\theta=1/\gamma$ and write
$\psi(y)=\int e^{\iu\nu\cdot y}\dd\mu(\nu)$. We use the following
Gevrey bounds, cf.\ \cite[Section~2.6]{KRS},
\begin{equation}\label{hs:gev}
 \|\chi^{(p)}\|_\infty\le AB^p(p!)^\gamma,\qquad
 L=\int e^{b_*|\nu|^\theta}\dd|\mu|(\nu)<\infty
\end{equation}
for some $A,B\ge1$ and $b_*>0$. Indeed, in the construction of
Section~\ref{sec:low} one can use the function $e^{-t^{-\beta}}$ for
$t>0$, extended by zero, with $\beta=1/(\gamma-1)$. Cauchy's estimate
on $|z-t|\le c_\beta t$ bounds its $p$-th derivative by
$p!(c_\beta t)^{-p}e^{-t^{-\beta}/2}$. Maximizing in $t$ gives the
first estimate, which is preserved under products, translations and reflections.
For $\psi$ integration by parts $p$ times in a coordinate with
$|\nu_j|\ge|\nu|/\sqrt{n-1}$ bounds its Fourier transform by
$C(C'/|\nu|)^p(p!)^\gamma$. Taking $p=\lfloor c|\nu|^\theta\rfloor$
for small $c$ gives the second estimate. For $\psi=1$ take $\mu=\delta_0$.

\smallskip
\noindent\emph{The odd terms in the wave response.}
Extend the source by zero in time and conjugate the causal solution
operators on the whole time axis by $e^{-\sigma t}$, $\sigma\ge1$.
Denote the conjugated operators for the free equation and for
$q_N^\pm$ by $R$ and $R_\pm$, respectively. On $L^2(\R\times\R^n)$
the free sine propagator bound and Young's inequality give
$\|R\|\le\int_0^\infty te^{-\sigma t}\dd t=\sigma^{-2}$.
Let $V$ and $P_H$ denote multiplication by $q_N^+$ and $\one_H$.
For large $N$ we have $\|VR\|<1$, so the Neumann series for Duhamel's
formula converges in operator norm. Subtracting the two series gives
\begin{equation}\label{hs:odd}
 R_+-R_-=-2\sum_{k\ {\rm odd}}R(VR)^k,\qquad
 \delta_T(q_N^+,q_N^-)\le e^{\sigma T}\|P_H(R_+-R_-)P_H\| .
\end{equation}
The factor $e^{\sigma T}$ accounts for removing the weight on $(0,T)$.

Take the Fourier transform with phase $e^{\iu\omega t-\iu\xi\cdot y}$.
The kernel of $R$ in the depth variable is
\[
 G_\xi(s,s')=\frac{\iu}{2\zeta(\xi)}e^{\iu\zeta(\xi)|s-s'|},\qquad
 \zeta(\xi)^2=(\omega+\iu\sigma)^2-|\xi|^2,\quad \im\zeta(\xi)>0 ,
\]
as follows by inverting $-\partial_s^2-\zeta(\xi)^2$. Writing
$\zeta=a+\iu b$ gives
\begin{equation}\label{hs:root}
 ab=\omega\sigma,\qquad b^2=a^2+|\xi|^2+\sigma^2-\omega^2,\qquad
 b\ge\sigma .
\end{equation}
Indeed $b<\sigma$ would imply $a^2\ge\omega^2$, contradicting the
second identity.

Fix an odd $k\ge1$. At the $j$-th multiplication by $V$ the frequency
changes from $\xi_{j-1}$ to $\xi_j=\xi_{j-1}+\eps_jNe_1+\nu_j$,
with $\eps_j=\pm1$ and weight $(a_N/2)\dd\mu(\nu_j)$. For fixed
shifts put $\zeta_j=\zeta(\xi_j)$, $Z=\zeta_0+\zeta_k$ and $B_0=\im Z$.
Both the source and the receiver have negative depth, whereas all
the scattering points have positive depth. Thus, apart from the
weights, the kernel of $P_H R(VR)^kP_H$ for $s,s'<0$ is
\begin{align*}
 &\left(\prod_{j=0}^k\frac{\iu}{2\zeta_j}\right)
       e^{-\iu\zeta_0s'}e^{-\iu\zeta_k s} I ,\\
 &I=\int_{\R^k}\left(\prod_{j=1}^k\chi(r_j)\right)
    \exp\left(\iu\left(\zeta_0r_1+\zeta_kr_k+
        \sum_{j=1}^{k-1}\zeta_j|r_{j+1}-r_j|\right)\right)\dd r .
\end{align*}
Each of the two end factors has $L^2(-\infty,0)$ norm at most
$(2\sigma)^{-1/2}$. Hence the operator in depth has norm at most
$(2\sigma)^{-k-2}|I|$.

\smallskip
\noindent\emph{Simultaneous translation of the scattering points.}
We claim that, uniformly in the frequencies and in $k$,
\begin{equation}\label{hs:depth}
 |I|\le C^k\exp(-d_0B_0-c|Z|^\theta).
\end{equation}
Set $v=r_1$, $w_j=r_j-r_1$ for $j\ge2$ and $w_1=0$. Translating all the points together
leaves every $|r_{j+1}-r_j|$ unchanged. Thus differentiation in $v$
multiplies the exponential by $\iu Z$, with the two end frequencies
entering with the same sign. By \eqref{hs:gev},
\[
 \left|\partial_v^p\prod_j\chi(v+w_j)\right|
 \le A^k B^p p!\sum_{p_1+\cdots+p_k=p}\prod_j(p_j!)^{\gamma-1}
 \le (2A)^k(2B)^p(p!)^\gamma ,
\]
since $\prod_j p_j!\le p!$ and the number of terms is at most $2^{p+k}$.
On the support of these derivatives the exponential has modulus at most
$e^{-d_0B_0}$. Integrating by parts $p$ times in $v$ gives
\[
 |I|\le [2A(d_1-d_0)]^k e^{-d_0B_0}(2B/|Z|)^p(p!)^\gamma .
\]
Taking $p=\lfloor(|Z|/(4B))^\theta\rfloor$ proves \eqref{hs:depth}.

\smallskip
\noindent\emph{Separation of the two end frequencies.}
Suppose first that $\sum_j|\nu_j|\le N/2$. Since $\sum_j\eps_j$ is odd,
$|\xi_k-\xi_0|\ge N/2$, so $\max(|\xi_0|,|\xi_k|)\ge N/4$.
If $|\omega|\le N/8$, \eqref{hs:root} gives $B_0\ge\sqrt3 N/8$.
Otherwise the real parts of $\zeta_0,\zeta_k$ have the same sign and
\[
 |Z|\ge|\re Z|
 =|\omega|\sigma\left(\frac1{\im\zeta_0}+\frac1{\im\zeta_k}\right)
 \ge \frac{N\sigma}{2B_0}.
\]
In this case $d_0B_0+c|Z|^\theta\ge c_1(N\sigma)^{1/(\gamma+1)}$,
as is seen by comparing $B_0$ with $(N\sigma)^{1/(\gamma+1)}$.
Choosing $\sigma=\lambda N^\theta$ with $0<\lambda\le1$ and $N$
large enough that $\sigma\ge1$, we obtain in both cases
\[
 |I|\le C^k\exp(-c_2\lambda^{1/(\gamma+1)}N^\theta).
\]
On the complementary set use $|I|\le C^k$ and
\[
 \int_{\sum_j|\nu_j|>N/2}\prod_j\dd|\mu|(\nu_j)
 \le L^k\exp(-b_*(N/2)^\theta),
\]
which follows from $\sum_j|\nu_j|^\theta\ge(\sum_j|\nu_j|)^\theta$.
This set has measure zero for $\psi=1$.

For fixed shifts the map $\xi_0\mapsto\xi_k$ is a translation.
Plancherel's theorem and the operator bound in depth therefore give
an estimate uniform in the input frequencies. Integrate over the
shifts by Minkowski's inequality and sum over the $2^k$ choices of
signs, canceling the factor $2^{-k}$ in the weights. By \eqref{hs:odd},
after adjusting $C,c_2$ independently of $\lambda$,
\[
 \delta_T(q_N^+,q_N^-)
 \le \frac{2}{(2\sigma)^2}
 \exp\big((T\lambda-c_2\lambda^{1/(\gamma+1)})N^\theta\big)
 \sum_{k\ge1}\left(\frac{Ca_N}{2\sigma}\right)^k .
\]
Fix $\lambda$ so small that $T\lambda\le c_2\lambda^{1/(\gamma+1)}/2$.
This proves \eqref{hs:pair}. Taking
$N=\lceil(c_T^{-1}\log(2C_T/\delta))^\gamma\rceil$ gives
\[
 \omega_{m,T}(\delta)\ge c_{\gamma,T}|\log\delta|^{-m\gamma}
\]
for all sufficiently small $\delta$. The lower bound in
Theorem~\ref{hs:thm} follows with $m=3$ and $\gamma=2$.

\begin{remark}
Combining the last estimate with \eqref{hs:upperbound} gives, for
every integer $m\ge2$, $\gamma>1$ and $T>2d_K$,
\[
 c_{\gamma,m}|\log\delta|^{-m\gamma}\le\omega_{m,T}(\delta)
 \le C|\log\delta|^{-\alpha}.
\]
In particular, under a uniform $C^2$ bound one can take the power
$4$ in the lower bound in every dimension.
\end{remark}

\subsection{The two-dimensional case}\label{hs:lean}
Consider the following special case of Theorem~\ref{hs:thm}, with
\[
 n=2,\qquad K=[-2,-1]\times[0,2\pi],\qquad M=1,\qquad T=5 .
\]
Here $H$ is a half-plane and $2d_K=4$. For smooth real potentials on
$\R^2$ with $\|q\|_{C^3(\R^2)}\le1$, the two-sided estimate
formalized in Lean is
\begin{equation}\label{hs:planar}
 c|\log\delta|^{-6}\le\omega_{3,5}(\delta)
 \le C|\log\delta|^{-\alpha}
\end{equation}
for some $\alpha>0$ and all sufficiently small $\delta>0$.

For the lower bound in \eqref{hs:planar} one can omit the tangential
cutoff in \eqref{hs:osc}. With a nonzero real Gevrey function $\chi$
of order two compactly supported in $(1,2)$ and $a_*>0$ sufficiently
small, take
\[
 q_N^\pm(x_1,y)=\pm a_*N^{-3}\chi(-x_1)\cos(Ny).
\]
These potentials are periodic in $y$ on the whole plane. For positive
integers $N$ we have
$\|q_N^+-q_N^-\|_{L^2(K)}=2\sqrt\pi\,a_*\|\chi\|_2N^{-3}$,
while \eqref{hs:odd}--\eqref{hs:depth} and the separation of the end
frequencies give $\delta_5(q_N^+,q_N^-)\le Ce^{-c\sqrt N}$.
The additional cutoff in Section~\ref{hs:instability} gives the
compact support assertion of Theorem~\ref{hs:thm}.

\end{document}